\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{booktabs,array,tabularx,multirow}
\usepackage[amsmath,thmmarks,framed]{ntheorem}
\usepackage{graphicx,xcolor}
\usepackage{fancyhdr,needspace,placeins}
\usepackage{microtype}
\usepackage[ruled,vlined,linesnumbered,nokwfunc]{algorithm2e}
\usepackage{authblk}

\usepackage[numbers,square,comma,sort&compress]{natbib}
\usepackage[hyphens]{url}
\usepackage{tcolorbox}
\tcbuselibrary{skins,breakable}

\definecolor{Ink}{HTML}{192F42}
\definecolor{Accent}{HTML}{285F64}
\definecolor{Copper}{HTML}{9F4923}
\definecolor{Rule}{HTML}{B6C8CB}
\newcommand{\PaperKeywords}{polynomial factorization, random projections, bit complexity}
\usepackage[colorlinks=true,linkcolor=Accent,citecolor=Accent,urlcolor=Accent,
  linktoc=all,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Factoring Integer Polynomials by Random Projections},
  pdfsubject={Degree and coefficient length in the bit complexity of factorization},
  pdfkeywords={\PaperKeywords}}
\usepackage[figure,table]{hypcap}
\usepackage{bookmark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}
\newtheorem{maincorollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theorembodyfont{\normalfont}

\newcommand{\ProofEndMark}{\unskip\nobreak\hfill\enskip\mbox{$\square$}}
\newenvironment{proof}[1][Proof]{\par\medskip\noindent\textit{#1.}\ }{\ProofEndMark\par\medskip}

\newcommand{\Le}{\leqslant}
\newcommand{\Ge}{\geqslant}
\IfSocketExistsTF{hyp/raisedlink}{%
  \NewSocketPlug{hyp/raisedlink}{algorithm}{%
    \vbox to 0pt{\kern-22pt\hbox{#1}\vss}\nointerlineskip}
  \newcommand{\RaiseAlgorithmTarget}{%
    \AddToHookNext{makelinktarget}{%
      \advance\normalbaselineskip by 22pt
      \AssignSocketPlug{hyp/raisedlink}{algorithm}}}
  \AddToHook{cmd/algocf@caption@algo/before}{\RaiseAlgorithmTarget}
  \AddToHook{cmd/algocf@caption@proc/before}{\RaiseAlgorithmTarget}
}{}
\DontPrintSemicolon
\SetAlgoCaptionSeparator{.}
\SetAlCapFnt{\small\color{Ink}}
\SetAlCapNameFnt{\small\color{Ink}}
\SetAlCapNameSty{textbf}
\SetAlFnt{\small}
\SetNlSty{textnormal}{\color{Accent}}{}
\SetArgSty{textnormal}
\SetFuncSty{textsc}
\SetFuncArgSty{textnormal}
\SetProcNameSty{textsc}
\SetProcArgSty{textnormal}
\SetProcFnt{\small\color{Ink}}
\SetProcNameFnt{\small\color{Ink}}
\SetProcArgFnt{\small\color{Ink}}
\newcommand{\CallProc}[1]{\hyperref[proc:#1]{\textsc{#1}}}
\SetKwProg{Fn}{function}{}{}
\SetKw{KwBreak}{break}
\SetKw{KwContinue}{continue}
\SetKw{KwTrue}{true}
\SetKwFunction{FSingle}{SingleProjection}
\SetKwFunction{FDouble}{DoubleProjection}

\title{Factoring Integer Polynomials\\by Random Projections}
\author[1]{Xuda Ye}
\author[2]{Zhihan Zhang}
\affil[1]{Department of Mathematics, Purdue University}
\affil[2]{Department of Computer Science and Operations Research, Université de Montréal}
\hypersetup{pdfauthor={Xuda Ye, Zhihan Zhang}}
\date{}

\begin{document}
\linespread{1.065}\selectfont
\thispagestyle{empty}
\maketitle
\pagestyle{fancy}

\section{Factoring integer polynomials}\label{sec:introduction}
We factor a nonzero polynomial $F\in\mathbb Z[X]$ given by its dense list
of coefficients. We bound the cost in terms of its degree and coefficient
length, measured by
\begin{equation*}
  d=\deg F\Ge 2,\qquad H=1+\lceil\log\|F\|_\infty\rceil,
\end{equation*}
where $\|F\|_\infty$ is the maximum absolute value of a coefficient.
The output consists of the signed content, the distinct primitive
irreducible factors with positive leading coefficient, and their
multiplicities. We return the content as one integer.
Constant and linear inputs take $\widetilde O(H)$ bit operations.

For fixed $d$, quasilinear dependence on $H$ already follows from
\citet{HN}. We give a bound in which the coefficient of $H$ is
$d^{1+o(1)}$ and the term independent of $H$ is $d^{13/4+o(1)}$,
up to logarithmic factors. Both small exponents depend only on $d$.

We count bit operations, including the generation of independent fair
bits, all failed trials and the writing of the output. A Las Vegas
algorithm terminates almost surely and is correct whenever
it returns. The expectation is over its random choices for each fixed
input. All logarithms are binary except $\ln$.
$\widetilde O$ hides fixed powers of logarithms of the
size parameters, in particular of $d+H$ for complete factorization.
A subscript allows the constants to depend on that parameter.

A prime $p$ is good if the primitive squarefree part of $F$ retains
its degree and remains squarefree modulo $p$. We call its monic
irreducible factors over $\mathbb F_p$ the local factors and write
$r$ for their number. Both algorithms choose a good prime of
$O(\log(d+H))$ bits during preparation and keep it through all
trials. They can also use a prescribed good prime of this size.
The expectation on the right in each theorem is over the choice
of $p$ alone and can be omitted for a prescribed prime.

\begin{maintheorem}\label{thm:single}
Algorithm~\ref{alg:single} is a Las Vegas algorithm for factoring $F$
with one random projection per trial and ordinary matrix multiplication.
Its expected bit complexity is
\begin{equation*}
  \widetilde O\bigl(\mathbb E_p\bigl[r^4\bigr]+d^2(d+H)\bigr).
\end{equation*}
\end{maintheorem}

\begin{maintheorem}\label{thm:double}
Algorithm~\ref{alg:double} is a Las Vegas algorithm for factoring $F$
with two random projections. It fixes the first throughout each trial
and resamples the second on selected local factors. Its expected bit
complexity is
\begin{equation*}
  \widetilde O\Bigl(\mathbb E_p\Bigl[
    r^{13/4}\,2^{12(\log r)^{3/4}\sqrt{\log\log(4r)}}
    +d\,2^{5\sqrt{\log d}}(d+r^2+H)\Bigr]\Bigr).
\end{equation*}
\end{maintheorem}

\begin{maincorollary}\label{cor:degree-height}
In terms of $d$ and $H$ alone, the expected bit complexities in
Theorems~\ref{thm:single} and~\ref{thm:double} are respectively
\begin{equation*}
  \widetilde O\bigl(d^4+d^2H\bigr),\qquad
  \widetilde O\Bigl(d^{13/4}\,2^{12(\log d)^{3/4}\sqrt{\log\log(4d)}}
     +d\,2^{5\sqrt{\log d}}H\Bigr).
\end{equation*}
\end{maincorollary}

\begin{proof}
For every choice of $p$ we have $r\Le d$. The bounds are
increasing in $r$, and
\begin{equation*}
  d\,2^{5\sqrt{\log d}}(d+r^2)\Le 2d^3\,2^{5\sqrt{\log d}}
  =d^{3+o(1)}=O(d^{13/4}).
\end{equation*}
The claim follows before averaging over $p$.
\end{proof}

\subsection{Comparison with earlier bounds}
The number $r$ can depend on $p$ even when $F$
is irreducible over $\mathbb Q$. For example, $X^2+1$ is irreducible
modulo $3$ and splits into two linear factors modulo $5$.

We omit logarithmic factors, including those in the chosen prime.
Heights measured by the Euclidean norm give the same bounds since
\begin{equation*}
  \|F\|_\infty\Le\|F\|_2\Le\sqrt{d+1}\,\|F\|_\infty.
\end{equation*}

\begin{table}[!htbp]
\centering
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xllcc@{}}
\toprule
Source & Scope & Bit cost & $H=O(d)$ & $H\gg d$ \\
\midrule
Zassenhaus~\citep{Zassenhaus} (1969) & Lift and search
  & $2^r d(d+H)$ & $d^2\,2^d$ & $d\,2^d H$ \\
Lenstra et al.~\citep{LLL} (1982) & Primitive
  & $d^7(d+H)^2$ & $d^9$ & $d^7H^2$ \\
Sch\"onhage~\citep{Schonhage} (1984) & Factorization
  & $d^4(d+H)^2$ & $d^6$ & $d^4H^2$ \\
Belabas et al.~\citep{BHKS} (2009) & Small prime given
  & $d^6(d+H)^2$ & $d^8$ & $d^6H^2$ \\
\midrule
van Hoeij--Novocin~\citep{HN} (2010) & Squarefree
  & $d^2r^3(d+H)$ & $d^6$ & $d^5H$ \\
van Hoeij et al.~\citep{HNH} (draft) & Monic, squarefree$^\dagger$
  & $r^6+d^2(r^2+d)(d+H)$ & $d^6$ & $d^4H$ \\
van Hoeij~\citep{Hoeij} (2013) & Tutorial
  & $r^6+\mathrm{Poly}_{\Le 5}(d,H)$ & $d^6$ & Unspecified \\
\midrule
\hyperref[prop:deterministic]{Appendix~A, degree test} & Deterministic
  & $d^{37/11+o(1)}(d+H)^2$ & $d^{59/11+o(1)}$ & $d^{37/11+o(1)}H^2$ \\
Theorem~\ref{thm:single}, one projection & Las Vegas
  & $r^4+d^2(d+H)$ & $d^4$ & $d^2H$ \\
Theorem~\ref{thm:double}, two projections & Las Vegas
  & $r^{13/4+o(1)}+d^{1+o(1)}(d+r^2+H)$ & $d^{13/4+o(1)}$ & $d^{1+o(1)}H$ \\
\bottomrule
\end{tabularx}\par
\endgroup
\caption{Bit costs with fast arithmetic, where $r$ counts the local
factors modulo $p$. Each $o(1)$ depends only on the base of its power.
The first row starts with the primitive squarefree part and its local factors at a good
prime of $O(\log(d+H))$ bits. The fourth assumes a primitive
squarefree input and a good prime $p=\widetilde O(d(d+H))$.
The first four bounds are deterministic under the stated assumptions.
The dagger refers to the discussion of the working draft below.
The last two bounds are expectations for a
prescribed good prime. Average them over $p$ if the algorithm
chooses it. Both rightmost columns use $r\Le d$. For $H\gg d$ the last
column bounds only the part of the cost that depends on $H$.}\label{tab:costs}
\end{table}
\FloatBarrier

For the Zassenhaus method we give our own bit estimate for Hensel
lifting and the subset search described by \citet[Section~2.1]{HHN}.
The search can take exponentially many trials in $r$ even on
irreducible inputs such as the Swinnerton-Dyer polynomials.

The LLL bound in Table~\ref{tab:costs} follows from
\citet[Section~3.5 and Theorem~3.6]{LLL}. In the squarefree case
the algorithm chooses the smallest prime avoiding the resultant
of the input and its derivative, then applies Berlekamp's algorithm.
The full factorization uses $O(d^5(d+H))$
operations on integers of $O(d^2(d+H))$ bits. Quasilinear integer
arithmetic gives the stated deterministic cost. The deterministic
bound of \citet{Schonhage} originally included an arbitrarily small
positive exponent loss. We use the estimate in
\citet[Section~5.3]{BHKS}. Their Corollary~5.3 gives the bound
for primitive input and a small prime preserving degree and
squarefreeness. In this row we take
$p=\widetilde O(d(d+H))$. In the proof of their Theorem~5.2
we retain the factor $p$ in the truncation bound
$p^{\widetilde\ell}\Le p\,2^{d-1}d\|F\|_2$.
Hadamard's bound then gives $O(d(d+H+\log p))=O(d(d+H))$ bits
for the resultant. The deterministic modular factorization
in Appendix~A then costs $\widetilde O(d^4(d+H))$ bit operations,
within the stated bound.
At each lifting precision Algorithm~5.1 of \citet{BHKS} treats
all coefficients of the logarithmic derivatives in one reduction.
Their Section~5.4 also considers one coefficient at a time.

The relation-finding subroutine used by \citet{Miller} assumes
exact real arithmetic at unit cost.
As \citet[Section~5.3, p.~34]{BHKS} explain, the bound on the
final relations does not justify the precision used for intermediate
computations. We therefore omit this claim from the bit comparison.

The three estimates of van Hoeij and coauthors also depend on the
number of factors at the chosen prime. For squarefree inputs the fast
arithmetic table following Theorem~7
of \citet[p.~11 of the author version]{HN} gives a term $d^2r^3H$.
See also the journal version \citep{HNJournal}.
The algorithm of \citet{HHN} limits the number of LLL switches to
$O(r^3)$. The analysis cited there as reference~7 is a working
draft \citep[pp.~1 and~16--17]{HNH} for monic squarefree inputs.
It counts $k$ coefficients of logarithmic derivatives per lifting
round. The calculation includes a term $drk(d+H)$ and gives the
estimate in the table with the qualification ``barring $k=r^2$''.
Even for $k=r^2$ this term is $dr^3(d+H)\Le d^2r^2(d+H)$
since $r\Le d$. The draft leaves open the bit cost of computing the bounds
on those coefficients by floating-point root finding.
The draft also predicts a practical cost of
$\widetilde O(r^6+(d+r^2)(d+H))$ based on the anticipated lifting
precision and number of reductions. It gives no per-input
expectation bound for this prediction.

The $r^6$ estimate in \citet{HoeijAbstract} covers only the
reduction step. In the full bound of \citet[slide~43]{Hoeij},
$\mathrm{Poly}_{\Le 5}(d,H)$ denotes a polynomial of total degree
at most five in $d,H$. It includes Hensel lifting and the construction of
the reduction input. The slide does not specify its terms in $H$.

Van Hoeij \citep[p.~14]{HoeijAbstract} conjectured that the algorithm of
\citet{HHN} needs only $\widetilde O(d+H)$ bits of lifting precision.
Our second algorithm allows individual precisions to exceed
this bound. Its cost estimate controls the sum of the precisions
weighted by the local degrees.

For example, suppose $H=O(d)$ and a prescribed good prime gives
$r\Le\sqrt d$. The terms in $r$ alone are then bounded by
$d^2$ and $d^{13/8+o(1)}$, respectively. Theorems~\ref{thm:single}
and~\ref{thm:double} give
\begin{equation*}
  \widetilde O(d^3),\qquad
  \widetilde O\bigl(d^2\,2^{5\sqrt{\log d}}\bigr),
\end{equation*}
respectively, including preparation.

The last column isolates the dependence on $H$. A term independent
of $H$ may still dominate the total cost. For bounded $r$ the
Zassenhaus estimate already gives a height term $\widetilde O(dH)$.
Its multiplier grows exponentially with $r$. Substituting $r\Le d$
gives a height term $d^5H$ in \citet{HN} and $d^4H$ in the
qualified estimate of the draft.
For $H=O(d)$ the deterministic comparison in Appendix~A has
degree exponent $59/11+o(1)$. Its dependence on $H$ is quadratic.
The multiplier of $H$ in Theorem~\ref{thm:single} is $d^2$.
In Theorem~\ref{thm:double} it is
\begin{equation*}
  d\,2^{5\sqrt{\log d}}=d^{1+5/\sqrt{\log d}}.
\end{equation*}
For every fixed $\delta>0$ this is at most $d^{1+\delta}$
once $\log d\Ge25/\delta^2$. Absorbing the finitely many smaller
degrees into the constant gives $\widetilde O_\delta(d^{1+\delta}H)$
uniformly in $H$.

In the proofs we abbreviate the two factors in Theorem~\ref{thm:double} by
\begin{equation}\label{eq:overhead}
  \Phi(x)=2^{5\sqrt{\log x}},\qquad
  \Psi(x)=2^{12(\log x)^{3/4}\sqrt{\log\log(4x)}}\qquad(x\Ge1).
\end{equation}
Both increase with $x$ and are $x^{o(1)}$. For fixed $c\Ge1$,
both ratios at $cx$ and $x$ are bounded, since the derivatives
of their logarithms with respect to $\log x$ tend to zero.
The evaluation of remainders at unequal precisions contributes
$\Phi(d)$. The factor $\Psi(r)$ comes from integer matrix multiplication.
\citet[Theorem~1.1]{OpenAIUpper} proved the arithmetic upper bound
$9/4$ over $\mathbb C$ using polynomial multiplication tensors.
\citet[Theorem~1.1]{OpenAIExact} proved the matching lower bound
for formal arithmetic circuits over every field.
This exponent is an infimum. The construction of \citet{Pass}
allows each fixed exponent above $9/4$. In Appendix~B we give
a uniform construction with an explicit bit cost, including setup.

\subsection{Recombination by projection}
Consider the squarefree part of the input. In the method of
\citet{Hoeij2002}, each factor over $\mathbb Q$ is represented by a
zero-one vector on the local factors. A lattice calculation restricts the
possible vectors. Van Hoeij proposed combining power sums with small
random integer weights and discussed recovering the factor space in a
single lattice reduction \citep[Section~2.3, items 2 and 3]{Hoeij2002}.
\citet[Section~2.3]{Belabas} discusses this strategy. NTL first tries
individual power sums and can then switch to random combinations
\citep{NTL}. \citet[Section~6.4]{KEF} give a heuristic analysis of
the tradeoff between the number of constraints and their precision.
For bivariate polynomials, \citet[Sections~2.3 and~2.4]{Lecerf}
uses random Toeplitz matrices to compress linear equations over a field
and checks the reconstructed factors by multiplication.

We use the logarithmic derivatives of \citet[Sections~3 and~5]{BHKS}.
After multiplication by the squarefree part, their sum over a true
factor has integer coefficients bounded independently of the lifting
precision. We apply one random linear functional to all the coefficient
vectors. The lattice records the rounded values in digits and gives
a large weight to carries. This keeps the entries short while preserving
integer combinations of the rows that represent true factors.
The reduced rows depend on the projection, so we need a simultaneous
probability estimate for all of them.

A small projected value usually gives a small integer multiple whose
logarithmic derivative has small centered coefficients. To bound the
rank of the resulting rows on one true factor, we take a short integer
combination vanishing on half of a set of independent coordinates.
The zeros force divisibility of a nonzero resultant. Summing over
the true factors bounds the total rank of the differences within them.

The first algorithm draws one column and reduces once per trial.
We apply the rank bound at a decreasing sequence of precisions
to sets fixed before the draw. Each step halves a bound on the
dimension of the possible differences. The second algorithm keeps
the first column and stores the surviving row space over $\mathbb F_2$.
It selects at most four times as many local factors as the excess
of this dimension over the number of true factors. It draws fresh
weights on these factors and evaluates the second column at every
index. Assigning precision
inversely proportional to local degree then controls the total size
of the lifts. Both algorithms certify the result by exact arithmetic.

Sections~\ref{sec:local}--\ref{sec:single} prove Theorem~\ref{thm:single}.
Section~\ref{sec:pivots} selects local factors for a second
projection. Sections~\ref{sec:grid} and~\ref{sec:batch} compute
remainders and linear functionals at unequal precisions.
Section~\ref{sec:double} proves Theorem~\ref{thm:double}.
Section~\ref{sec:prism} compares Prism with FLINT.
Appendix~\ref{sec:comparison} gives two comparisons with classical reduction.
Appendices~\ref{sec:matrix} and~\ref{sec:recursive} bound the bit costs
of matrix multiplication and recursive reduction.

\Needspace{12\baselineskip}
\section{Local factors and exact certification}\label{sec:local}
We first remove repetitions and choose a prime at which the distinct
factors remain coprime. The multiplicities can then be read modulo this
prime. All coefficient bounds in this section refer to the original
input, even when its squarefree part has much smaller degree.

For a nonzero integer polynomial $A$, let $\operatorname{pp}(A)$ be its
primitive part with positive leading coefficient. Take polynomial gcds
over $\mathbb Q$ in this normalization. Put
\begin{equation}\label{eq:squarefree}
  F_0=\operatorname{pp}(F),\qquad G=\gcd(F_0,F_0'),\qquad
  f=F_0/G,\qquad n=\deg f.
\end{equation}
The signed content is $F/F_0$. Over $\mathbb Q$, each irreducible
factor of $F_0$ occurs once in $f$, so $1\Le n\Le d$.

\subsection{Coefficient bounds and arithmetic}
For a polynomial $A$, we take $\|A\|_1$ and $\|A\|_2$ on its coefficient
vector. The following bound also controls partial products in the
final verification.

\begin{lemma}\label{lem:height}
If nonzero polynomials $A_j$ have product dividing a nonzero $A$
in $\mathbb Z[X]$, then
\begin{equation}\label{eq:one-norm}
  \prod_j\|A_j\|_1\Le 2^{\deg A}\|A\|_2.
\end{equation}
In particular,
\begin{equation}\label{eq:heights}
  \|G\|_1,\ \|f\|_1\Le 2^{2d+H},
  \qquad \|F_0'/G\|_1\Le 2^{3d+H}.
\end{equation}
\end{lemma}

\begin{proof}
The Mahler measure of $A$ is the absolute value of its leading
coefficient times the product of $\max(1,|\xi|)$ over its complex
roots, counted with multiplicity. It is multiplicative and at least
one on nonzero integer polynomials. Expanding the linear factors gives
$\|A\|_1\Le 2^{\deg A}M(A)$, where $M(A)$ denotes this measure.
By Jensen's formula, the logarithm of $M(A)$ is the mean of
$\log|A|$ on the unit circle. The quadratic mean inequality and Parseval's
identity give $M(A)\Le\|A\|_2$. Multiplication gives \eqref{eq:one-norm}.
Apply it to $F_0$ and $F_0'$ using
$\|F_0\|_2\Le\sqrt{d+1}\|F\|_\infty$ and
$\|F_0'\|_2\Le d\|F_0\|_2$. The quotients in \eqref{eq:heights}
are integral by Gauss's lemma.
\end{proof}

We use quasilinear integer multiplication, division and extended gcd,
and fast polynomial arithmetic as in \citet[Chapters~8--11]{MCA}.
Multiplication of polynomials of length at most $m$ with $\ell$-bit
coefficients takes $\widetilde O(m\ell)$ bit operations. Indeed, separate
the signs and pack the coefficients in blocks of
$2\ell+\lceil\log(2m)\rceil$ bits. The same cost holds over an
$\ell$-bit residue ring by reduction. For division in this ring by a polynomial
with unit leading coefficient, reverse the polynomials and invert the
reversed divisor as a power series. The update $v\mapsto v(2-av)$
doubles the number of correct coefficients of the inverse of $a$.
Over a prime field of $\ell$-bit modulus a polynomial extended gcd
has the same cost up to logarithms. Newton iteration also gives
integer square roots to a prescribed binary precision in quasilinear
time in the total bit length.

A balanced tree of monic linear factors evaluates a polynomial of length
at most $m$ at $O(m)$ points by taking remainders, in $\widetilde O(m\ell)$
bit operations. If all point differences are units, interpolation
has the same cost. For the product $V$ of the linear factors, start
at each point with its value divided by the value of $V'$ there.
At each node multiply each child sum by the opposite child product
and add. The root gives the Lagrange formula.

For integer moduli of total bit length $L$, a remainder tree reduces
an integer of length $\ell$ to all the moduli in
$\widetilde O(L+\ell)$ bits of work. For pairwise coprime moduli the
reverse tree uses extended gcds to reconstruct an integer modulo their
product in $\widetilde O(L)$ bit operations. At each level the lengths
of the products add to $O(L)$. We write $[\,\cdot\,]_P$ for coefficientwise
reduction to the interval $[-P/2,P/2)$.

\subsection{A table of primes}
A prime preserves the degree of $F_0$ exactly when it preserves the
degree of $f$, since they have the same distinct primitive factors.
Thus $p$ is good if it preserves the degree of $F_0$ and $f$ is
squarefree modulo $p$. We can choose such a prime while computing $G$.
The same table of primes allows us to test divisibility modulo a
random prime.

\begin{lemma}\label{lem:primes}
The first $1024d(d+H)$ primes can be tabulated in
$\widetilde O(d(d+H))$ bit operations. Each has $O(\log(d+H))$ bits.
Fewer than one eighth of the primes in the table divide
\begin{equation}\label{eq:exceptional}
  d\,\operatorname{lc}(F_0)\operatorname{Res}(f,F_0'/G).
\end{equation}
Let $a$ be primitive of degree between $1$ and $n$, with
$\|a\|_\infty\Le 2^{4(d+H)}$. If $a$ does not divide $f$, then fewer
than one quarter of the table primes divide $\operatorname{lc}(a)$
or make $a$ divide $f$ modulo the prime.
\end{lemma}

\begin{proof}
The Chebyshev bounds for the prime counting function and a sieve give
the size and construction cost. The integer in \eqref{eq:exceptional}
is nonzero by the definition of $G$. The Sylvester matrix has at most
$2d$ rows. By \eqref{eq:heights} and Hadamard's inequality the logarithm
of the absolute value of this integer is at most
\begin{equation*}
  \log d+H+2d(3d+H)<16d(d+H).
\end{equation*}
Each distinct prime divisor contributes at least one to this logarithm.

For the second assertion, perform pseudo-division of $f$ by $a$ over
the integers. Each cancellation increases the coefficient bound
by a factor of at most
$2\|a\|_\infty$. The remainder is nonzero by Gauss's lemma.
For any nonzero coefficient of this remainder, its product with
$\operatorname{lc}(a)$ is divisible by all the exceptional primes in
the second assertion. There are at most $n$ cancellations, so the
logarithm of the absolute value of this product is at most
\begin{equation*}
  2d+H+n\bigl(1+4(d+H)\bigr)+4(d+H)<20d(d+H).
\end{equation*}
Counting prime divisors again proves the claim.
\end{proof}

\subsection{The squarefree part and the local factors}
\begin{proposition}\label{prop:prepare}
The signed content, the polynomials in \eqref{eq:squarefree}, the table
of Lemma~\ref{lem:primes} and the monic irreducible factors of $f$ at a
good prime $p$ can be computed by a Las Vegas algorithm in expected
bit complexity
\begin{equation*}
  \widetilde O\bigl(d(d+H)\bigr).
\end{equation*}
This includes the multiplicity of every local factor in $F_0$ modulo $p$.
The algorithm uses a prescribed good prime of $O(\log(d+H))$ bits
if given and otherwise chooses one from the table.
\end{proposition}

\begin{proof}
Compute the content by integer gcds. On each attempt draw $64(d+H)$
distinct table primes uniformly without replacement. If the sample or
the reconstructed gcd fails a test, start a fresh attempt.
Reduce $F_0,F_0'$ modulo all sampled primes by remainder trees.
Use the residues to skip primes dividing $d\,\operatorname{lc}(F_0)$.
At each remaining prime compute the monic gcd of the reductions of
$F_0$ and $F_0'$. Its degree is at least $\deg G$, since the leading
coefficient of $G$ divides that of $F_0$. At a prime not dividing
\eqref{eq:exceptional}, the two quotients by $G$ remain coprime, so the
degree equals $\deg G$.

Keep all sampled primes of minimum gcd degree. Reject if
none remain or if their product is less than $2^{12(d+H)}$.
Multiply each retained monic gcd by the image of $\operatorname{lc}(F_0)$
and use centered Chinese remaindering, coefficient by coefficient.
Reject zero. Otherwise take the primitive part.

The expected number of primes dividing \eqref{eq:exceptional} in the
sample is less than one eighth of the sample size. By Markov's inequality,
with probability at least $3/4$ at least half the sample avoids these
divisors. On this event the minimum degree is $\deg G$ and the product
test succeeds. Every monic gcd of that degree is the reduction of
$G/\operatorname{lc}(G)$. The reconstructed polynomial is exactly
\begin{equation*}
  \frac{\operatorname{lc}(F_0)}{\operatorname{lc}(G)}G,
\end{equation*}
since its coefficient norm is at most $2^{2d+2H}$ by \eqref{eq:heights}.

Require that the candidate has the minimum degree and divides both
$F_0$ and $F_0'$ over $\mathbb Z$. Take the first retained prime in sampling
order and reject if it divides the leading coefficient of the candidate.
For both checks divide modulo the least power of this prime exceeding
$2^{12(d+H)}$.
Reject on a nonzero remainder. Center the quotients and reject if any
coefficient of the candidate or either quotient is at least $2^{4(d+H)}$
in absolute value. Multiply back over $\mathbb Z$ and check both identities.
The correct gcd and quotients pass by \eqref{eq:heights}.
Any accepted common divisor has degree at least $\deg G$, so it is $G$
in our normalization.

At every retained prime $q$ the two quotients $f$ and $F_0'/G$ are now
coprime modulo $q$. To see that $q$ is good, let $g$ run through the
distinct primitive irreducible factors of $F_0$ with positive leading
coefficient and denote their multiplicities by $e_g$. Then
\begin{equation*}
  f=\prod_g g,\qquad
  F_0'/G=\sum_g e_g g'\prod_{h\ne g}h.
\end{equation*}
A repeated root of $f$ in an algebraic closure of the residue field
is a repeated root of one factor or a common root of two factors.
In either case it annuls $F_0'/G$. This proves squarefreeness.
Unless a good prime was prescribed, take the retained prime used
for the division checks. In either case reduce $F_0$ and $f$ modulo
$p$ and check the degree and squarefreeness of
$f\bmod p$ directly.

A partial shuffle gives a sample of total bit length $\widetilde O(d+H)$.
To choose among $a$ possibilities, draw $\lceil\log a\rceil$ bits.
If their value is at least $a$, repeat this draw alone.
The expected number of draws is less than two.
Including modular gcds, reconstruction and the two
division checks, one attempt costs $\widetilde O(d(d+H))$ bit operations
in expectation. The success probability is at least $3/4$ on every
attempt. For any integer $K\Ge 1$, find the least power of $p$ above
$2^K$ by doubling the exponent until the power exceeds the threshold,
then using binary search. All powers have $O(K+\log p)$ bits.
Repeated squaring costs $\widetilde O(K+\log p)$ bit
operations, also when equality is allowed at the threshold.

It remains to factor $f$ over $\mathbb F_p$. First group the
factors by degree as in \citet[Section~14.2]{MCA}. Starting with
the monic associate of $f$, take the monic gcd of the remaining
polynomial with $X^{p^j}-X$ for $j=1,\ldots,n$ and remove it.
This gcd, say $a_j$, is the product of the degree $j$ factors.
Indeed an irreducible polynomial divides $X^{p^j}-X$ exactly when
its degree divides $j$, and all smaller degrees have been removed.
We know $r$ by summing $\deg(a_j)/j$.

We use the trace splitting of \citet[Algorithm~3.6]{GS}.
In each round, for each nonconstant $a_j$, draw a fresh uniform
$u$ modulo $a_j$ and compute
\begin{equation*}
  \sum_{i=0}^{j-1} u^{p^i}\pmod{a_j}.
\end{equation*}
On each degree $j$ component this trace is a surjective linear map
to $\mathbb F_p$. Indeed its values are fixed by Frobenius, and the
trace polynomial has degree $p^{j-1}<p^j$, so cannot vanish on the
whole field. The Chinese remainder theorem gives independent uniform
trace values on the components. For odd $p$ raise the trace to
the power $(p-1)/2$ modulo $a_j$. With $v$ the result, split each
current piece of $a_j$ by gcds with $v,v-1,v+1$. This separates
zero, nonzero squares and nonsquares. For $p=2$ split according
to the two trace values.
For odd $p$ a pair of distinct irreducible factors still in the
same piece fails to separate in one round with probability
\begin{equation*}
  \frac{1}{p^2}+2\biggl(\frac{p-1}{2p}\biggr)^2\Le\frac12.
\end{equation*}
For $p=2$ this probability is $1/2$.
Stop when there are $r$ pieces. After $t$ rounds the probability
of needing another is at most $\min(1,\binom r2 2^{-t})$.
Summing gives $O(\log(2d))$ expected rounds.

Compute the successive $X^{p^j}$ modulo $f$ by $p$-th powering.
The degree grouping uses $O(d)$ such powers, gcds and divisions of
degree at most $d$. In each round the traces require at most
$\sum_{a_j\ne 1}j\Le n$ further powers, and splitting uses
$O(d)$ powers and gcds. Each operation costs $\widetilde O(d)$ bits
since $\log p=O(\log(d+H))$. Drawing the residues costs
$\widetilde O(d)$ bits in expectation per round. Repeated division
of $F_0\bmod p$ by each local factor gives the multiplicities in at
most $d$ successful divisions and $r$ failed ones. Thus the finite
field computations cost $\widetilde O(d^2)$ bits in expectation.
Adding the preceding costs proves the proposition.
\end{proof}

Here $\mathcal P$ is the prime table, $c$ the signed
content and $e_i$ the multiplicity of $F_i(p)$ in $F_0\bmod p$.
Draws use fresh bits and are conditionally uniform on the indicated
sets. A \textbf{continue} restarts the innermost loop. Finite field
gcds are monic. Check good reduction for any prescribed prime.

\begin{procedure}[!htbp]
\caption{LocalFactors($F_0,f,p$)}\label{proc:LocalFactors}
Reduce $F_0,f$ modulo $p$ once\;
$n\gets\deg f$, \quad $A\gets f/\operatorname{lc}(f)\bmod p$, \quad $w\gets X\bmod(p,f)$\;
\For{$j=1,\ldots,n$}{
  $w\gets w^p\bmod(p,f)$, \quad $a_j\gets\gcd(A,w-X)$, \quad $A\gets A/a_j$ over $\mathbb F_p$\;
  Start the list for degree $j$ with $a_j$ if $a_j\ne1$ and an empty list otherwise\;
}
$r\gets\sum_j\deg(a_j)/j$\;
\While{the lists together have fewer than $r$ entries}{
  \ForEach{$j$ with $a_j\ne 1$}{
    Draw the $\deg a_j$ coefficients of $u$ independently in $\mathbb F_p$\;
    $v\gets\sum_{k=0}^{j-1}u^{p^k}\bmod a_j$ by successive $p$-th powers\;
    \eIf{$p=2$}{
      Replace each $g$ in list $j$ by its nonconstant gcds with $v,v-1$\;
    }{
      $v\gets v^{(p-1)/2}\bmod a_j$\;
      Replace each $g$ in list $j$ by its nonconstant gcds with $v,v-1,v+1$\;
    }
  }
}
Index the final entries by $F_1(p),\ldots,F_r(p)$\;
For each $i$ count the successive exact divisions of $F_0\bmod p$ by $F_i(p)$ to get $e_i$\;
\KwRet $(F_i(p),e_i)_{i=1}^r$\;
\end{procedure}

\begin{procedure}[!htbp]
\caption{Prepare($F$, optional $p$)}\label{proc:Prepare}
$d\gets\deg F$, \quad $H\gets 1+\lceil\log\|F\|_\infty\rceil$, \quad $F_0\gets\operatorname{pp}(F)$, \quad $c\gets F/F_0$\;
Sieve the first $1024d(d+H)$ primes into $\mathcal P$ (Lemma~\ref{lem:primes})\;
\While{\KwTrue}{
  Draw an ordered sample of $64(d+H)$ primes from $\mathcal P$ without replacement\;
  Reduce $F_0,F_0'$ simultaneously at all sampled primes by remainder trees\;
  Discard every $q$ dividing $d\,\operatorname{lc}(F_0)$\;
  \lIf{no prime remains}{\KwContinue}
  $g_q\gets\gcd(F_0\bmod q,F_0'\bmod q)$, \quad $t\gets\min_q\deg g_q$\;
  Keep only the $q$ with $\deg g_q=t$, preserving their order\;
  Compute the product of the retained primes using a balanced tree\;
  \lIf{this product is below $2^{12(d+H)}$}{\KwContinue}
  $B\gets$ centered CRT of $(\operatorname{lc}(F_0)\bmod q)g_q$ over the retained primes\;
  \lIf{$B=0$}{\KwContinue}
  $G\gets\operatorname{pp}(B)$, \quad $q\gets$ first retained prime\;
  \lIf{$\deg G\ne t$ or $q\mid\operatorname{lc}(G)$}{\KwContinue}
  $Q\gets$ least power of $q$ exceeding $2^{12(d+H)}$\;
  Divide $F_0,F_0'$ by $G$ modulo $Q$, taking centered quotients $f,v$\;
  \lIf{either remainder is nonzero or $\max\{\|G\|_\infty,\|f\|_\infty,\|v\|_\infty\}\Ge 2^{4(d+H)}$}{\KwContinue}
  \lIf{$Gf=F_0$ and $Gv=F_0'$ over $\mathbb Z$}{\KwBreak}
}
\lIf{no prime was prescribed}{$p\gets q$}
\lIf{$p\mid\operatorname{lc}(f)$ or $\gcd(f\bmod p,f'\bmod p)\ne 1$}{abort with an invalid prime error}
$(F_i(p),e_i)_{i=1}^r\gets$ \CallProc{LocalFactors}($F_0,f,p$)\;
\KwRet $c,f,p,(F_i(p),e_i)_{i=1}^r,\mathcal P$\;
\end{procedure}

\FloatBarrier

\subsection{Lifting and recombination}
Fix the output of Proposition~\ref{prop:prepare}. For $P=p^a$
with $a\Ge1$ write $F_i(P)$ for the monic lifts of the $r$ distinct
monic irreducible factors $F_i(p)$ of $f$ modulo $p$. Their degrees
are $m_i$. They satisfy
\begin{equation}\label{eq:lift}
  f\equiv\operatorname{lc}(f)\prod_{i=1}^r F_i(P)\pmod P.
\end{equation}

\begin{lemma}\label{lem:lift}
The lifts in \eqref{eq:lift} are unique and compatible under reduction
to smaller powers. Given $f$ modulo $P$, including its leading
coefficient, all lifts and the products in a balanced tree on them
can be computed in $\widetilde O(n\log P)$ bit operations.
\end{lemma}

\begin{proof}
Form a binary product tree of height $O(\log(2r))$ modulo $p$.
Start at its root with $f/\operatorname{lc}(f)$ modulo $P$.
Suppose a monic parent has already been lifted. Write $a,b$ for its
two monic child factors known modulo $p^k$. Take monic representatives
at the next precision $p^{k'}$, where $p^{k'}=\min(p^{2k},P)$.
If $E$ is the parent minus $ab$ at this precision, choose corrections
\begin{equation*}
  \delta a=E b^{-1}\bmod a,\qquad
  \delta b=E a^{-1}\bmod b.
\end{equation*}
The inverses exist since the reductions are coprime. As $E$ vanishes
modulo $p^k$, the inverses at precision $p^k$ suffice for these
corrections. Both corrections vanish modulo $p^k$, so their product
vanishes modulo $p^{k'}$.
The polynomial $b\,\delta a+a\,\delta b$ agrees with $E$ modulo both
$a$ and $b$ and has degree below $\deg(ab)$. The Chinese remainder
theorem gives equality and uniqueness of the corrections.
Reducing any lift to a smaller power therefore gives the unique lift there.

Compute the initial inverses by extended gcd over $\mathbb F_p$.
After correcting both factors, denote them again by $a,b$.
Replace the old inverse $v$ of $b$ modulo $a$ by $v(2-bv)$ in the
new quotient ring. The old error is still zero modulo $p^k$, and
the update squares it. Apply the same argument to the other inverse.
The work at a node is quasilinear in its degree times $\log P$.
At each tree level the sum of the degrees is at most $n$.
If $f$ is given over the integers, its initial reduction costs
$\widetilde O(n(d+H+\log P))$ by \eqref{eq:heights}.
\end{proof}

The procedures below use the output of \CallProc{Prepare}, with
$n=\deg f$ and $m_i=\deg F_i(p)$. The input $P$ for the tree
is a power of $p$. At a split both corrections use the old pair of
children. The inverse updates use the new pair.

\begin{procedure}[!htbp]
\caption{LiftTree($P$)}\label{proc:LiftTree}
Build a balanced product tree on the $F_i(p)$ over $\mathbb F_p$\;
Set its root to $f/\operatorname{lc}(f)\bmod P$\;
\ForEach{internal node $T$ in order of increasing depth}{
  Let $a,b$ be its two children modulo $p$\;
  $v\gets b^{-1}\bmod(p,a)$, \quad $w\gets a^{-1}\bmod(p,b)$, \quad $Q\gets p$\;
  \While{$Q<P$}{
    $Q\gets\min(Q^2,P)$, \quad $E\gets T-ab\bmod Q$\;
    $(a,b)\gets\bigl(a+(Ev\bmod a),b+(Ew\bmod b)\bigr)$ over $\mathbb Z/Q\mathbb Z$\;
    $v\gets v(2-bv)\bmod(Q,a)$, \quad $w\gets w(2-aw)\bmod(Q,b)$\;
  }
  Store $a,b$ as the two children of $T$ modulo $P$\;
}
\KwRet the tree with leaves $F_i(P)$ as in \eqref{eq:lift}\;
\end{procedure}

Each primitive irreducible factor $g$ of $f$ with positive leading
coefficient determines a block of indices, namely those $i$ for which
$F_i(p)$ divides $g$ modulo $p$. All these blocks are nonempty and
partition the indices, since the degree is preserved and $f$ is
squarefree modulo $p$. In particular every local multiplicity in a
block equals the multiplicity of $g$ in $F_0$. If $r=1$, then $f$
is irreducible and the recorded multiplicity suffices.

For the block $C$ of $g$, uniqueness in Lemma~\ref{lem:lift} gives
\begin{equation}\label{eq:block}
  g\equiv\operatorname{lc}(g)\prod_{i\in C}F_i(P)\pmod P.
\end{equation}
Call these sets the true blocks and write $t$ for their number. For each such $C$ let $w_C$
be its indicator. Write $W\subseteq\mathbb Q^r$ and
$W_2\subseteq\mathbb F_2^r$ for the spaces of vectors constant on
each block. The $t$ indicators form a basis in either field.

Write $T\equiv 0\bmod(P,F_i(P))$ when the reduction of $T$ modulo
$P$ is divisible by $F_i(P)$. In \citet[(2.14) and Section~3.3]{LLL}
the degree of one local factor multiplies the lifting precision in
the resultant bound. For several factors at a common precision,
\citet[Section~3.2]{BHKS} add their degrees. We allow the powers
within one block to differ.

\begin{lemma}\label{lem:resultant}
Let $I$ be a subset of the block of $g$. For each $i\in I$ let $P_i$
be a positive power of $p$. If $T\in\mathbb Z[X]$ vanishes modulo
$(P_i,F_i(P_i))$ for all $i\in I$, then
\begin{equation}\label{eq:resultant}
  \prod_{i\in I}P_i^{m_i}\mid \operatorname{Res}(g,T).
\end{equation}
\end{lemma}

\begin{proof}
We may suppose $T\ne 0$. The leading coefficient of $g$ is a
$p$-adic unit. Thus $\mathbb Z_p[X]/(g)$ is free of rank $\deg g$
over the $p$-adic integers. By compatibility, \eqref{eq:block} lifts
to a product over $\mathbb Z_p$ whose monic factors are pairwise
coprime. The Chinese remainder theorem decomposes the quotient into
the corresponding free modules of ranks $m_i$.
On component $i\in I$ every entry of the matrix of multiplication by
$T$ is divisible by $P_i$. The determinant on this component is
divisible by $P_i^{m_i}$. The product of all component determinants
is $\operatorname{Res}(g,T)/\operatorname{lc}(g)^{\deg T}$, by the
norm formula for a monic polynomial. Taking $p$-adic valuations proves
\eqref{eq:resultant}.
\end{proof}

\subsection{Exact certification}
We use the containment criterion of \citet[Lemma~2.8]{Hoeij2002}
and \citet[Lemmas~3.3 and~3.4]{BHKS}. For grouping by equal
columns followed by trial division, see \citet[Section~3.6]{HHN}.
Here we bound the cost of a product test even on rejected groups.

Let rows over $\mathbb Q$ or $\mathbb F_2$ span a space $V$
containing all the block indicators.
Group the indices by equality of the columns of this list of rows.
Two columns agree precisely when the corresponding coordinates agree
on $V$. This criterion does not require a choice of basis.

Use a power $P>2^{8(d+H)}$ of the good prime. For each group $C$ form
\begin{equation}\label{eq:candidate}
  a_C=\operatorname{pp}\biggl(
    \biggl[\operatorname{lc}(f)\prod_{i\in C}F_i(P)\biggr]_P
  \biggr),
\end{equation}
rejecting a zero residue before taking its primitive part.
Require degree $\sum_{i\in C}m_i$, leading coefficient dividing
$\operatorname{lc}(f)$, and
\begin{equation}\label{eq:candidate-test}
  \|a_C\|_\infty\Le 2^{4(d+H)},\qquad
  a_C\equiv\operatorname{lc}(a_C)\prod_{i\in C}F_i(p)\pmod p.
\end{equation}
Require that the recorded multiplicities agree within each group.

For a positive integer $b$ write $\operatorname{bits}(b)=1+\lfloor\log b\rfloor$.
Before forming the integer product, check
\begin{equation}\label{eq:norm-test}
  \sum_C\operatorname{bits}(\|a_C\|_1)
  \Le 3n+\operatorname{bits}(\|f\|_\infty)+\operatorname{bits}(n).
\end{equation}
Reject if any test fails. Finally accept precisely when
$\prod_C a_C=f$ in $\mathbb Z[X]$.

\begin{lemma}\label{lem:certificate}
Suppose $V$ contains all block indicators. The test accepts precisely
when $V$ is their span, namely $W$ over $\mathbb Q$ or $W_2$ over
$\mathbb F_2$. It then gives the irreducible factors of $f$ with their
multiplicities in $F_0$.
Given the groups and lifts, the tests cost $\widetilde O(n\log P)$
bit operations, including on rejection.
\end{lemma}

\begin{proof}
A block indicator separates any two indices in different blocks.
As these indicators belong to $V$, each group is contained in one
block. If the product test succeeds, each $a_C$ divides $f$.
By unique factorization it is a product of whole irreducible factors
of $f$. Its image in \eqref{eq:candidate-test} therefore makes $C$ a
union of blocks. The blocks are disjoint, so $C$ is a single block.
Every row is then constant on each block, hence in the span
of the indicators.
The common multiplicity is correct by the choice of $p$.

If the indicators span $V$, the groups are exactly the blocks. For the block of $g$,
\eqref{eq:block} shows that the residue inside \eqref{eq:candidate}
represents $(\operatorname{lc}(f)/\operatorname{lc}(g))g$.
By \eqref{eq:one-norm} and \eqref{eq:heights} its magnitude in every
coefficient is at most $2^{4d+2H}<P/2$. Thus centering is exact and
$a_C=g$. Applied to $f$, \eqref{eq:one-norm} gives
\begin{equation*}
  \prod_C\|a_C\|_1\Le 2^n\sqrt{n+1}\,\|f\|_\infty.
\end{equation*}
Since $\operatorname{bits}(b)\Le 1+\log b$ and there are at most $n$
factors, this gives \eqref{eq:norm-test}. All the other tests follow
from the block description.

The groups are disjoint and their degrees sum to $n$. Product trees
compute all the modular products in $\widetilde O(n\log P)$ bits of
work. Taking contents, testing the leading coefficients and computing
the norms have the same bound. If \eqref{eq:norm-test} holds, the
one-norm of every partial product is at most the product of the
one-norms of its factors. By \eqref{eq:heights}, all intermediate
coefficients thus have $O(d+H)$ bits. A final product tree costs
$\widetilde O(n(d+H))$ bit operations, within the stated bound.
\end{proof}

Fix the lifted tree at $P>2^{8(d+H)}$. For \CallProc{Certify} the
row space must contain every block indicator. We count the sorting
cost separately in each algorithm.
The rows of $Z$ may be integer vectors spanning over $\mathbb Q$ or
binary vectors spanning over $\mathbb F_2$. The symbol $\bot$ denotes failure. Each product of a list of
polynomials is computed by a balanced tree. For modular products,
reduce at every node modulo the indicated power of $p$.

\begin{procedure}[!htbp]
\caption{Candidate($C$)}\label{proc:Candidate}
$g\gets\bigl[\operatorname{lc}(f)\prod_{i\in C} F_i(P)\bigr]_P$ as in \eqref{eq:candidate}\;
\lIf{$g=0$ or the $e_i$ on $C$ are unequal}{\KwRet $\bot$}
$a\gets\operatorname{pp}(g)$\;
\lIf{$\deg a\ne\sum_{i\in C}m_i$ or $\operatorname{lc}(a)\nmid\operatorname{lc}(f)$}{\KwRet $\bot$}
\lIf{$\|a\|_\infty>2^{4(d+H)}$ or $a\not\equiv\operatorname{lc}(a)\prod_{i\in C}F_i(p)\pmod p$}{\KwRet $\bot$}
\KwRet $a$ and the common multiplicity on $C$\;
\end{procedure}

\begin{procedure}[!htbp]
\caption{Certify($Z$)}\label{proc:Certify}
Sort the columns of $Z$ lexicographically and group the indices of equal columns\;
\ForEach{class $C$}{
  Apply \CallProc{Candidate}($C$), returning $\bot$ immediately on failure\;
  Store the returned pair $(a_C,e_C)$\;
}
\lIf{$\sum_C\operatorname{bits}(\|a_C\|_1)>3n+\operatorname{bits}(\|f\|_\infty)+\operatorname{bits}(n)$}{\KwRet $\bot$}
\lIf{$\prod_C a_C\ne f$ in $\mathbb Z[X]$}{\KwRet $\bot$}
\KwRet $c$ and the pairs $(a_C,e_C)$\;
\end{procedure}

\FloatBarrier

To obtain the Zassenhaus bound in Table~\ref{tab:costs}, start with
$f$ and its local factors at a good prime of $O(\log(d+H))$ bits. Lift once
to the least power $P>2^{8(d+H)}$. Among the remaining indices try
nonempty proper subsets in order of increasing total degree. For
each subset and its complement in the remaining set, form the two
primitive parts in \eqref{eq:candidate}. Omit the common multiplicity
test, since the complement may contain several blocks. Accept a split if their
product equals the remaining polynomial in $\mathbb Z[X]$.

For any union of blocks the same bound $2^{4d+2H}$ as above gives
exact recovery. Conversely, each candidate retains its prescribed
local factors modulo $p$ since its leading coefficient before taking
the primitive part is $\operatorname{lc}(f)$, a unit modulo $p$.
Thus the first successful subset gives an irreducible factor.
Remove its indices and continue. If no split succeeds, the remainder
is irreducible.

With $j$ indices left there are fewer than $2^j$ tests. Even scanning
all subsets once per possible degree costs $\widetilde O(2^j d^2)$
bit operations. Each success decreases $j$, so the total number of
tests is less than $2^{r+1}$. The lift and each test separately cost
$\widetilde O(d(d+H))$ bit operations
by Lemma~\ref{lem:lift} and the product bounds above. Even rejected
candidates have $O(d+H)$-bit coefficients by centering.
For a prescribed good prime, adding the expected cost of
Proposition~\ref{prop:prepare} gives the same overall bound
$\widetilde O(2^r d(d+H))$ for complete factorization.

\Needspace{12\baselineskip}
\section{A random projection of logarithmic derivatives}\label{sec:projection}
We seek integer rows whose span over $\mathbb Z$ contains the block
indicators. Reducing such rows modulo two preserves the containment
needed in Lemma~\ref{lem:certificate}. Assume $r\Ge 2$. At a fixed power $P$ of the good prime
abbreviate $F_i(P)$ to $F_i$.
Following \citet[Sections~3 and~5]{BHKS}, differentiate the product
in \eqref{eq:lift} one factor at a time. Set
\begin{equation}\label{eq:derivatives}
  D_i=\operatorname{lc}(f) F_i'\prod_{j\ne i} F_j\pmod P.
\end{equation}
Identify polynomials of degree below $n$ with their coefficient vectors
in increasing degree order. Write $D(z;P)=\sum_i z_iD_i\bmod P$
for $z\in\mathbb Z^r$.

\begin{lemma}\label{lem:derivatives}
On the component modulo $(P,F_i)$ the derivative $f'$ is a unit and
\begin{equation}\label{eq:component}
  \sum_j z_j D_j\equiv z_i f'\pmod{(P,F_i)}
  \qquad(z\in\mathbb Z^r).
\end{equation}
For the block $C$ belonging to $g$,
\begin{equation}\label{eq:block-sum}
  \sum_{i\in C}D_i\equiv fg'/g\pmod P,\qquad
  \|fg'/g\|_\infty\Le n^2\|f\|_\infty.
\end{equation}
\end{lemma}

\begin{proof}
Since $f$ is squarefree modulo $p$, the inverse of $f'$ exists modulo
$(p,F_i(p))$ and lifts to every power. By \eqref{eq:lift},
$\sum_j D_j\equiv f'\pmod P$. On component $i$, all terms except
$D_i$ vanish.
Differentiating \eqref{eq:block} and multiplying by $f/g$ gives the
block identity.

The coefficient estimate is the radius-one case of the bound in
\citet[Section~3.4]{HHN}. Over $\mathbb C$, the polynomial $fg'/g$
is the sum of $f/(X-\xi)$ over
the roots $\xi$ of $g$. Each quotient has coefficient norm at most
$n\|f\|_\infty$. Indeed, if $|\xi|\Le1$, synthetic division from the
leading end adds at most $\|f\|_\infty$ to the bound at each step.
If $|\xi|>1$, start with the constant term and divide by $\xi$ at each
step. The same bound follows. Summing over at most $n$ roots proves
\eqref{eq:block-sum}.
\end{proof}

\subsection{The reduction bound}
The choice of matrix multiplication algorithm affects the extraction
of rows. For matrices of order $m$ with $b$-bit integer entries we
use a bit bound $\widetilde O(\mathcal M(m)b)$, with
\begin{equation}\label{eq:matrix-cost}
  \mathcal M(m)=m^3\qquad\text{or}\qquad
  \mathcal M(m)=m^{9/4}\Psi(m).
\end{equation}
The first bound follows by three nested loops. Each sum of products
has $O(b+\log(2m))$ bits. Proposition~\ref{prop:integer-product} in
Appendix~\ref{sec:matrix} gives the second bound, including construction.
In both cases \eqref{eq:overhead} gives, for $1\Le j\Le m$ and any
fixed positive integer $c$,
\begin{equation}\label{eq:matrix-growth}
  \mathcal M(j)\Le (j/m)^{9/4}\mathcal M(m),\qquad
  \mathcal M(cm)=O(\mathcal M(m)).
\end{equation}

Start the recursion at size $M=2^{\lceil\log(3r)\rceil}$ and put
$\ell=\log M$ and $\ell_0=\lceil\log(2\ell)\rceil$. For a size $u>2$
the next size $v$ is determined by
\begin{equation}\label{eq:sizes}
  \tau=\log(M/u),\qquad
  \sigma=\min\{\log u-1,\ell_0+\lceil\tau/64\rceil\},\qquad
  v=u/2^\sigma.
\end{equation}
Let $k$ count the changes of size from $M$ to $2$, and put
$\Lambda=32^k$. Each change except possibly the last increases
$\tau$ by at least $\ell_0+\tau/64$. Thus $k=O(\log(2\ell))$
and $\Lambda=\log^{O(1)}(2r)$.

\begin{proposition}\label{prop:retention}
Let $A_0$ be a lower triangular integer matrix of order $m\Le3r$
with positive diagonal. Suppose its Euclidean operator norm and
inverse norm satisfy
\begin{equation}\label{eq:root-norm}
  \max\{\|A_0\|,\|A_0^{-1}\|\}\Le 2^{512M\Lambda}.
\end{equation}
In $\widetilde O(r\mathcal M(r))$ bit operations one can apply
a unimodular change of rows and retain just the transformed rows
of Euclidean norm at most $2^{12\Lambda r}$. Their integer span
contains every vector in the original row lattice of norm at most
$3r^2$.
\end{proposition}

Appendix~\ref{sec:recursive} proves Proposition~\ref{prop:retention}.
It uses dyadic approximations to choose integer row operations and
applies the resulting change to the input exactly.

\subsection{One random column}
Put $D_p=d+\lceil\log p\rceil+H$ and $L=\Lambda r$. For $1\Le j\Le r$
set
\begin{equation}\label{eq:scales}
  R=2^{12L},\qquad J_j=2^{32Lj},\qquad S_j=2^{256L(j+1)},\qquad
  \pi_j=5\cdot 2^{-18Lj}.
\end{equation}
Write $J=J_r$ and $S=S_r$. We use the smaller indices only in the
proof. Taking logarithms and using $L\Ge r\Ge2$ gives
\begin{equation}\label{eq:scale-gaps}
  (4R+1)^j\Le 2^{14Lj},\qquad 8J_j^2(1+2r)R<S_j.
\end{equation}

Take $P\Ge 8n^3\|f\|_\infty S$ and set
\begin{equation}\label{eq:range}
  L_0=\biggl\lfloor\frac{P}{4n^3\|f\|_\infty S}\biggr\rfloor.
\end{equation}
Draw the $n$ entries $u_0,\ldots,u_{n-1}$ independently and uniformly from
$\{0,\ldots,L_0-1\}$. The projection is the column with entries
\begin{equation}\label{eq:first}
  \theta_i=\frac{\langle u,D_i\rangle}{P}\pmod 1
  \qquad(1\Le i\Le r).
\end{equation}
Changing a coefficient representative in \eqref{eq:derivatives} does
not affect this definition. We use the representatives in $[0,1)$.
For each block $C$, \eqref{eq:block-sum} gives
\begin{equation}\label{eq:distance-block}
  \operatorname{dist}\biggl(\sum_{i\in C}\theta_i,\mathbb Z\biggr)
  \Le\frac{n^3 L_0\|f\|_\infty}{P}\Le\frac{1}{4S}.
\end{equation}

\begin{lemma}\label{lem:projection}
Given the lifted tree of Lemma~\ref{lem:lift}, all $r$ pairings in
\eqref{eq:first} can be computed modulo $P$ in
$\widetilde O(n\log P)$ bit operations for any $u$ modulo $P$.
\end{lemma}

\begin{proof}
At the root place the functional
$T\mapsto\operatorname{lc}(f)\langle u,T\rangle$ on polynomials of
degree below $n$. At a node with two children, give each child the
parent functional applied to its argument times the sibling product.
The argument at a child has degree below the degree of its own product.
If the parent weights are $a_j$ and the sibling coefficients are $b_k$,
the new weights are $\sum_k a_{j+k}b_k$. One convolution with the
reversed sibling coefficients computes them all.

On reaching leaf $i$, evaluate the functional on $F_i'$. The sibling
products on this path multiply to $\prod_{j\ne i}F_j$, so the result
is $\langle u,D_i\rangle$ by \eqref{eq:derivatives}. The degrees at
each level sum to at most $n$. Quasilinear multiplication modulo $P$
gives the bound.
\end{proof}

\begin{procedure}[!htbp]
\caption{Pairings($u$)}\label{proc:Pairings}
Use the tree from \CallProc{LiftTree}($P$) and work modulo $P$\;
Assign the weights $\operatorname{lc}(f)u$ to the root\;
\ForEach{nonroot node of degree $m$ in order of increasing depth}{
  Let $(a_j)_j$ be the parent weights and $\sum_k b_k X^k$ the sibling product\;
  Assign $\bigl(\sum_k a_{j+k}b_k\bigr)_{0\Le j<m}$ by reversed convolution\;
}
At leaf $i$ pair its weights with the coefficients of $F_i(P)'$ in increasing order\;
\KwRet these $r$ residues $\langle u,D_i\rangle\bmod P$ with $D_i$ from \eqref{eq:derivatives}\;
\end{procedure}

\subsection{Short rows from one or two columns}
Let $x_1,\ldots,x_a$ be rational columns of length $r$ modulo one,
where $a=1$ or $2$. Form the matrix
$A=(A_{ic})\in(\mathbb Z/S\mathbb Z)^{r\times a}$ by rounding,
\begin{equation}\label{eq:round-input}
  A_{ic}=\lfloor S(x_c)_i+1/2\rfloor\bmod S,\qquad
  B=2^{256\Lambda(r+1)},\qquad B^r=S.
\end{equation}
Writing $A$ in base $B$ reduces the bit length of each entry from
$O(\Lambda r^2)$ to $O(\Lambda r)$. For each column $c$ let
$A_c\in\mathbb Z^{r\times r}$ have in row $i$ the $r$ digits of the
least nonnegative representative of $A_{ic}$, units first.
Let $N$ have ones on the superdiagonal and zeros elsewhere. Put
$C_B=B I_r-N$ and $E=\operatorname{diag}(1,2^{13L},\ldots,2^{13L})$
of order $r$. Use the integer row basis
\begin{equation}\label{eq:basis}
  \mathcal B=
  \begin{pmatrix}
    I_r & A_1E & \cdots & A_aE\\
    0   & C_BE &        & 0\\
    \vdots &   & \ddots & \\
    0   & 0    &        & C_BE
  \end{pmatrix},
\end{equation}
with one lower diagonal block per column. Reversing the order of
both rows and coordinates makes the basis lower triangular.

\begin{lemma}\label{lem:digits}
The reversed basis satisfies \eqref{eq:root-norm}. In the original
coordinate order, the lattice vectors of norm at most $R$ correspond
isometrically to the integer vectors $(z,y)$ of norm at most $R$
satisfying
\begin{equation}\label{eq:digits}
  y\equiv z A\pmod S,\qquad z\in\mathbb Z^r,\qquad y\in\mathbb Z^a.
\end{equation}
Insert $r-1$ zeros after each coordinate of $y$ to obtain the
lattice vector.
\end{lemma}

\begin{proof}
The row lattice of $C_B$ lies in the kernel of
$v\mapsto\sum_{j=1}^r B^{j-1}v_j\bmod S$. The determinant $B^r$
and surjectivity show that both have index $S$ in $\mathbb Z^r$.
They are equal. In each digit block, all coordinates after the
first are multiples of $2^{13L}>R$. They must vanish on a short
vector. The kernel identity now gives \eqref{eq:digits} in both
directions, and inserting zeros preserves the norm.

The order is $m=(a+1)r\Le3r$. Every entry of $\mathcal B$ is bounded
in magnitude by $B2^{13L}$. Its inverse has lower diagonal blocks
$E^{-1}C_B^{-1}$ and top off-diagonal blocks $-A_c C_B^{-1}$.
The column sums of
$C_B^{-1}=\sum_{j=0}^{r-1}B^{-j-1}N^j$ are at most $1/(B-1)$,
so all inverse entries have magnitude at most one.
Reversal preserves both norms, and
$\log(mB2^{13L})\Le512M\Lambda$ by $M\Ge3r$ and $r\Ge2$.
\end{proof}

Apply Proposition~\ref{prop:retention} to the reversed basis and
undo the coordinate reversal. Let $Z$ consist of the first $r$
coordinates of the retained rows.

\begin{proposition}\label{prop:rows}
Suppose that in each column the sum over every true block has distance
at most $1/(4S)$ from an integer. Then $Z$ has at most $r+a$ rows
and their integer span contains every block indicator. Each row $z$
satisfies
\begin{equation}\label{eq:distance}
  \|z\|_\infty\Le R,\qquad
  \operatorname{dist}(\langle z,x_c\rangle,\mathbb Z)
  \Le(1+r)R/S\qquad(1\Le c\Le a).
\end{equation}
For entries given as $O(K)$-bit fractions, the bit cost is
$\widetilde O(rK+r\mathcal M(r))$.
\end{proposition}

\begin{proof}
For each block indicator take the centered residues of its product
with $A$. Each has magnitude at most $1/4+r/2$ by
\eqref{eq:round-input} and the hypothesis. This gives a vector
in \eqref{eq:digits} of norm at most $3r^2\Le R$.
Lemma~\ref{lem:digits} and Proposition~\ref{prop:retention} express it,
with zeros inserted, as an integer combination of retained rows.
Projecting onto the first $r$ coordinates proves the containment.
Before projection these rows are independent, and only $r+a$ coordinates
can be nonzero. This proves the row count.

For a retained row each $|y_c|$ is at most $R$. Rounding changes
the pairing with $Sx_c$ by at most $rR/2$ modulo $S$. Division by $S$
gives \eqref{eq:distance}. The $O(r)$ rounding operations cost
$\widetilde O(rK+r^3)$ since $\log S=O(\Lambda r^2)$.
Writing \eqref{eq:basis} costs $\widetilde O(r^3)$ bits.
Proposition~\ref{prop:retention} and \eqref{eq:matrix-cost} give
the stated total.
\end{proof}

\begin{procedure}[!htbp]
\caption{Scales($r,p,d,H$)}\label{proc:Scales}
$\ell\gets\lceil\log(3r)\rceil$, \quad $\ell_0\gets\lceil\log(2\ell)\rceil$, \quad $M\gets2^\ell$, \quad $u\gets M$, \quad $\Lambda\gets1$\;
\While{$u>2$}{
  $\sigma\gets\min\{\log u-1,\ell_0+\lceil\log(M/u)/64\rceil\}$ as in \eqref{eq:sizes}\;
  $u\gets u/2^\sigma$, \quad $\Lambda\gets32\Lambda$\;
}
$D_p\gets d+\lceil\log p\rceil+H$, \quad $L\gets\Lambda r$, \quad $R\gets2^{12L}$, \quad $S\gets2^{256L(r+1)}$\;
\KwRet $D_p,L,\Lambda,R,S$\;
\end{procedure}

\begin{procedure}[!htbp]
\caption{ShortRows($x_1,\ldots,x_a$)}\label{proc:ShortRows}
Use $a\in\{1,2\}$, the output of \CallProc{Scales} and the chosen product in \eqref{eq:matrix-cost}\;
$B\gets 2^{256\Lambda(r+1)}$, \quad $E\gets\operatorname{diag}(1,2^{13L},\ldots,2^{13L})$ of order $r$\;
$C_B\gets B I_r$ with $-1$ on the superdiagonal\;
\For{$c=1,\ldots,a$}{
  \For{$i=1,\ldots,r$}{
    $v\gets\lfloor S(x_c)_i+1/2\rfloor\bmod S$ in $[0,S)$\;
    Set row $i$ of $A_c$ to the $r$ base-$B$ digits of $v$, units first\;
  }
}
Form \eqref{eq:basis} with top blocks $I_r,A_1E,\ldots,A_aE$ and lower diagonal blocks $C_BE$\;
Reverse rows and coordinates to get $A_0$ and compute $U\gets$ \CallProc{ReduceRows}($A_0,r$)\;
Form $UA_0$ exactly, reverse the coordinates and delete every row $b$ with $\sum_j b_j^2>R^2$\;
\KwRet the matrix of the first $r$ columns of the remaining rows\;
\end{procedure}

\FloatBarrier

\subsection{A simultaneous bound}
The rows in \eqref{eq:distance} depend on the projected columns.
We first estimate the probability of a short pairing for a fixed
row and then sum over a set chosen before the projection.

\begin{lemma}\label{lem:circle}
Let $X_0$ be a random variable modulo one and let $M_1\Ge 2$ be an integer.
If
\begin{equation*}
  \Bigl|\mathbb E\bigl[\exp(2\pi\mathrm i kX_0)\bigr]\Bigr|\Le\frac{1}{2M_1}
  \qquad(1\Le k<M_1),
\end{equation*}
then
\begin{equation*}
  \Pr\bigl\{\operatorname{dist}(X_0,\mathbb Z)\Le 1/(4M_1)\bigr\}<5/M_1.
\end{equation*}
\end{lemma}

\begin{proof}
Expanding the square in the Fej\'er kernel gives
\begin{equation*}
  \mathbb E\Biggl[\frac1{M_1}
    \biggl|\sum_{j=0}^{M_1-1}\exp(2\pi\mathrm i jX_0)\biggr|^2\Biggr]
  \Le 1+\frac1{M_1}\sum_{k=1}^{M_1-1}(1-k/M_1)<2.
\end{equation*}
Near zero the kernel satisfies
\begin{equation*}
  \frac{\sin^2(\pi M_1y)}{M_1\sin^2(\pi y)}\Ge \frac{4M_1}{\pi^2}
  \qquad\bigl(0<|y|\Le 1/(4M_1)\bigr).
\end{equation*}
Indeed, $|\sin(\pi M_1y)|\Ge 2M_1|y|$ in this interval and the denominator
is at most $M_1\pi^2y^2$. At zero the kernel equals $M_1$.
Markov's inequality gives the upper bound $\pi^2/(2M_1)<5/M_1$.
\end{proof}

Fix the lifts and the range in \eqref{eq:range}.
For $1\Le j\Le r$ let $b_j$ be the largest power of $p$ at most
$S/S_j$, allowing one, and put $P_j'=P/b_j$. Since
$P\Ge8n^3\|f\|_\infty S$, each $P_j'$ is a positive power of $p$.

\begin{proposition}\label{prop:simultaneous}
Fix $j$ and a set $\mathcal A\subset\mathbb Z^r$ of at most
$(4R+1)^j$ rows before drawing $u$. With probability at least
$1-\pi_j$ the following holds for every $z\in\mathcal A$. If
\begin{equation}\label{eq:probability}
  \operatorname{dist}(\langle z,\theta\rangle,\mathbb Z)
  \Le (1+2r)R/S,
\end{equation}
then there are an integer $q$ and a polynomial $T$ with
\begin{equation}\label{eq:witness}
  1\Le q<J_j,\qquad T=[D(qz;P_j')]_{P_j'},\qquad
  \|T\|_\infty\Le 2^{10D_p+600Lj}.
\end{equation}
\end{proposition}

\begin{proof}
Multiplying \eqref{eq:first} by $b_j$ gives the same pairing at
$P_j'$ with the original weights, by compatibility of the lifts.
For a row passing \eqref{eq:probability}, \eqref{eq:scale-gaps} gives
\begin{equation*}
  \operatorname{dist}\biggl(\frac{\langle u,D(z;P_j')\rangle}{P_j'},
    \mathbb Z\biggr)
   \Le (1+2r)R/S_j<1/(4J_j).
\end{equation*}
The floor in \eqref{eq:range} has argument at least two. Since
$b_j>S/(pS_j)$, \eqref{eq:heights} and $\log S_j\Le512Lj$ imply
\begin{equation*}
  P_j'J_j/L_0\Le 8n^3\|f\|_\infty p S_jJ_j
  \Le 2^{10D_p+600Lj}.
\end{equation*}

Fix a row with no solution to \eqref{eq:witness}. Let $x_l$ be
the coefficient of $X^l$ in $D(z;P_j')$ divided by $P_j'$ modulo one.
For every $1\Le k<J_j$ there is an $l$ with
$\operatorname{dist}(kx_l,\mathbb Z)>J_j/L_0$, since otherwise
$q=k$ works. Independence and the geometric sum in that coordinate
give
\begin{equation*}
  \Biggl|\mathbb E\Biggl[\exp\biggl(2\pi\mathrm i k\sum_i u_ix_i\biggr)\Biggr]\Biggr|
  \Le\frac{1}{2L_0\operatorname{dist}(kx_l,\mathbb Z)}<\frac1{2J_j}.
\end{equation*}
Here $|\sin(\pi y)|\Ge2\operatorname{dist}(y,\mathbb Z)$.
Lemma~\ref{lem:circle} with $M_1=J_j$ bounds the probability of
\eqref{eq:probability} for this row by $5/J_j$.
Summing over the fixed set costs at most
$5(4R+1)^j/J_j\Le\pi_j$ by \eqref{eq:scales} and \eqref{eq:scale-gaps}.
\end{proof}

\subsection{A rank bound from resultants}
Let $Z$ be any integer matrix with $r$ columns and let $I$ be a
subset of the indices. In each true block $C$ meeting $I$, subtract
one reference column in $I\cap C$ from all columns there. Write
$k_C$ for the rational rank of these differences and put $k_C=0$
when $I\cap C$ is empty. Changing the reference preserves their span.

\begin{proposition}\label{prop:rank}
Fix $1\Le j\Le r$, a power $P>2^{1024Lj}$ of $p$, and powers $P_i$
of $p$ with $m_i\log P_i\Ge Q>0$ for $i\in I$.
For each row $z$ of $Z$ suppose there are an integer $c_z\ne0$
and a polynomial $T\in\mathbb Z[X]$ of degree below $n$ such that
$v=c_z z$ and $T$ satisfy
\begin{equation}\label{eq:rank-data}
  \begin{aligned}
    T&\equiv D(v;P)\pmod P,&
    T&\equiv v_i f'\pmod{(P_i,F_i(P_i))}\quad(i\in I),\\
    \|v\|_\infty&\Le 2^{80Lj},&
    \|T\|_\infty&\Le 2^{10D_p+640Lj}.
  \end{aligned}
\end{equation}
Then
\begin{equation}\label{eq:rank-sum}
  Q\sum_C k_C\Le 2048n(D_p+Lj).
\end{equation}
\end{proposition}

\begin{proof}
Rescale the rows by their multipliers. This preserves each $k_C$
over $\mathbb Q$. Adjoin the all-ones row with polynomial $f'$.
It satisfies \eqref{eq:rank-data} by \eqref{eq:heights} and
Lemma~\ref{lem:derivatives}. In this row the differences vanish
and the reference entry is one. Thus for $k_C>0$
the restriction to $I\cap C$ has rank $l=k_C+1$.

Choose $l$ independent rows on this restriction. We form an integer
combination vanishing on any specified $\lfloor l/2\rfloor$ columns
there. Put $A_*=2^{80Lj}$ and $B_*=4lA_*$. For coefficients in
$\{0,\ldots,B_*\}^l$ the number of distinct images on these columns
is at most
\begin{equation*}
  (2lB_*A_*+1)^{\lfloor l/2\rfloor}
  =(B_*^2/2+1)^{\lfloor l/2\rfloor}<(B_*+1)^l.
\end{equation*}
Subtract two coefficient lists
with the same image. Independence makes the resulting combination
nonzero on $I\cap C$.

Use these coefficients on the full rows and their polynomials,
obtaining a row $b$ and a polynomial $T_C$. Since $l\Le r$,
\begin{equation*}
  \|b\|_\infty\Le4r^2\,2^{160Lj}<P,\qquad
  \|T_C\|_2\Le\sqrt n\,4r^2\,2^{10D_p+720Lj}
              \Le2^{12D_p+730Lj}.
\end{equation*}
At some $i\in I\cap C$ we have $0<|b_i|<P$. The first congruence
in \eqref{eq:rank-data} gives $T_C\equiv b_i f'$ modulo $(P,F_i(P))$
by \eqref{eq:component}. Constants modulo $P$ embed in this quotient
since $F_i(P)$ is monic of positive degree. As $f'$ is a unit, the
class of $b_i f'$ is nonzero even if $p\mid b_i$. Thus the irreducible
factor $g$ of block $C$ cannot divide $T_C$, by Gauss's lemma and
\eqref{eq:block}. In particular $\operatorname{Res}(g,T_C)\ne0$.

At the specified zero coordinates the second congruence in
\eqref{eq:rank-data} gives the divisibility in \eqref{eq:resultant}.
There are at least $k_C/2$ such coordinates. Summing their contributions
and applying Hadamard's inequality to the Sylvester matrices gives
\begin{equation*}
  \begin{aligned}
    \frac Q2\sum_C k_C
      &\Le \sum_{C:k_C>0}\log|\operatorname{Res}(g,T_C)|\\
      &\Le n\sum_{g\mid f}\log\|g\|_2+n(12D_p+730Lj)\\
      &\Le n\bigl(n+\log\|f\|_2+12D_p+730Lj\bigr)
       \Le1024n(D_p+Lj).
  \end{aligned}
\end{equation*}
Here $g$ runs through the distinct primitive irreducible factors
of $f$ with positive leading coefficient. The last line uses
\eqref{eq:one-norm} for their product and \eqref{eq:heights}.
If all $k_C$ vanish the bound is immediate.
\end{proof}

\Needspace{14\baselineskip}
\section{One projection at uniform precision}\label{sec:single}
For $r\Ge2$ we lift every local factor to the least power $P$ of $p$
satisfying
\begin{equation}\label{eq:single-precision}
  P\Ge 2^{65536n(D_p+L)}.
\end{equation}
The modulus exceeds $2^{8(d+H)}$, so Lemma~\ref{lem:certificate} applies.
It also allows the sampling in \eqref{eq:range}. Indeed, by
\eqref{eq:heights} and \eqref{eq:scales},
\begin{equation*}
  \log\bigl(8n^3\|f\|_\infty S\bigr)
  \Le 7d+384Lr+H<\log P.
\end{equation*}
We keep the lifted tree and draw a new projection after each
failed test.

\begin{algorithm}[!htbp]
\caption{One projection at uniform precision}\label{alg:single}
\Fn{\FSingle{$F$, optional $p$}}{
  $d\gets\deg F$, \quad $H\gets 1+\lceil\log\|F\|_\infty\rceil$\;
  Keep $c,f,p,(F_i(p),e_i)_{i=1}^r$ from \CallProc{Prepare}($F$, optional $p$)\;
  \lIf{$r=1$}{\KwRet $c$ and $(f,e_1)$}
  $n\gets\deg f$, \quad $m_i\gets\deg F_i(p)$ for all $i$\;
  $D_p,L,\Lambda,R,S\gets$ \CallProc{Scales}($r,p,d,H$)\;
  $P\gets$ least power of $p$ at least $2^{65536n(D_p+L)}$ as in \eqref{eq:single-precision}\;
  Store the tree from \CallProc{LiftTree}($P$) for all trials\;
  $L_0\gets\lfloor P/(4n^3\|f\|_\infty S)\rfloor$\;
  \While{\KwTrue}{
    Draw a fresh $u$ uniformly from $\{0,\ldots,L_0-1\}^n$\;
    $v\gets$ \CallProc{Pairings}($u$), \quad $\theta_i\gets v_i/P\bmod 1$ for every $i$ as in \eqref{eq:first}\;
    $Z\gets$ \CallProc{ShortRows}($\theta$) using three nested loops for matrix multiplication\;
    $A\gets$ \CallProc{Certify}($Z$) by grouping equal integer columns and checking the product\;
    \lIf{$A\ne\bot$}{\KwRet $A$}
  }
}
\end{algorithm}

\FloatBarrier

\subsection{Separation by one column}
\begin{lemma}\label{lem:separation}
Let $P$ satisfy \eqref{eq:single-precision}. Except on an event of
probability at most $\sum_{j=1}^r\pi_j<1/2$, every integer row
satisfying \eqref{eq:distance} for the single column $\theta$ belongs
to $W$.
\end{lemma}

\begin{proof}
Choose a reference index $i_C$ in each true block $C$. For a row
$z$ as in the statement put
\begin{equation*}
  z'=z-\sum_C z_{i_C}w_C.
\end{equation*}
Its reference coordinates vanish and $\|z'\|_\infty\Le2R$.
By \eqref{eq:distance-block} and \eqref{eq:distance},
\begin{equation*}
  \operatorname{dist}(\langle z',\theta\rangle,\mathbb Z)
  \Le(1+r)R/S+tR/(4S)\Le(1+2r)R/S.
\end{equation*}

Before drawing $u$, start with the set $\mathcal A$ of all integer
rows with maximum norm at most $2R$ and zero reference coordinates.
Start at $j=r$. Replace $\mathcal A$ by the subset $\mathcal A'$
of rows for which there exist $q,T$ in \eqref{eq:witness} at this $j$.
Stop after processing $j=1$. Otherwise replace $j$ by
$\lfloor j/2\rfloor$ and repeat. These sets depend only
on the fixed lifts and the reference indices. The algorithm never
forms them.

At the start of a step suppose that the rational span of $\mathcal A$
has dimension at most $j$, as holds initially. Projection onto at most
$j$ suitable coordinates is injective on this span, so
$|\mathcal A|\Le(4R+1)^j$. Put the rows of $\mathcal A'$ in a matrix.
For each such row the multiplier $q$ gives
\eqref{eq:rank-data} with all indices selected and both the common
and individual moduli equal to $P_j'$. Indeed, $2RJ_j\Le2^{80Lj}$
and the individual congruences follow from \eqref{eq:component}.
By \eqref{eq:scales} and \eqref{eq:single-precision},
\begin{equation*}
  \log P_j'\Ge65536n(D_p+L)-256L(r-j)
     \Ge65000n(D_p+L)>1024Lj.
\end{equation*}
Take $Q=\log P_j'$ since all $m_i\Ge1$. The reference columns
vanish, so the rank of the whole matrix is bounded by the sum of
the ranks within the blocks. Thus \eqref{eq:rank-sum} gives
\begin{equation*}
  \dim_{\mathbb Q}\operatorname{span}(\mathcal A')
  \Le\frac{2048n(D_p+Lj)}{\log P_j'}
  \Le\frac{2048}{65000}j<j/2.
\end{equation*}
This proves the induction for the next index $\lfloor j/2\rfloor$.
After $j=1$ only the zero row remains.

Apply Proposition~\ref{prop:simultaneous} to each fixed input set
with the same $u$. By \eqref{eq:scales} the probability of any
failure is at most $\sum_{j=1}^r5\cdot2^{-18Lj}<1/2$.
On the complementary event, every $z'$ above survives every step,
since it satisfies \eqref{eq:probability} throughout. Hence $z'=0$
and $z\in W$. This union bound requires no independence between steps.
\end{proof}

\subsection{Correctness and expected cost}
\begin{proof}[Proof of Theorem~\ref{thm:single}]
Run Algorithm~\ref{alg:single}. Condition on the complete output of
Proposition~\ref{prop:prepare}. If $r=1$, the good reduction of $f$
is irreducible of unchanged degree, so the immediate return is
correct. Writing the output costs
$O(n(d+H))$ bits. Indeed, the degrees of the distinct factors sum to
$n$, their coefficients have $O(d+H)$ bits by \eqref{eq:one-norm}
applied to $F_0$, and each multiplicity is at most $d$.

Assume $r\Ge 2$. In every trial the block sums satisfy \eqref{eq:distance-block}.
By Proposition~\ref{prop:rows}, the rational span $V$ of the retained
rows contains $W$. Comparing integer columns tests equality of the
corresponding coordinates on $V$. Lemma~\ref{lem:certificate} proves
that every accepted output is correct, including the multiplicities.
Lemma~\ref{lem:separation} gives $V\subseteq W$ with probability
greater than $1/2$ for every fixed preparation. In this case $V=W$
and the test accepts.

Fresh independent weights give the
same bound conditional on every sequence of failures. The number of
trials is therefore almost surely finite and has
expectation less than two.

Let $K=\operatorname{bits}(P)$. The minimality in
\eqref{eq:single-precision} gives $P<p\,2^{65536n(D_p+L)}$.
Using $r\Le d$, the size of $p$ in Proposition~\ref{prop:prepare}
and the bound on $\Lambda$ following \eqref{eq:sizes}, we get
\begin{equation}\label{eq:single-length}
  K\Le65536n(D_p+L)+\lceil\log p\rceil
    =\widetilde O\bigl(n(d+H)\bigr).
\end{equation}
Finding the power, reducing $f$ and building the lifted tree once
cost $\widetilde O(nK)$ bit operations by Lemma~\ref{lem:lift} and
$K\Ge d+H$. Compute $L_0$ by integer division. Rejection sampling costs
$O(K)$ bit operations per weight in expectation. The column costs
$\widetilde O(nK)$ bit operations by
Lemma~\ref{lem:projection}.

The entries of $\theta$ have common denominator $P$.
With $\mathcal M(r)=r^3$ in \eqref{eq:matrix-cost},
Proposition~\ref{prop:rows} gives bit cost
$\widetilde O(rK+r^4)$ for extraction.
There are at most $r+1$ retained rows with $O(L)$ bits per entry.
Sorting the $r$ columns lexicographically takes
$\widetilde O(r^3)$ bit operations, without computing a row echelon
form. Certification costs $\widetilde O(nK)$ by
Lemma~\ref{lem:certificate}, whether or not the trial succeeds.

Since $r^3\Le nK$, a trial costs $\widetilde O(r^4+nK)$ in
expectation conditional on reaching it. Summing these costs weighted by the probabilities
of reaching the trials uses only the geometric tail bound.
Including the lift and substituting \eqref{eq:single-length}, we obtain
the conditional expected cost after preparation
\begin{equation*}
  \widetilde O\bigl(r^4+n^2(d+H)\bigr).
\end{equation*}
This also covers the immediate return when $r=1$. Use $n\Le d$
and average over the preparation. Only $r$ can vary in the bound,
and it is fixed when $p$ is prescribed. The expected preparation
cost $\widetilde O(d(d+H))$ is absorbed by $d^2(d+H)$.
\end{proof}

\FloatBarrier

\Needspace{12\baselineskip}
\section{Pivot selection and local precision}\label{sec:pivots}
Fix the data of Proposition~\ref{prop:prepare} with $r\Ge 2$.
Algorithm~\ref{alg:single} lifts all local factors to a modulus of
$\widetilde O(n(d+H))$ bits by \eqref{eq:single-length}. Their degrees sum to $n$, giving the
term $n^2H$ in the lifting bound. In the second algorithm we choose
the local precisions according to the degrees and an upper bound
on the number of factors selected at a stage.

For the first column lift all factors once to the least power $P$
of $p$ at least $2^Y$, where
\begin{equation}\label{eq:common}
  Y=65536(D_p+Lr).
\end{equation}
By minimality, $Y\Le\log P<Y+\log p$. Thus $\log P=O(Y)$
by Proposition~\ref{prop:prepare}. As in Section~\ref{sec:single},
\begin{equation*}
  \log\bigl(8n^3\|f\|_\infty S\bigr)\Le 7d+384Lr+H<Y.
\end{equation*}
Thus we can draw the column $\theta$ of \eqref{eq:first} at $P$.
This modulus also suffices for Lemma~\ref{lem:certificate}.

Each trial starts with $V=\mathbb F_2^r$ and a fresh $\theta$.
We retain $\theta$ throughout the trial. The first stage has
$s=\lfloor r/2\rfloor$. After each stage we replace $s$ by
$\lfloor s/2\rfloor$ and stop when it reaches zero. At a stage with
$W_2\subseteq V$ and $h=\dim V$, we aim to reduce $h-t$ from at most $2s$
to less than $s$ by intersecting $V$ with a second space.
The algorithm uses neither the blocks nor $t$.

\subsection{Bases for intersections}
Choose pivot indices for $V$ so that restriction to these coordinates
is an isomorphism onto the corresponding coordinate space. The
normalized row at pivot $i$ is the unique row in $V$ with a one at
$i$ and zeros at all other pivots.

\begin{lemma}\label{lem:intersections}
Let a binary basis of $V\supseteq W_2$ be given. Suppose $Z$ is the
integer matrix of Proposition~\ref{prop:rows} under its block sum
hypothesis. Set
\begin{equation}\label{eq:intersection}
  V'=V\cap\operatorname{row}_{\mathbb F_2}(Z\bmod 2).
\end{equation}
Then $V'$ contains $W_2$. Computing its pivots and normalized rows costs
$\widetilde O(r^3)$ bit operations.
\end{lemma}

\begin{proof}
Every block indicator is an integer combination of rows of $Z$.
Reducing that combination modulo two proves the containment.
By Proposition~\ref{prop:rows} the matrix has at most $r+2$ rows
with $O(L)$ bits per entry. Reading it costs $\widetilde O(r^3)$ bits.

With $U$ the given basis matrix, solve $xU=y(Z\bmod2)$ over
$\mathbb F_2$. The images $xU$ of a basis of solutions span $V'$.
Row reduction of these images gives a basis with identity pivot
columns. All matrices have $O(r)$ rows and columns, so ordinary
elimination and multiplication cost $O(r^3)$ field operations.
\end{proof}

\subsection{Selecting pivots}
Suppose $W_2\subseteq V$. Every block contains a pivot. Its indicator
belongs to $W_2$ and cannot vanish on all pivots. The sum of the normalized
rows at the pivots in a block agrees with the indicator on every pivot and
hence everywhere. A block with just one pivot therefore gives its
indicator as a normalized row.

The number of pivots in blocks with at least two pivots is at most
$2(h-t)$. To see this, a block with $j\Ge 2$ pivots
contributes $j\Le 2(j-1)$, and the sum of $j-1$ over all blocks is
$h-t$. We seek a small set containing these pivots.

\begin{proposition}\label{prop:selection}
Given a normalized basis of $V$ with
$W_2\subseteq V$, one can select a set $I$ of pivots such that
for every draw
\begin{equation}\label{eq:marks}
  |I|\Le 4(h-t).
\end{equation}
Conditional on the history before sampling the test primes, the
probability of omitting any pivot in a block with at least two
pivots is at most
\begin{equation}\label{eq:miss}
  d\,4^{-\lceil8\log(2d)\rceil}.
\end{equation}
The expected cost is $\widetilde O(nY+n^2+r^3)$ bit operations.
\end{proposition}

\begin{proof}
Start with all pivots unmarked.
Scan pairs of unmarked rows. Whenever their supports meet, mark
both pivots and remove the two rows from consideration. The remaining
supports are pairwise disjoint.

Draw $\lceil8\log(2d)\rceil$ independent uniform primes with replacement
from the table of Lemma~\ref{lem:primes}. Use this fresh sample for all
remaining candidates. For each remaining support $C$ form $a_C$ by \eqref{eq:candidate}
at $P$. Mark its pivot if the residue is zero or if any of the
individual tests fails. These tests check the degree, the leading
coefficient, \eqref{eq:candidate-test} and equality of the
multiplicities on $C$.

For each candidate skip primes dividing its
leading coefficient. Mark its pivot as soon as the candidate fails
to divide $f$ modulo a sampled prime preserving its degree.
Take $I$ to be the set of marked pivots.

An indicator of a block passes all the individual tests by the proof
of Lemma~\ref{lem:certificate}. Its candidate divides $f$ and hence
passes every modular test. Two such indicators have disjoint supports.
Thus each pair removed accounts for at least one pivot in a block with
several pivots, and every pivot marked individually belongs to such
a block. The count preceding the proposition gives \eqref{eq:marks}.

Conversely, suppose a candidate passes the individual tests and
divides $f$ over the integers. Its support must be a union of blocks
by \eqref{eq:candidate-test}. The support contains just one pivot by
normalization and every block has a pivot. It is therefore one block
with one pivot. Each candidate still under consideration from a block
with several pivots is thus a nondivisor. By Lemma~\ref{lem:primes},
fewer than one quarter of the table primes are skipped or fail to
detect this for a given nondivisor. Independence of the draws and a union
bound over at most $r\Le d$ candidates give \eqref{eq:miss}.

Reading the basis takes $O(r^2)$ bit operations. Comparing supports
takes $O(r^3)$ Boolean operations. The remaining
supports have total degree at most $n$. As in the proof of
Lemma~\ref{lem:certificate}, their construction and individual checks
cost $\widetilde O(nY)$. Reduce $f$ once per sampled prime and share
the result among the candidates. Reducing all candidates costs
$\widetilde O(nY)$ in total. Even separate divisions for each candidate
cost only $\widetilde O(n^2)$ bit operations since the primes have
$O(\log(d+H))$ bits. Rejection sampling for the table indices takes
an expected logarithmic number of bits per draw.
\end{proof}

\begin{procedure}[!htbp]
\caption{Intersect($U,Z$)}\label{proc:Intersect}
$B\gets Z\bmod 2$ and use $\mathbb F_2$ throughout\;
Compute a basis of the nullspace of $[U^{\mathsf T}\ \ B^{\mathsf T}]$ by elimination\;
For each basis vector $(x,y)^{\mathsf T}$ with $xU=yB$, store the row $xU$\;
Reduce the stored rows to reduced row echelon form and discard zero rows\;
\KwRet the remaining rows indexed by their pivot columns as in \eqref{eq:intersection}\;
\end{procedure}

\begin{procedure}[!htbp]
\caption{SelectPivots($U$)}\label{proc:SelectPivots}
$I\gets\varnothing$, \quad $C_i\gets$ support of the binary row at pivot $i$ for each row of $U$\;
\ForEach{pair $i<j$ of row indices in lexicographic order}{
  \lIf{$i,j\notin I$ and $C_i\cap C_j\ne\varnothing$}{$I\gets I\cup\{i,j\}$}
}
Draw $\lceil 8\log(2d)\rceil$ independent uniform primes from $\mathcal P$ with replacement\;
Reduce $f$ once modulo each sampled prime and share these residues\;
\ForEach{row $i$ still outside $I$}{
  Apply \CallProc{Candidate}($C_i$) at the common modulus $P$\;
  \lIf{the result is $\bot$}{$I\gets I\cup\{i\}$ and \KwContinue}
  Let $a$ be the returned polynomial\;
  \ForEach{sampled $q$ with $q\nmid\operatorname{lc}(a)$}{
    \lIf{$f\bmod(q,a)\ne 0$}{$I\gets I\cup\{i\}$ and \KwBreak}
  }
}
\KwRet $I$ (Proposition~\ref{prop:selection})\;
\end{procedure}

\FloatBarrier

\subsection{The precision budget}
At stage $s$ restart the trial if $|I|>8s$. By \eqref{eq:marks}
this cannot occur when $h-t\Le 2s$.
If $|I|\Le 8s$, for each $i\in I$ take the least power $P_i$
of $p$ satisfying
\begin{equation}\label{eq:local-precision}
  m_i\log P_i>nY/s.
\end{equation}
Since $P_i/p$ fails the inequality, multiplying its
logarithm by $m_i$ and summing over $I$ gives
\begin{equation}\label{eq:budget}
  \sum_{i\in I}m_i\operatorname{bits}(P_i)
  \Le |I|nY/s+n(\log p+1)\Le 8nY+n(\log p+1).
\end{equation}
This is $O(nY)$ since $\log p=O(Y)$.

All these powers can be computed in $\widetilde O(nY)$ bit operations.
Find the largest integer $h_s\Ge 0$ with $p^{s h_s}\Le 2^{nY}$ by
doubling and binary search as in Section~\ref{sec:local}. This costs
$\widetilde O(nY)$ since $s\Le n$ and $\log p=O(Y)$. Then
\begin{equation*}
  P_i=p^{1+\lfloor h_s/m_i\rfloor}\qquad(i\in I).
\end{equation*}
Indeed, the exponent is the first positive integer whose product
with $m_i$ exceeds $h_s$. Repeated squaring for all $i$ fits within
the same cost by \eqref{eq:budget}.

For a small $m_i$ the modulus $P_i$ can be much larger than $P$.
Lifting every factor to the largest precision would lose the bound
in \eqref{eq:budget}. We need to compute remainders and linear
functionals at the individual precisions.

\Needspace{12\baselineskip}
\section{Evaluation on finite grids}\label{sec:grid}
A list of $N$ coefficients can be indexed by the digits of
$0,\ldots,N-1$ in a suitable radix. This turns the list into the
coefficients of a polynomial in several variables. We need both
evaluation at many points and its transpose. We use the multimodular
approach of \citet[Corollary~4.5 and Section~7]{KU} and adapt the
evaluation method of \citet[Theorems~4.5 and~4.7]{BGGKU}.
\citet[Theorem~5.3]{Mohapatra} gives a transposed evaluation algorithm
over finite fields by transposing the steps of this method. We track
the dependence on the number of variables and the degree in both
directions, allowing the points to coincide.

The grid parameters are local to this section and the next.
Let $N\Ge 2$ and $Y\Ge\lceil\log(2N)\rceil$ be integers.
We use $N$ for the length of the coefficient list and $Y$ for the
bit bound. The factors suppressed by $\widetilde O$ are fixed powers
of $\ell=\lceil\log(2NY)\rceil$. Set
\begin{equation}\label{eq:box}
  b=\lceil\sqrt{2\log N}\rceil,\qquad
  B=\lceil N^{1/b}\rceil,\qquad L=b(B-1)+1.
\end{equation}
We use variables $Z_0,\ldots,Z_{b-1}$. The indices $e$ range over
$\{0,\ldots,B-1\}^b$. Write $Z^e=\prod_j Z_j^{e_j}$ and
$|e|=\sum_j e_j$, so every total degree is below $L$.

We find $b$ by taking the least positive integer with $2^{b^2}\Ge N^2$
and then $B$ by taking the least positive integer with $B^b\Ge N$.
They satisfy
\begin{equation}\label{eq:grid-sizes}
  B^b=O(N),\qquad 2^b\Le 4B^2,\qquad (2B)^b=O(NB^2).
\end{equation}
Indeed, rounding the radix gives
\begin{equation}\label{eq:radix}
  B^b\Le N\exp(bN^{-1/b}),\qquad
  \log B=\frac{\log N}{b}+O(N^{-1/b}).
\end{equation}
Here $bN^{-1/b}$ tends to zero. Also $b-2(\log N)/b<2$ since
$(b-1)^2<2\log N$. This gives the other two bounds. In particular,
$B^j=O_j(N)$ for every fixed positive integer $j$.
By \eqref{eq:box} and \eqref{eq:radix},
\begin{equation}\label{eq:grid-factor}
  5\log B+b\Le\frac7{\sqrt2}\sqrt{\log N}+O(1),\qquad
  B^5 2^b=O\bigl(\Phi(N)\bigr),
\end{equation}
since $5/\sqrt2+\sqrt2=7/\sqrt2<5$.

Fix $M=O(NL^2)$ points $a_\mu$ with $b$ coordinates each.
For a polynomial $A(Z)=\sum_e A_e Z^e$ and weights $\lambda_\mu$
the two maps at these points are
\begin{equation}\label{eq:grid-maps}
  (A_e)_e\longmapsto\bigl(A(a_\mu)\bigr)_\mu,\qquad
  (\lambda_\mu)_\mu\longmapsto
    \biggl(\sum_{\mu=1}^M\lambda_\mu a_\mu^e\biggr)_e.
\end{equation}
They are transposes for the coordinate pairings. Restricting the
first map's input to a subset of exponents keeps just those outputs of
its transpose. We first work over prime fields.

\subsection{Primes with a prescribed divisor range}
Put $Q=2(B-1)$ and $m=\lceil\log B\rceil$. For $m\Ge 6$ call a
prime $q$ suitable if it comes with a divisor $t$ of $q-1$ such that
\begin{equation}\label{eq:suitable}
  b<q\Le Q\ell^{48},\qquad Q(1-3/m)\Le t\Le Q.
\end{equation}
We let the divisor vary with the prime so that we can count primes
by averaging over progressions.

\begin{lemma}\label{lem:supply}
Fix $D>0$. Given an integer $1\Le k\Le DL\ell$, a deterministic
search finds $k$ distinct suitable primes with their divisors or
reports failure in $\widetilde O(N)$ bit operations. Failure is
possible only for $N$ bounded in terms of $D$, uniformly in $Y$.
\end{lemma}

\begin{proof}
Report failure if $m<6$. Otherwise put
\begin{equation*}
  C=\begin{cases}
    \ell^{12} & \text{if } Q\Ge\ell^{24},\\
    \ell^{48} & \text{if } Q<\ell^{24}
  \end{cases},
  \qquad x=CQ,\qquad z=\min(C,Q).
\end{equation*}
In both cases the larger of $C,Q$ is at least the square of the
smaller, so $z\Le x^{1/3}$. Count pairs of a positive integer
$v$ and a prime $q\equiv1\pmod v$ in the intervals
\begin{equation*}
  (1-1/m)z\Le v\Le z,\qquad
  (1-2/m)x<q\Le(1-1/m)x.
\end{equation*}
If $z=Q$ take $t=v$. If $z=C$ take $t=(q-1)/v$. In the latter case
\begin{equation*}
  Q(1-2/m)-1/C<t\Le Q.
\end{equation*}
As $CQ\Ge m$, either choice gives the required divisor range.
For sufficiently large $N$ the lower endpoint for $q$ exceeds $b$.

Let $\pi(y;v,1)$ count primes up to $y$ congruent to one modulo $v$.
The Bombieri--Vinogradov theorem
\citep[Theorem~9.2.1, (9.27)]{CM} gives
\begin{equation*}
  \sum_{v\Le z}\max_{2\Le y\Le x}
  \biggl|\pi(y;v,1)-\frac{\operatorname{li}(y)}{\varphi(v)}\biggr|
  \ll \frac{x}{(\ln x)^4}.
\end{equation*}
Indeed $x^{1/3}$ is eventually smaller than $\sqrt{x}$ divided by
any fixed power of $\ln x$. The interval for $v$ contains at least
$z/m$ integers, each with $\varphi(v)\Le z$. Over the interval for
$q$ the logarithmic integral increases by at least $x/(m\ln x)$.
Applying the estimate at both endpoints therefore gives
$\gg x/(m^2\ln x)$ pairs, since $m=O(\ln x)$.

Let $c_q$ count the pairs at $q$. It is at most the divisor count
$\tau(q-1)$. For an integer $j\Ge 0$ we have
$(j+1)^2\Le\binom{j+3}{3}$. Applying this to the prime exponents
shows that $\tau(a)^2$ is bounded by the number of ordered
quadruples of positive integers with product $a$. Summing over the
last entry first gives
\begin{equation*}
  \sum_q c_q^2\Le\sum_{a\Le x}\tau(a)^2\Le x(1+\ln x)^3.
\end{equation*}
Cauchy--Schwarz now gives
\begin{equation*}
  \#\{q:c_q>0\}\gg\frac{x}{m^4(\ln x)^5}\gg B\ell^3,
\end{equation*}
using $\ln x=O(\ell)$ and $C\Ge\ell^{12}$. As $L\ell=O(B\ell^2)$
and $\ell\Ge\log(2N)$, the count exceeds $DL\ell$ for all sufficiently
large $N$ independently of $Y$.

Sieve up to $x$. For each prime $q>b$ in the indicated interval,
test the allowed $v$ until one divides $q-1$. Keep just one
pair for each prime. Stop at $k$ primes and report failure if the
search is exhausted earlier. This uses $\widetilde O(xz)$ bit
operations on indices of $O(\ell)$ bits. Since $z\Le Q$ the cost is
$\widetilde O(B^2)$, within the claim by \eqref{eq:grid-sizes}.
\end{proof}

\subsection{Degree reversal and product grids}
Fix a suitable prime $q$ with its divisor $t$ and take the data of
\eqref{eq:grid-maps} over $\mathbb F_q$. Set $h=\lfloor(L-1)/2\rfloor$.

\begin{lemma}\label{lem:reversal}
For either map it suffices to treat at most $2(b+1)$ instances with
$|e|\Le h$ and at most $M$ points each. The extra cost is
$\widetilde O(NB+M)$ bit operations.
\end{lemma}

\begin{proof}
Choose $b+1$ distinct shifts $\delta$ in the field. Assign each
point $a$ to a shift for which $y=a+\delta\mathbf 1$ has no zero
coordinate. At most $b$ shifts are forbidden. For each group
translate $A$ to $A(Z-\delta\mathbf 1)$ and let $G$ consist of its
terms of total degree at most $h$. For the remaining terms put the
coefficient at $e$ into position $e_*-e$ of a polynomial $K$, where
$e_*=(B-1,\ldots,B-1)$. Then
\begin{equation*}
  A(a)=G(y)+y^{e_*}K(y^{-1}),
\end{equation*}
with coordinatewise inversion. The reversed terms have total
degree at most $L-1-(h+1)\Le h$.

For the transpose, send the weight $\lambda$ at $a$ to $\lambda$
at $y$ and to $\lambda y^{e_*}$ at $y^{-1}$. For $|e|\Le h$ take
the first output at $e$. For $|e|>h$ take the second at $e_*-e$.
Discard unused positions, apply the transpose of the translation
and sum over the groups. The displayed identity proves the pairing
with every coefficient vector.

For each variable apply its binomial translation matrix, or the
transpose, along the corresponding coordinate lines. Pascal's
recurrence supplies the binomial coefficients in any characteristic.
Direct multiplication takes $O(bB^{b+1})$ field operations per shift.
Since $b$ and $\log q$ are $O(\ell)$, \eqref{eq:grid-sizes} gives
the claimed cost, including point assignment, inversion and powering.
\end{proof}

\begin{lemma}\label{lem:product-grid}
If $E\subseteq\mathbb F_q$ has at most $2B$ elements, both maps
on $E^b$ cost $\widetilde O(NB^2)$ bit operations.
\end{lemma}

\begin{proof}
One univariate evaluation on $E$ takes $\widetilde O(B)$ bit
operations by a product and remainder tree for $Z-x$
with $x\in E$. For the transpose compute the first $B$ coefficients
of the power series
\begin{equation*}
  \sum_{x\in E}\frac{\lambda_x}{1-xZ}
  =\sum_{j\Ge 0}\biggl(\sum_{x\in E}\lambda_x x^j\biggr)Z^j.
\end{equation*}
Add fractions by cross multiplication in a balanced tree. The sum
of the degrees plus the number of nodes is $O(B)$ per level.
The denominator has constant term one, so truncated division gives
the same cost even when $0\in E$.

Apply these maps along one coordinate at a time, reversing the
order for the transpose. At each step there are at most $(2B)^{b-1}$
lines. Sorting by the other coordinates arranges the entries on
each line using keys of $O(b\ell)$ bits. Including enumeration of
the grid, the cost is $\widetilde O((2B)^b)$ by~\eqref{eq:grid-sizes}.
\end{proof}

\subsection{Evaluation along curves}
For terms of total degree at most $h$ we use the curves of
\citet[Lemma~1, (4)--(5)]{BKW}. Put
\begin{equation}\label{eq:curve}
  w=\frac{q-1}{t}-1,\qquad \sigma=\lceil h/t\rceil,\qquad
  C_{a,j}(z)=\biggl(z+\frac{a_j}{w+1}\biggr)^{w+1}-z^{w+1}.
\end{equation}
Write $C_a$ for the vector of these polynomials. For
$\tau\in\mathbb F_q$ let
\begin{equation*}
  E_\tau=\{\beta^{w+1}-\tau^{w+1}:\beta\in\mathbb F_q\}.
\end{equation*}
Then $C_a(\tau)\in E_\tau^b$ for every point $a$. Cyclicity of
$\mathbb F_q^\times$ gives $|E_\tau|=t+1\Le 2B$.

\begin{lemma}\label{lem:curves}
For $A$ of total degree at most $h$ put
\begin{equation}\label{eq:curve-sum}
  R_a(z)=\sum_{|e|\Le h} A_e z^{w(h-|e|)} C_a(z)^e.
\end{equation}
Then $\deg R_a<\sigma q$ and $[z^{wh}]R_a=A(a)$. This coefficient
is a linear combination of values on the grids $E_\tau^b$ of
Hasse derivatives of polynomials independent of $a$.
\end{lemma}

\begin{proof}
Since $1\Le w+1\Le q-1$, each coordinate in \eqref{eq:curve} has
degree at most $w$ with coefficient $a_j$ at $z^w$. The extra
power of $z$ in \eqref{eq:curve-sum} puts the contribution of each
monomial at the same degree $wh$, also for $w=0$. Since $m\Ge6$ we have $h\Ge1$ and $\sigma\Ge1$.
Thus $wh\Le(q-1)h/t<\sigma q$.

The factors $(z-\tau)^\sigma$ for $\tau\in\mathbb F_q$ are pairwise
coprime. The Chinese remainder theorem for polynomials gives scalars
$c_{\tau j}$, independent of $A,a$, such that
\begin{equation}\label{eq:coefficient}
  [z^{wh}]R_a=\sum_{\tau\in\mathbb F_q}\sum_{j=0}^{\sigma-1}
      c_{\tau j}[X^j]R_a(\tau+X).
\end{equation}
For a polynomial $D$ define its Hasse derivatives by
\begin{equation*}
  D(Z+U)=\sum_\alpha(\partial^{[\alpha]}D)(Z)U^\alpha,
\end{equation*}
where $\alpha$ ranges over nonnegative integer vectors of length $b$.
For $0\Le k<\sigma$ put
\begin{equation}\label{eq:curve-poly}
  A_{\tau k}(Z)=\sum_{|e|\Le h}
  A_e\bigl([X^k](\tau+X)^{w(h-|e|)}\bigr)Z^e.
\end{equation}
Each coordinate of $\Delta=C_a(\tau+X)-C_a(\tau)$ is a multiple
of $X$. Expanding first the extra power and then the monomial in
\eqref{eq:curve-sum} gives
\begin{equation}\label{eq:hasse}
  R_a(\tau+X)\equiv\sum_{k+|\alpha|<\sigma}
  X^k\Delta^\alpha(\partial^{[\alpha]}A_{\tau k})(C_a(\tau))
  \pmod{X^\sigma}.
\end{equation}
This proves the assertion without division by factorials, including
at $\tau=0$.
\end{proof}

\begin{proposition}\label{prop:prime}
Given a suitable prime $q$ and its divisor $t$, either map
in \eqref{eq:grid-maps} can be computed deterministically over
$\mathbb F_q$ with bit complexity
\begin{equation}\label{eq:prime-cost}
  \widetilde O\bigl(q\,2^b(NB^2+M)\bigr)
  \subseteq\widetilde O\bigl(NB^3 2^b\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:reversal}. For each $\tau,k,\alpha$ in
\eqref{eq:hasse} form the derivative of \eqref{eq:curve-poly} and
evaluate it on $E_\tau^b$ by Lemma~\ref{lem:product-grid}.
By \eqref{eq:coefficient} the multiplier of its entry at $C_a(\tau)$
in the answer at $a$ is
\begin{equation*}
  \chi_a=\sum_{j=0}^{\sigma-1}c_{\tau j}[X^j](X^k\Delta^\alpha).
\end{equation*}
Accumulate these contributions for each point.

For the transpose, first sum $\lambda_\mu\chi_{a_\mu}$ over all
points with the same $C_{a_\mu}(\tau)$. Place the sums on the grid
and apply its transposed map. For $|e|\Le h$ and $e\Ge\alpha$
coordinatewise, add the entry at $e-\alpha$ to coordinate $e$
after multiplying by
\begin{equation*}
  \binom e\alpha [X^k](\tau+X)^{w(h-|e|)},\qquad
  \binom e\alpha=\prod_j\binom{e_j}{\alpha_j}.
\end{equation*}
These are the transposes of differentiation and coefficient scaling
since the derivative sends $Z^e$ to $\binom e\alpha Z^{e-\alpha}$
for $e\Ge\alpha$ and to zero otherwise.

By \eqref{eq:suitable} and $m\Ge(\log N)/b$,
\begin{equation*}
  \sigma\Le\biggl\lceil\frac{b}{4(1-3/m)}\biggr\rceil
  \Le b/4+O(1),
\end{equation*}
since $b/m=O(1)$ and $m\Ge 6$. Counting nonnegative solutions of
$k+|\alpha|\Le\sigma-1$ gives
\begin{equation*}
  \binom{b+\sigma}{\sigma-1}
  \Le 4^{\sigma-1}(5/4)^{b+\sigma}=O(2^b).
\end{equation*}
Use the term of degree $\sigma-1$ in the binomial expansion at $1/4$
and $4(5/4)^5<16$. Enumerate the indices successively within the
remaining degree bound. Each prefix extends by zeros, so the cost
per index is polynomial in $\ell$.

To compute the $c_{\tau j}$, invert the matrix sending the $\sigma q$
coefficients of a polynomial to the coefficients of its $q$ truncated
expansions and keep the row for degree $wh$. Invertibility follows
from the interpolation in Lemma~\ref{lem:curves}. The cost of this
inversion, the univariate sets $E_\tau$ and the binomial tables is
polynomial in $B,q,b,\sigma$ with fixed degree. It is therefore
$\widetilde O(N)$ by \eqref{eq:grid-sizes} and \eqref{eq:suitable}.

For each triple $\tau,k,\alpha$, binary powering modulo $X^\sigma$
computes the scalars in $\ell^{O(1)}$ bit operations per point or
monomial. Here $\sigma,b=O(\ell)$ and the exponents
have $O(\ell)$ bits. Enumerating the full grid and sorting by grid
coordinates for lookup or accumulation are included in the
$\widetilde O(NB^2+M)$ cost per triple. Summing over the triples
and the $O(b)$ instances, then using $M=O(NL^2)$ and $L\Le bB$,
gives \eqref{eq:prime-cost}.
\end{proof}

The next two procedures use the box in \eqref{eq:box}. In the
forward direction the data are the coefficients of $A$. In the
transposed direction they are the weights of the points.
Each call initializes its output array to zero. Repeated points keep
their separate indices, also when the weights differ.

\begin{procedure}[!htbp]
\caption{CurveGrid($q,t$, points, data, direction)}\label{proc:CurveGrid}
$h\gets\lfloor(L-1)/2\rfloor$, \quad $w\gets(q-1)/t-1$, \quad $\sigma\gets\lceil h/t\rceil$\;
Keep row $wh$ of the inverse of $D\mapsto(D(\tau+X)\bmod X^\sigma)_\tau$ on $\deg D<q\sigma$\;
Index this row by $c_{\tau j}$ as in \eqref{eq:coefficient}\;
\ForEach{$\tau\in\mathbb F_q$}{
  $E_\tau\gets\{\beta^{w+1}-\tau^{w+1}\mid\beta\in\mathbb F_q\}$\;
  For each point $a$ use $C_{a,j}(z)=(z+a_j/(w+1))^{w+1}-z^{w+1}$ as in \eqref{eq:curve}\;
  $y_a\gets C_a(\tau)$, \quad $\Delta_a\gets C_a(\tau+X)-y_a\bmod X^\sigma$\;
  \ForEach{$k,\alpha$ with nonnegative entries and $k+|\alpha|<\sigma$}{
    $\chi_a\gets\sum_{j<\sigma}c_{\tau j}[X^j](X^k\Delta_a^\alpha)$ for every point $a$\;
    Restrict $e$ to $|e|\Le h$ and $e\Ge\alpha$ coordinatewise\;
    $u_e\gets\binom e\alpha[X^k](\tau+X)^{w(h-|e|)}$ for each such $e$\;
    \eIf{forward}{
      Evaluate $\sum_e u_e A_e Z^{e-\alpha}$ on $E_\tau^b$ by Lemma~\ref{lem:product-grid}\;
      Add $\chi_a$ times the value at $y_a$ to the output for $a$\;
    }{
      Sort by $y_a$ and sum $\lambda_a\chi_a$ on equal keys, using zero at empty grid points\;
      Apply the transposed product grid map to these sums\;
      For each such $e$ add $u_e$ times entry $e-\alpha$ to output $e$\;
    }
  }
}
\KwRet the accumulated values or the coefficients with $|e|\Le h$\;
\end{procedure}

\begin{procedure}[!htbp]
\caption{PrimeGrid($q,t$, points, data, direction)}\label{proc:PrimeGrid}
$h\gets\lfloor(L-1)/2\rfloor$, \quad $e_*\gets(B-1,\ldots,B-1)$\;
Assign $a$ to the first $\delta\in\{0,\ldots,b\}$ for which $y=a+\delta\mathbf 1$ has no zero coordinate\;
\ForEach{nonempty group with shift $\delta$}{
  \eIf{forward}{
    Translate $A$ to $A(Z-\delta\mathbf 1)$ by binomial transforms\;
    Keep terms with $|e|\Le h$ in $G$ and put all others at $e_*-e$ in $K$\;
    Use \CallProc{CurveGrid} on $G$ at $y$ and on $K$ at $y^{-1}$ for the group\;
    Store $G(y)+y^{e_*}K(y^{-1})$ at the original point index\;
  }{
    Use \CallProc{CurveGrid} in transpose mode on $(y,\lambda_a)$ and $(y^{-1},\lambda_a y^{e_*})$ separately\;
    At $e$ take the first result at $e$ if $|e|\Le h$, otherwise the second at $e_*-e$\;
    Apply the transpose of the translation and add to the coefficient array\;
  }
}
\KwRet the chosen map of \eqref{eq:grid-maps} over $\mathbb F_q$\;
\end{procedure}

\FloatBarrier

\Needspace{12\baselineskip}
\section{Remainders at unequal precisions}\label{sec:batch}
Keep the parameters of \eqref{eq:box}. Let $G_i$ be monic of positive
degree $m_i$ over $\mathbb Z/P_i\mathbb Z$, with $P_i\Ge 2$. The
moduli may repeat. Put $K_i=\operatorname{bits}(P_i)$ and assume
\begin{equation}\label{eq:batch-budget}
  \sum_i m_i=O(N),\qquad \sum_i m_i K_i=O(NY).
\end{equation}
Write $R_i(T)$ for the remainder of $T$ modulo $(P_i,G_i)$.
For $\deg T<N$ we want all the $R_i(T)$. We also want to apply
linear functionals to the remainders of every monomial $X^k$
with $0\Le k<N$. In both problems a single $K_i$ can be much larger
than $Y$.

\citet[Theorem~24]{Spiroids} obtain the factor
$2^{5\sqrt{\log N}}$ for modular composition of degree $N$ over a
single residue ring. Here the moduli vary with the divisors. We
compute the remainders exactly and approximate the sum of their
normalized linear functionals modulo one.

For $0\Le k<N$ write $k=\sum_{j=0}^{b-1}e_j B^j$. Replace $X^k$ in
$T$ by $Z^e$ and fill unused positions with zeros to obtain
$\widehat T$. Substituting the remainders of the powers $X^{B^j}$
for the variables gives a polynomial congruent to $T$ in each
quotient. We evaluate these substitutions at integer points, using
interpolation as in \citet[Section~4]{HL}. The number of auxiliary
moduli for each $i$ will depend on $K_i$.

\subsection{Two integer reconstructions}
For exact multivariate evaluation over the integers by reduction
to prime fields, see \citet[Theorem~4.1]{GH}.
We track entry lengths separately for evaluation and its transpose.

\begin{lemma}\label{lem:integer-grid}
Suppose the points and polynomial coefficients in \eqref{eq:grid-maps}
are integers of $O(Y)$ bits per entry. Allow $O(LY)$ bits per
weight. For $M=O(NL^2)$ points either map over the integers can be
computed deterministically with bit complexity
\begin{equation}\label{eq:batch-cost}
  \widetilde O\bigl(NYB^5 2^b\bigr)
  \subseteq\widetilde O\bigl(NY\,2^{5\sqrt{\log N}}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
An empty point list gives an empty evaluation or a zero array.
Otherwise let $\ell_1$ be the largest bit length of the absolute values
of the coefficients or weights in the requested map. Let $\ell_2$ be
the corresponding maximum for the coordinates. Allow one bit for
zero. Every signed output has magnitude below $2^{u-1}$ for
\begin{equation*}
  u=\ell_1+L\ell_2+\lceil\log(2M+2B^b)\rceil+2=O(LY).
\end{equation*}
Indeed each term has fewer than $L$ coordinate factors and just
one coefficient or weight.

Choose distinct outer primes with product above $2^u$. Sieve with
a doubling cutoff and test the product by a balanced tree at each
cutoff. By Chebyshev's bounds
a cutoff of $O(LY)$ suffices and the total bit length of the primes
is $O(LY)$. Reduce each input by a remainder tree. At each outer
prime take least nonnegative representatives, now of $O(\ell)$ bits.

For each outer prime solve the integer problem on these new inputs.
Using the bit length of the largest outer prime for both $\ell_1$ and
$\ell_2$ in the preceding formula gives a common bound $u'=O(L\ell)$ in
place of $u$. Use Lemma~\ref{lem:supply} once to find $u'+1$
distinct inner primes. Their product exceeds $2^{u'}$. If this
search fails, $N$ is bounded independently of $Y$. Evaluate the
original integer sums directly in $\widetilde O(Y)$ bit operations
in that case.

For each pair of primes reduce the outer representatives modulo
the inner prime and apply Proposition~\ref{prop:prime}. Reconstruct
the signed integer outputs over the inner primes, reduce these
integers modulo the outer prime and reconstruct over the outer
primes. The output bounds make both centered reconstructions
exact. Both maps in \eqref{eq:grid-maps} are polynomial expressions
in the integer data, so a prime may occur at both levels. For the
transpose we reconstruct weighted sums at both levels.

There are $O(L^2Y\ell)$ pairs. Multiplying by \eqref{eq:prime-cost}
and using $L\Le bB$ gives the first bound in \eqref{eq:batch-cost}.
For the conversions there are $O(B^b+bM)=\widetilde O(NL^2)$ integers.
Per integer the outer tree uses $O(LY)$ bits of moduli and each
of $O(LY)$ inner trees uses $O(L\ell^2)$ bits of moduli. The trees
of Section~\ref{sec:local} thus cost $\widetilde O(NL^4Y)$ bit
operations in all, including the reductions of reconstructed outputs.
This is within the first bound. The second follows from
\eqref{eq:grid-factor}.
\end{proof}

\begin{procedure}[!htbp]
\caption{IntegerGrid(points, data, direction)}\label{proc:IntegerGrid}
\lIf{$M=0$}{\KwRet the empty list in forward mode and the zero array otherwise}
Take $\ell_1,\ell_2$ to be the maximum bit lengths of the data and the coordinates, counting one bit for zero\;
$u\gets\ell_1+L\ell_2+\lceil\log(2M+2B^b)\rceil+2$\;
Double the sieve cutoff from $2$ until the outer primes have product above $2^u$, testing by a balanced tree\;
$k\gets$ bit length of the largest outer prime, \quad $u'\gets u-\ell_1-L\ell_2+(L+1)k$\;
$Q\gets2(B-1)$, \quad $m\gets\lceil\log B\rceil$, \quad $\ell\gets\lceil\log(2NY)\rceil$\;
For $m\Ge6$ sieve $b<q\Le Q\ell^{48}$ for $u'+1$ distinct inner primes with divisors $t\mid q-1$ in $[Q(1-3/m),Q]$ as in \eqref{eq:suitable}\;
\lIf{$m<6$ or too few primes}{\KwRet the direct integer sums in \eqref{eq:grid-maps}}
Reduce all inputs to least nonnegative representatives at all outer primes by remainder trees\;
\ForEach{outer prime}{
  Reduce its representatives at all inner primes by remainder trees\;
  For each pair $(q,t)$ call \CallProc{PrimeGrid} with these residues in the requested direction\;
  Reconstruct by centered CRT over the inner primes and reduce modulo the outer prime\;
}
\KwRet the centered CRT over the outer primes\;
\end{procedure}

\Needspace{10\baselineskip}
\subsection{Auxiliary moduli and interpolation}
Take an output modulus $P\Ge 2$ with $\log P=O(Y)$. For the
remainder computation alone we may take $P=2$. The empty list of
$G_i$ gives empty remainders and a zero functional, so assume that
the list is nonempty. Use the least nonnegative coefficient
representatives of
\begin{equation}\label{eq:substitution}
  U_{ij}=R_i(X^{B^j}),\qquad 0\Le j<b,
\end{equation}
and write $U_i$ for this tuple of integer polynomials. Put
\begin{equation}\label{eq:node-size}
  M_i=Lm_i,\qquad
  h_i=Y+L\bigl(K_i+\lceil\log(2m_i)\rceil\bigr)
       +\lceil\log(2B^b)\rceil+4.
\end{equation}
For each $i$ take powers $q_{i\nu}$ of distinct primes larger than
$\max_j M_j$, with
\begin{equation}\label{eq:aux-modulus}
  Q_i=\prod_\nu q_{i\nu}>16P\biggl(1+\sum_j M_j\biggr)2^{h_i}.
\end{equation}
For every $0\Le t<M_i$ form the point $z_{i\nu t}$ whose $j$th
coordinate is the least nonnegative residue of $U_{ij}(t)$ modulo
$q_{i\nu}$. The nodes $t$ have pairwise invertible differences
modulo $q_{i\nu}$, even if the resulting points coincide.

\begin{lemma}\label{lem:nodes}
Each $U_i^e$ and each $\widehat T(U_i)$ for $\deg T<N$ and
$\|T\|_\infty<2^Y$ has degree below $M_i$ and coefficients of
absolute value below $2^{h_i}$. The auxiliary powers can be chosen
with $O(Y)$ bits each and the data computed in $\widetilde O(NL^2Y)$
bit operations. With $s_i$ powers at $i$ we have
\begin{equation}\label{eq:node-count}
  M=\sum_i M_i s_i=O(NL^2),\qquad
  \sum_i M_i\log Q_i=O(NL^2Y).
\end{equation}
\end{lemma}

\begin{proof}
The bounds on degree and height follow from $|e|<L$,
$\|U_{ij}\|_1\Le m_i2^{K_i}$ and at most $B^b$ summands.
The exponents in \eqref{eq:substitution} have $O(\ell)$ bits by
\eqref{eq:grid-sizes}. Modular powering and monic division compute
the $U_{ij}$ in $\widetilde O(\sum_i m_iK_i)$ bit operations.

Let $s_i$ be the least positive integer such that $2^{Ys_i}$
exceeds the right hand side of \eqref{eq:aux-modulus}. By
\eqref{eq:node-size}, $h_i=O(L(Y+K_i))$ and
$\log(1+\sum_i M_i)=O(Y)$. Hence
\begin{equation*}
  s_i=O\bigl(L(1+K_i/Y)\bigr),\qquad \max_i s_i=O(NL),
\end{equation*}
since $K_i=O(NY)$ by \eqref{eq:batch-budget}.
Sieve a common list of $\max_i s_i$ primes above $\max_i M_i$.
Both quantities are $O(NL)$, so a cutoff of $\widetilde O(NL)$
suffices. The primes have $O(\log(2N))$ bits. For each $i$ use the
first $s_i$ primes, each raised to the least power at least $2^Y$.
As in Section~\ref{sec:local} these powers take $\widetilde O(Y)$
bit operations each and have $O(Y)$ bits. Thus
$\log Q_i=O(L(Y+K_i))$. Summing $M_i s_i$ and $M_i\log Q_i$
using \eqref{eq:batch-budget} gives \eqref{eq:node-count}.

Use remainder trees to reduce the coefficients of the $U_{ij}$ to
the auxiliary powers for $i$ before evaluating at the nodes. For
each power a product and remainder tree on $X-t$ evaluates a
polynomial of degree below $M_i$ at these nodes. By the arithmetic
bounds of Section~\ref{sec:local} the total bit cost, including the
powers and point coordinates, is
\let\ProofEndMark\relax
\begin{equation*}
  \tag*{$\square$}
  \widetilde O\biggl(b\sum_i m_i(K_i+\log Q_i)+bMY\biggr)
  \subseteq\widetilde O(NL^2Y).
\end{equation*}
\end{proof}

\begin{proposition}\label{prop:remainders}
Under \eqref{eq:batch-budget}, for an integer polynomial $T$ of
degree below $N$ with $\|T\|_\infty<2^Y$, all $R_i(T)$ can be
computed exactly in the bit bound \eqref{eq:batch-cost}.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:integer-grid} to $\widehat T$ at all the points
of Lemma~\ref{lem:nodes} together. Reduce each value at $z_{i\nu t}$
modulo $q_{i\nu}$. It is the value of $\widehat T(U_i)$ at $X=t$
over this ring. Interpolation at $0,\ldots,M_i-1$ gives the polynomial
modulo $q_{i\nu}$ by the degree bound.

For the interpolation set
\begin{equation}\label{eq:lagrange}
  V_i(X)=\prod_{t=0}^{M_i-1}(X-t),\qquad
  \Lambda_{it}(X)=\frac{V_i(X)}{(X-t)V_i'(t)}.
\end{equation}
Each $V_i'(t)$ is a unit. Evaluate $V_i'$ by a remainder tree and
use the given values divided by these derivatives as numerators
over $X-t$. Add the fractions by a product tree. The numerator
over $V_i$ is the interpolant. This is Lagrange
interpolation with basis $\Lambda_{it}$, at bit cost
$\widetilde O(M_i\log q_{i\nu})$.

Reconstruct the coefficients over the powers for each $i$ by centered
Chinese remaindering. Lemma~\ref{lem:nodes} and \eqref{eq:aux-modulus}
give the exact integer polynomial $\widehat T(U_i)$. Reducing it
modulo $(P_i,G_i)$ gives $R_i(T)$, since $U_i^e$ represents $X^k$
for the digits of $k$.

Reducing $M$ integers of $O(LY)$ bits each costs
$\widetilde O(NL^3Y)$ bit operations. Interpolation and reconstruction
cost $\widetilde O(NL^2Y)$ by \eqref{eq:node-count}. The last
reductions and divisions have the same bound since
\begin{equation*}
  \sum_i M_i(h_i+K_i)=O\biggl(L^2\sum_i m_i(Y+K_i)\biggr)=O(NL^2Y).
\end{equation*}
All these costs fit in \eqref{eq:batch-cost} as $L\Le bB$.
\end{proof}

All calls in this section share $N,Y$ and $b,B,L$ from
\eqref{eq:box}. Each divisor list gives the pairs $(P_i,G_i)$.
For squared divisors use doubled degrees. Use balanced trees
for products and CRT, remainder trees for simultaneous reductions,
and binary powering in the indicated quotient rings.

\begin{procedure}[!htbp]
\caption{Nodes($P$, divisors)}\label{proc:Nodes}
$m_i\gets\deg G_i$, \quad $K_i\gets\operatorname{bits}(P_i)$, \quad $M_i\gets Lm_i$\;
$h_i\gets Y+L(K_i+\lceil\log(2m_i)\rceil)+\lceil\log(2B^b)\rceil+4$\;
$C\gets16P(1+\sum_j M_j)$, \quad $s_i\gets\lceil(h_i+\operatorname{bits}(C))/Y\rceil$ for each $i$\;
Sieve the first $\max_i s_i$ primes above $\max_j M_j$ and raise each to its least power at least $2^Y$\;
\ForEach{$i$}{
  Take the first $s_i$ powers as $q_{i\nu}$, \quad $Q_i\gets\prod_\nu q_{i\nu}$\;
  $U_{ij}\gets X^{B^j}\bmod(P_i,G_i)$ for $0\Le j<b$ in least nonnegative representatives\;
  Reduce all $U_{ij}$ to the $q_{i\nu}$ and evaluate on $0,\ldots,M_i-1$ by remainder trees\;
  $z_{i\nu t}\gets (U_{ij}(t)\bmod q_{i\nu})_{j=0}^{b-1}$ for $0\Le t<M_i$\;
}
\KwRet $M_i,q_{i\nu},Q_i,z_{i\nu t}$ for all indices\;
\end{procedure}

\begin{procedure}[!htbp]
\caption{Remainders($T$, divisors)}\label{proc:Remainders}
\lIf{the list is empty}{\KwRet the empty list}
Use \CallProc{Nodes}($2$, divisors) and set the array $\widehat T$ to zero\;
For each $k<N$ put $[X^k]T$ at the base $B$ digits of $k$, least significant first\;
Evaluate $\widehat T$ at all $z_{i\nu t}$ in a single forward call to \CallProc{IntegerGrid}\;
\ForEach{$i,\nu$}{
  Reduce the values for $t=0,\ldots,M_i-1$ modulo $q_{i\nu}$\;
  Interpolate in $t$ below degree $M_i$ using the basis in \eqref{eq:lagrange} and a product tree\;
}
For each $i$ reconstruct the coefficients by centered CRT over $\nu$ to obtain $T_i$\;
\KwRet $\bigl(T_i\bmod(P_i,G_i)\bigr)_i$ (Proposition~\ref{prop:remainders})\;
\end{procedure}

\FloatBarrier

\subsection{The transposed map}

For transposed multipoint evaluation and interpolation over a field, see \citet[Sections~6.1--6.3]{BLS}.
Given a vector $\xi_i$ of $m_i$ weights modulo $P_i$, define
\begin{equation}\label{eq:functional}
  \mathcal L_i(T)=\frac{\langle\xi_i,R_i(T)\rangle}{P_i}\pmod 1.
\end{equation}
We transfer these functionals to the interpolation nodes. Rounding
first to the denominators $Q_i$ and then to a common power of two
avoids forming a product of all the $P_i$.

\begin{proposition}\label{prop:transpose}
Under \eqref{eq:batch-budget}, if $\log P=O(Y)$ and $P\Ge 2$, we
can find integers $0\Le a_k<P$ with
\begin{equation}\label{eq:transpose}
  \operatorname{dist}\biggl(\frac{a_k}{P}-\sum_i\mathcal L_i(X^k),
    \mathbb Z\biggr)<\frac{9}{16P}<\frac1P,\qquad 0\Le k<N.
\end{equation}
The algorithm is deterministic with bit cost \eqref{eq:batch-cost}.
\end{proposition}

\begin{proof}
For $0\Le j<M_i$ let $v_{ij}$ be the least nonnegative residue of
$\langle\xi_i,R_i(X^j)\rangle$ modulo $P_i$. The first $m_i$ terms
are the entries of $\xi_i$. The relation $G_i=0$ gives a recurrence
whose generating series has denominator $X^{m_i}G_i(1/X)$ with
constant term one. Multiply the initial series by this denominator
and truncate below degree $m_i$ to get the numerator. Power series
division now gives all $M_i$ terms.

For the digits $e$ of $k$, the polynomial $U_i^e$ represents $X^k$
in the local quotient. Thus
\begin{equation}\label{eq:monomial-pairing}
  \sum_i\mathcal L_i(X^k)\equiv
  \sum_i\sum_{j=0}^{M_i-1}\frac{v_{ij}}{P_i}[X^j]U_i^e\pmod 1.
\end{equation}
Round $Q_i v_{ij}/P_i$ to a nearest integer $c_{ij}$, breaking ties
downward. By Lemma~\ref{lem:nodes} and \eqref{eq:aux-modulus},
replacing $v_{ij}/P_i$ by $c_{ij}/Q_i$ changes the sum by at most
\begin{equation*}
  \sum_i \frac{M_i 2^{h_i}}{2Q_i}<\frac{1}{32P}.
\end{equation*}

Distribute the fractions by Chinese remaindering, using
\begin{equation*}
  c_{i\nu j}=c_{ij}(Q_i/q_{i\nu})^{-1}\bmod q_{i\nu},\qquad
  \frac{c_{ij}}{Q_i}\equiv\sum_\nu
  \frac{c_{i\nu j}}{q_{i\nu}}\pmod 1.
\end{equation*}
To compute the inverses, reduce $Q_i$ to each $q_{i\nu}^2$ by a
remainder tree, divide the residue by $q_{i\nu}$ and invert modulo
$q_{i\nu}$. Distribute each $c_{ij}$ by a remainder tree as well.

Fix $i,\nu$. Over $\mathbb Z/q_{i\nu}\mathbb Z$ take the linear
functional $\mathcal A$ on polynomials of degree below $M_i$
specified by $\mathcal A(X^j)=c_{i\nu j}$. By \eqref{eq:lagrange}
its weights at the nodes are
\begin{equation*}
  \lambda_{i\nu t}=\mathcal A(\Lambda_{it})
  =\frac{\mathcal A(V_i(X)/(X-t))}{V_i'(t)}.
\end{equation*}
To compute the numerators at all $t$, write $V_{ij}=[X^j]V_i$,
zero beyond the degree. Since $V_i(t)=0$, the coefficient of $X^j$
in $V_i(X)/(X-t)$ is $\sum_{h\Ge 0}V_{i,j+h+1}t^h$. The numerators
are therefore the values at the nodes of the polynomial whose
coefficient at $h$ is $\sum_{j=0}^{M_i-1}c_{i\nu j}V_{i,j+h+1}$.
One reversed convolution and multipoint evaluation suffice.

Take least nonnegative representatives of the node weights. Applying
the interpolation identity to $U_i^e$ shows that the rounded sum in
\eqref{eq:monomial-pairing} equals
\begin{equation}\label{eq:node-sum}
  \sum_{i,\nu,t}\frac{\lambda_{i\nu t}}{q_{i\nu}}z_{i\nu t}^{\,e}
  \pmod 1.
\end{equation}
Indeed the numerator on each component agrees with
$\mathcal A(U_i^e)$ modulo $q_{i\nu}$ after summing over $t$.

Choose the least power of two $Q'$ strictly larger than
\begin{equation*}
  16P(M+1)\bigl(1+\max_{i,\nu} q_{i\nu}\bigr)^L.
\end{equation*}
In \eqref{eq:node-sum} round each weight $\lambda_{i\nu t}/q_{i\nu}$
to the nearest multiple of $1/Q'$. Since $|e|<L$, each monomial
has absolute value at most $(1+\max_{i,\nu}q_{i\nu})^L$. The total
error of this rounding on any coordinate is below $1/(32P)$.
The new numerators have $O(LY)$ bits. Apply the weighted map of
Lemma~\ref{lem:integer-grid} to them at the integer points
$z_{i\nu t}$. Divide the resulting sums by $Q'$ and round to the
nearest multiple of $1/P$ modulo one. Break ties downward in both
roundings. For the digits of $k$ take the least nonnegative
residue of the resulting numerator as $a_k$. This last rounding
contributes at most $1/(2P)$. The three errors have sum less than
$(1/32+1/32+1/2)/P$, proving \eqref{eq:transpose}.

By \eqref{eq:batch-budget} and \eqref{eq:node-count}, the recurrence,
first rounding, distribution of residues and transfer to the nodes
have total bit cost
\begin{equation*}
  \widetilde O\biggl(\sum_i M_i(K_i+\log Q_i)\biggr)
  \subseteq\widetilde O(NL^2Y).
\end{equation*}
The second and final roundings cost $\widetilde O((M+B^b)LY)$
bit operations, within \eqref{eq:batch-cost}. The weighted map
satisfies that bound as well.
\end{proof}

For the three roundings in this procedure and for the correction
in the second projection, write $\operatorname{rnd}(x)=\lceil x-1/2\rceil$.
The entrywise rounding in \CallProc{ShortRows} uses the opposite tie rule.

\begin{procedure}[!htbp]
\caption{Transfer($P$, divisors, weights $\xi_i$)}\label{proc:Transfer}
\lIf{the list is empty}{\KwRet $N$ zeros}
Use \CallProc{Nodes}($P$, divisors), \quad $M\gets\sum_{i,\nu}M_i$\;
\ForEach{$i$}{
  $D\gets X^{m_i}G_i(1/X)$, \quad $U\gets D\sum_{j<m_i}\xi_{ij}X^j\bmod X^{m_i}$ over $\mathbb Z/P_i\mathbb Z$\;
  $v_{ij}\gets [X^j](U/D\bmod X^{M_i})$ for $0\Le j<M_i$ in least nonnegative representatives\;
  $c_{ij}\gets\operatorname{rnd}(Q_i v_{ij}/P_i)$ for $0\Le j<M_i$\;
  Use remainder trees for $Q_i\bmod q_{i\nu}^2$ and $c_{ij}\bmod q_{i\nu}$ over all $\nu$\;
  \ForEach{$\nu$}{
    $q\gets q_{i\nu}$, \quad $u\gets((Q_i\bmod q^2)/q)^{-1}\bmod q$\;
    $c_{i\nu j}\gets (c_{ij}\bmod q)u\bmod q$ for all $j$\;
    $V_i\gets\prod_{t=0}^{M_i-1}(X-t)\bmod q$\;
    Set $[X^h]A=\sum_{j<M_i}c_{i\nu j}[X^{j+h+1}]V_i\bmod q$ for $0\Le h<M_i$ by reversed convolution\;
    $\lambda_{i\nu t}\gets A(t)/V_i'(t)\bmod q$ by multipoint evaluation for $0\Le t<M_i$\;
  }
}
$Q'\gets$ least power of two exceeding $16P(M+1)(1+\max_{i,\nu}q_{i\nu})^L$\;
$w_{i\nu t}\gets\operatorname{rnd}(Q'\lambda_{i\nu t}/q_{i\nu})$ with $0\Le\lambda_{i\nu t}<q_{i\nu}$\;
Compute $b_e\gets\sum_{i,\nu,t} w_{i\nu t}z_{i\nu t}^e$ by one transposed call to \CallProc{IntegerGrid}\;
For $0\Le k<N$ take $e$ to be the base $B$ digits of $k$ and set $a_k\gets\operatorname{rnd}(P b_e/Q')\bmod P$\;
\KwRet $(a_0,\ldots,a_{N-1})$ satisfying \eqref{eq:transpose}\;
\end{procedure}

\FloatBarrier

\subsection{Hensel lifting at different precisions}
\begin{corollary}\label{cor:unequal}
Let $p$ be prime. Let $T\in\mathbb Z[X]$ have degree below $N$ and
$\|T\|_\infty<2^Y$. Suppose reduction modulo $p$ preserves its
degree and gives a squarefree polynomial. Given pairwise coprime
monic divisors of $T\bmod p$ of positive degrees $m_i$, their
monic lifts to powers $P_i=p^{a_i}$ satisfying \eqref{eq:batch-budget}
can be computed deterministically within \eqref{eq:batch-cost}.
\end{corollary}

\begin{proof}
For each unfinished factor $G_i$ known modulo $p^a$ increase the
exponent to $a'=\min(2a,a_i)$. Choose a monic representative at the
new precision. Apply Proposition~\ref{prop:remainders} with divisors
$G_i^2$ to all unfinished factors together. Dividing the remainders
by $G_i$ gives, modulo $p^{a'}$,
\begin{equation}\label{eq:square-rem}
  T=C_0+G_i C_1+G_i^2 U,\qquad \deg C_0,\deg C_1<m_i.
\end{equation}
Here $C_0$ vanishes modulo $p^a$. Modulo $p$, the polynomial $C_1$
is the cofactor of $G_i$ reduced modulo $G_i$ and hence a unit in
the quotient by squarefreeness. Initialize its inverse at $a=1$
by square remainders and extended gcd over $\mathbb F_p$.

Take any lift $v$ of the inverse known at exponent $a$ and compute
$\Delta=C_0v\bmod G_i$ at exponent $a'$.
The choice of lift does not matter since $p^a$ divides $C_0$ and
$a'\Le 2a$. In particular,
\begin{equation*}
  C_0-\Delta C_1\equiv C_0(1-vC_1)\equiv 0\pmod{(p^{a'},G_i)}.
\end{equation*}
Both $\Delta$ and the quotient of $C_0-\Delta C_1$ by $G_i$
vanish modulo $p^a$, the latter by monic division. In the quotient
by $G_i+\Delta$ we have $G_i=-\Delta$. Thus both $C_0-\Delta C_1$
and $G_i^2 U$ in the resulting expression for $T$ vanish at the
new precision. The corrected factor is $G_i+\Delta$. Uniqueness
follows from the two-factor lifting argument of Lemma~\ref{lem:lift}.

Recompute \eqref{eq:square-rem} with the corrected factors.
Denote the new cofactor residue by $C_1'$. It agrees with $C_1$
modulo $p^a$. In the corrected quotient update
\begin{equation*}
  v\gets v(2-C_1'v)\bmod(p^{a'},G_i+\Delta).
\end{equation*}
The error $1-C_1'v$ squares and $a'\Le2a$, so the updated inverse
is correct modulo $p^{a'}$.
Each round uses a constant number of simultaneous remainder
computations with degrees doubled and moduli at most the respective
targets. The bounds in \eqref{eq:batch-budget} still hold. All
other arithmetic costs $\widetilde O(NY)$ bit operations per round.
Since $a_i\Le K_i=O(NY)$, there are $O(\log(NY))$ rounds.
\end{proof}

For a list of current lifts $G_i$ at powers $P_i'$, a square
remainder step calls \CallProc{Remainders} on $T$ with all pairs
$(P_i',G_i^2)$ in the list. Dividing each returned residue by $G_i$
gives the quotient $C_{1i}$ and remainder $C_{0i}$ of
\eqref{eq:square-rem}. The next procedure starts from the original
modular factors even if larger lifts are available.

\begin{procedure}[!htbp]
\caption{LocalLifts($T,p$, factors and target powers)}\label{proc:LocalLifts}
For each index $i$ set $G_i$ to its input monic factor of $T\bmod p$ and $P_i'\gets p$\;
Keep a list of active indices with $P_i'<P_i$ and omit calls on empty lists\;
Take square remainders on the active list and set $v_i\gets C_{1i}^{-1}\bmod(p,G_i)$ by extended gcd\;
\While{the active list is nonempty}{
  $P_i'\gets\min((P_i')^2,P_i)$ for all active $i$\;
  Lift the coefficients of $G_i,v_i$ by least nonnegative representatives to $P_i'$\;
  Take square remainders on the active list\;
  $G_i\gets G_i+\bigl(C_{0i}v_i\bmod(P_i',G_i)\bigr)$ for each active $i$\;
  Remove all $i$ with $P_i'=P_i$ from the active list, keeping their $G_i$\;
  Take square remainders again for the remaining indices with the corrected $G_i$\;
  $v_i\gets v_i(2-C_{1i}v_i)\bmod(P_i',G_i)$ for each remaining $i$\;
}
\KwRet the pairs $(P_i,G_i)$ for all selected indices (Corollary~\ref{cor:unequal})\;
\end{procedure}

\FloatBarrier

\Needspace{14\baselineskip}
\section{Two projections and rank descent}\label{sec:double}
Return to a stage of Section~\ref{sec:pivots} with $|I|\Le 8s$.
Use $L=\Lambda r$ and the scales of \eqref{eq:scales}.
The first projection $\theta$ uses the common modulus $P$.
The second projection uses the selected local factors to test the
same rows at the precisions in \eqref{eq:local-precision}.
Both columns will have denominator $P$.

\subsection{The second column}
Apply Section~\ref{sec:batch} with $N=n+1$, $Y$ as in
\eqref{eq:common} and $G_i=F_i(P_i)$ for $i\in I$.
Once $I$ is fixed, draw the $\xi_i$ independently and uniformly
from $(\mathbb Z/P_i\mathbb Z)^{m_i}$. Use these weights in
\eqref{eq:functional}. Compute the entries in \eqref{eq:transpose}
and let $a$ consist of the first $n$ entries, omitting the one for
$X^n$. For $i\in I$ round $\mathcal L_i(f')$ to the nearest
multiple $\rho_i/P$ of $1/P$ modulo one, breaking ties downward.
Set $\rho_i=0$ outside $I$. With $D_i$ as in \eqref{eq:derivatives}
at the common modulus put
\begin{equation}\label{eq:second}
  \eta_i=\frac{\langle a,D_i\rangle-\rho_i}{P}\pmod 1
  \qquad(1\Le i\Le r).
\end{equation}
For $I=\varnothing$ take $\eta=0$. Let $Z$ be the integer matrix
returned by Proposition~\ref{prop:rows} for $\theta,\eta$.
We replace $V$ by the binary intersection $V'$ in \eqref{eq:intersection}.

\begin{algorithm}[!htbp]
\caption{Two projections at unequal precisions}\label{alg:double}
\Fn{\FDouble{$F$, optional $p$}}{
  $d\gets\deg F$, \quad $H\gets 1+\lceil\log\|F\|_\infty\rceil$\;
  $c,f,p,(F_i(p),e_i)_{i=1}^r,\mathcal P\gets$ \CallProc{Prepare}($F$, optional $p$)\;
  \lIf{$r=1$}{\KwRet $c$ and $(f,e_1)$}
  $n\gets\deg f$, \quad $N\gets n+1$, \quad $m_i\gets\deg F_i(p)$ for all $i$\;
  $D_p,L,\Lambda,R,S\gets$ \CallProc{Scales}($r,p,d,H$), \quad $Y\gets65536(D_p+Lr)$\;
  $P\gets$ least power of $p$ at least $2^Y$ as in \eqref{eq:common}\;
  Store the tree from \CallProc{LiftTree}($P$) for all trials\;
  $L_0\gets\lfloor P/(4n^3\|f\|_\infty S)\rfloor$\;
  \While{\KwTrue}{
    $U\gets I_r$ over $\mathbb F_2$ with rows indexed by the pivots, \quad $s\gets\lfloor r/2\rfloor$\;
    Draw a fresh $u$ uniformly from $\{0,\ldots,L_0-1\}^n$\;
    $v\gets$ \CallProc{Pairings}($u$), \quad $\theta_i\gets v_i/P\bmod 1$ for every $i$ throughout this trial\;
    \While{$s>0$}{
      $I\gets$ \CallProc{SelectPivots}($U$) with fresh test primes\;
      \lIf{$|I|>8s$}{\KwBreak}
      $\eta\gets 0\in\mathbb Q^r$, \quad $\rho\gets 0\in\mathbb Z^r$\;
      \If{$I\ne\varnothing$}{
        Find the largest integer $h_s\Ge 0$ with $p^{s h_s}\Le 2^{nY}$ by doubling and binary search\;
        $P_i\gets p^{1+\lfloor h_s/m_i\rfloor}$ for $i\in I$ as in \eqref{eq:local-precision}\;
        Obtain the pairs $(P_i,G_i)$ from \CallProc{LocalLifts}($f,p$, $F_i(p),P_i$ for $i\in I$)\;
        Draw fresh independent $\xi_i$ uniformly in $(\mathbb Z/P_i\mathbb Z)^{m_i}$ for $i\in I$\;
        $a\gets$ first $n$ entries of \CallProc{Transfer}($P$, pairs, $\xi_i$) with $N,Y$ as above\;
        $(T_i)_{i\in I}\gets$ \CallProc{Remainders}($f'$, pairs)\;
        \ForEach{$i\in I$}{
          $v_i'\gets\langle\xi_i,T_i\rangle\bmod P_i$, \quad $\rho_i\gets\operatorname{rnd}(P v_i'/P_i)\bmod P$\;
        }
        $w\gets$ \CallProc{Pairings}($a$) on the common tree\;
        $\eta_i\gets((w_i-\rho_i)\bmod P)/P$ for \emph{all} $i=1,\ldots,r$ as in \eqref{eq:second}\;
      }
      $Z\gets$ \CallProc{ShortRows}($\theta,\eta$) using the products of Proposition~\ref{prop:integer-product}\;
      $U\gets$ \CallProc{Intersect}($U,Z$) over $\mathbb F_2$, \quad $s\gets\lfloor s/2\rfloor$\;
    }
    \lIf{$s>0$}{\KwContinue}
    $A\gets$ \CallProc{Certify}($U$) by grouping equal binary columns and checking the product\;
    \lIf{$A\ne\bot$}{\KwRet $A$}
  }
}
\end{algorithm}

In Algorithm~\ref{alg:double} a break leaves $s>0$ and starts
a new trial. Both a break and a failed certification discard all
trial data. We retain the preparation and the tree at $P$.

\begin{lemma}\label{lem:retention}
For every draw, $W_2\subseteq V'$ whenever $W_2\subseteq V$. Conditional on the choices through
selection, the expected bit cost of constructing $\eta$ is
\begin{equation*}
  \widetilde O\bigl((n+1)Y\Phi(n+1)\bigr).
\end{equation*}
\end{lemma}

\begin{proof}
For a block $C$ belonging to $g$ let $T_C=fg'/g$. By
\eqref{eq:block-sum} the sum of the $D_i$ on $C$ is $T_C$ modulo
$P$. Applying Lemma~\ref{lem:derivatives} separately at each
$P_i$, even if $P_i>P$, gives
\begin{equation*}
  R_i(T_C)=
  \begin{cases}
     R_i(f') & i\in C,\\
     0       & i\notin C
  \end{cases}
  \qquad(i\in I).
\end{equation*}
In the sum of \eqref{eq:second} over $C$, the integer vector $a$
therefore pairs with $T_C$ modulo $P$. By \eqref{eq:transpose},
$\langle a,T_C\rangle/P$ differs from
$\sum_{i\in I}\mathcal L_i(T_C)$ by at most $\|T_C\|_1/P$ modulo
one. The sum of functionals equals $\sum_{i\in I\cap C}\mathcal L_i(f')$.
The corrections cancel this sum up to the rounding errors. Thus
\begin{equation*}
  \operatorname{dist}\biggl(\sum_{i\in C}\eta_i,\mathbb Z\biggr)
  \Le\frac{\|T_C\|_1+r/2}{P}
  \Le\frac{n^3\|f\|_\infty+r/2}{P}<\frac1{4S},
\end{equation*}
using \eqref{eq:block-sum} and the lower bound for $P$
in Section~\ref{sec:pivots}. Together with \eqref{eq:distance-block}
this gives the block sum hypothesis of Proposition~\ref{prop:rows}.
The inclusion follows from Lemma~\ref{lem:intersections}.

The selected degrees sum to at most $n$ and \eqref{eq:budget} gives
\eqref{eq:batch-budget}. Also $Y\Ge\lceil\log(2N)\rceil$,
$\log P=O(Y)$ and all coefficients of $f$ and $f'$ have magnitude
below $2^Y$ by \eqref{eq:heights}.
Use Corollary~\ref{cor:unequal} to lift the selected factors,
Proposition~\ref{prop:transpose} for $a$ and
Proposition~\ref{prop:remainders} for the $R_i(f')$.
Each cost satisfies \eqref{eq:batch-cost}.

Rejection sampling the weights costs $\widetilde O(nY)$ in expectation
by \eqref{eq:budget}. For each $i\in I$ reduce the pairing with
$R_i(f')$ modulo $P_i$ before multiplying by $P$ and dividing by
$P_i$ with rounding. These operations take $\widetilde O(nY)$ bit
operations in all. Lemma~\ref{lem:projection} computes the pairings
with the $D_i$ from the common tree in the same bound.
\end{proof}

\FloatBarrier

\subsection{Simultaneous congruences}
Apply Proposition~\ref{prop:simultaneous} to $\theta$ at $j=r$ with
$\mathcal A=\{z\in\mathbb Z^r:\|z\|_\infty\Le R\}$. Then
$b_r=1$ and $P_r'=P$. The exceptional event has probability at
most $\pi_r$ for the whole trial.

\begin{lemma}\label{lem:congruences}
Suppose the conclusion of Proposition~\ref{prop:simultaneous}
holds for this box. Condition on the history through selection of
$I$. Except with probability at most $\pi_r$, every row of $Z$
satisfies \eqref{eq:rank-data} at $j=r$ with the common modulus $P$
and the individual moduli $P_i$.
\end{lemma}

\begin{proof}
Before drawing the $\xi_i$, fix one pair $q,T$ as in
\eqref{eq:witness} for each $z$ in the integer box
$\|z\|_\infty\Le R$ satisfying \eqref{eq:distance} for $\theta$.
This choice is for the proof only. For any such $z$,
\eqref{eq:second} gives
\begin{equation*}
  q\langle z,\eta\rangle\equiv
  \frac{\langle a,T\rangle-\sum_{i\in I}qz_i\rho_i}{P}\pmod 1,
\end{equation*}
since the entries of $a$ are integers. If $z$ also satisfies
\eqref{eq:distance} for $\eta$, the approximation in
\eqref{eq:transpose} and the rounding of the $\rho_i$ imply
\begin{equation}\label{eq:second-test}
  \operatorname{dist}\biggl(\sum_{i\in I}\mathcal L_i(T-qz_i f'),
       \mathbb Z\biggr)
  \Le\frac{J(1+r)R}{S}+\frac{\|T\|_1+rJR}{P}<\frac1{4J}.
\end{equation}
Indeed, $8J^2(1+r)R<S$ by \eqref{eq:scale-gaps}. For the second term
use $\|T\|_1\Le n\|T\|_\infty$ and \eqref{eq:witness} to obtain
\begin{equation*}
  \log\bigl(8J(\|T\|_1+rJR)\bigr)
  \Le 14D_p+640Lr<Y.
\end{equation*}

Fix a row for which no integer $1\Le k<J$ satisfies
\begin{equation}\label{eq:annihilation}
  kR_i(T-qz_i f')=0\qquad(i\in I).
\end{equation}
At each such frequency $k$ some coefficient on the left is
nonzero modulo its $P_i$. The corresponding coordinate of $\xi_i$
is uniform and independent of the others. Averaging its nontrivial
additive character gives zero. Hence the Fourier coefficient of
the sum in \eqref{eq:second-test} vanishes at every frequency from
$1$ to $J-1$. This argument requires no invertibility of $k$ modulo
$P_i$.

By Lemma~\ref{lem:circle} with $M_1=J$, the probability of
\eqref{eq:second-test} for this row is below $5/J$. Sum over the
at most $(2R+1)^r$ rows in the box. This costs at most $\pi_r$
by \eqref{eq:scale-gaps} and \eqref{eq:scales}. By Proposition~\ref{prop:rows},
every retained row passes both distance tests. Outside the stated
exceptional event, take $k$ as in \eqref{eq:annihilation} for each
such row, with $k=1$ for $I=\varnothing$. The row $v=kqz$
and polynomial $kT$ satisfy \eqref{eq:rank-data} since
\begin{equation*}
  J^2R\Le 2^{80Lr},\qquad J\|T\|_\infty\Le2^{10D_p+640Lr}.
\end{equation*}
We have used \eqref{eq:witness} without cancelling either multiplier.
\end{proof}

\subsection{Rank descent}
\begin{proposition}\label{prop:descent}
Suppose $W_2\subseteq V$ and $I$ contains every pivot of $V$ in a
block with at least two pivots. If the conclusion of
Lemma~\ref{lem:congruences} holds, then the updated space satisfies
\begin{equation}\label{eq:descent}
  \dim V'-t<s.
\end{equation}
\end{proposition}

\begin{proof}
For each block $C$ meeting $I$ fix a reference index in $C\cap I$.
Let $\partial$ be the integer matrix acting on the right that takes
the differences in $C\cap I$ from this reference, over all such
blocks. The kernel on $V$ modulo two is $W_2$. Indeed, a row in
the kernel agrees on all pivots within each block, including a
block with only one pivot. A linear combination of the indicators
therefore agrees with it at every pivot. Restriction to the pivots
is injective on $V$, and all the indicators lie in the kernel.

By Lemma~\ref{lem:retention} the kernel on $V'$ is still $W_2$.
Apply rank-nullity to \eqref{eq:intersection} and lift any nonzero
binary minor to an odd integer minor. With $k_C$ as in
Proposition~\ref{prop:rank} this gives
\begin{equation*}
  \dim V'-t
  \Le\operatorname{rank}_{\mathbb F_2}(Z\partial\bmod 2)
  \Le\operatorname{rank}_{\mathbb Q}(Z\partial)
  \Le\sum_C k_C.
\end{equation*}
Here $Z$ is the original integer matrix. We use the multipliers
in \eqref{eq:rank-data} only over $\mathbb Q$, since an even
multiplier could annihilate a binary row.

By \eqref{eq:common}, $P>2^{1024Lr}$. Take $j=r$ and $Q=nY/s$
in Proposition~\ref{prop:rank}. The local precisions in
\eqref{eq:local-precision} give $m_i\log P_i>Q$ for $i\in I$.
Thus \eqref{eq:rank-sum} yields
\begin{equation*}
  \sum_C k_C\Le\frac{2048n(D_p+Lr)}{nY/s}=\frac{s}{32}<s.
\end{equation*}
This proves the claim also when $I$ is empty.
\end{proof}

\subsection{Trials and expected cost}
\begin{proof}[Proof of Theorem~\ref{thm:double}]
Run Algorithm~\ref{alg:double} and condition on the entire output
of Proposition~\ref{prop:prepare}. For $r=1$ the immediate return
is correct as in Theorem~\ref{thm:single}. Suppose $r\Ge 2$.
Lemma~\ref{lem:retention} ensures $W_2\subseteq V$ after every
intersection for every choice of the random bits. Hence every
return is correct by Lemma~\ref{lem:certificate}.

Consider one trial on the event of Proposition~\ref{prop:simultaneous}
for the common column. Suppose that at each reached stage the
selection omits no pivot in a block with several pivots and that
the conclusion of Lemma~\ref{lem:congruences} holds. Initially
\begin{equation*}
  \dim V-t\Le r-1\Le 2\lfloor r/2\rfloor.
\end{equation*}
If $\dim V-t\Le 2s$ at the start of a stage, \eqref{eq:marks}
gives $|I|\Le 8s$, so the trial continues. By
\eqref{eq:descent} of Proposition~\ref{prop:descent}, the new
difference is at most $s-1\Le 2\lfloor s/2\rfloor$. This proves
the bound for the next stage. At $s=1$ we obtain $V=W_2$, so the
final certification succeeds.

A trial has at most $l=\lfloor\log r\rfloor$ stages. Count failure
of the common column once, using Proposition~\ref{prop:simultaneous}
at $j=r$. At each stage
condition on the history before the fresh primes for \eqref{eq:miss}
and then on the selection before the fresh weights for
Lemma~\ref{lem:congruences}. Summing the probabilities of a first
failure bounds the restart probability by
\begin{equation*}
  (1+l)\pi_r+ld\,4^{-\lceil8\log(2d)\rceil}<\frac12.
\end{equation*}
Indeed the two terms are at most $5r\,2^{-18Lr}$ and
$d^2(2d)^{-16}$, respectively. These events need not be detected
by the algorithm. Fresh trials have the same success bound conditional
on all previous failures. The trial count is almost surely finite
and has expectation less than two.

The power $P$, the reduction of $f$, the common tree and $L_0$ cost
$\widetilde O(nY)$ bit operations by Section~\ref{sec:pivots} and
Lemma~\ref{lem:lift}. This cost is incurred only once. Each trial
draws the weights of $\theta$ and computes the column in expected
cost $\widetilde O(nY)$ by Lemma~\ref{lem:projection} and rejection
sampling.

Proposition~\ref{prop:selection} bounds the expected cost of selection
by $\widetilde O(nY+n^2+r^3)$, even when the stage ends in a break.
Only after the check on $|I|$ do we compute the $P_i$, in
$\widetilde O(nY)$ bit operations. Lemma~\ref{lem:retention} gives
the cost of the second column. Both columns have denominator $P$
of $O(Y)$ bits. By Proposition~\ref{prop:rows} the extraction costs
\begin{equation}\label{eq:extract-cost}
  \widetilde O\bigl(rY+r\mathcal M(r)\bigr)
  =\widetilde O\bigl(rY+r^{13/4}\Psi(r)\bigr),
\end{equation}
using the second product in \eqref{eq:matrix-cost}.
The intersection costs $\widetilde O(r^3)$ by Lemma~\ref{lem:intersections}.
After the last intersection, sorting the binary columns costs
$\widetilde O(r^2)$. Certification costs $\widetilde O(nY)$ by
Lemma~\ref{lem:certificate}, also on rejection. Writing the output
costs $O(n(d+H))$ as in Section~\ref{sec:single}.

These conditional bounds hold at every reached stage.
The stage count is logarithmic, $n^2\Le nY$ and $r\Le n$.
Weighting each trial cost by the probability of reaching it
and summing the geometric bound gives the conditional expected bit
cost after preparation, including the common lift,
\begin{equation}\label{eq:conditional}
  \widetilde O\bigl(r^{13/4}\Psi(r)+(n+1)Y\Phi(n+1)\bigr).
\end{equation}
For $r=1$ use $Y=d+H$ in this estimate for the immediate return.
For $r\Ge2$, \eqref{eq:common} gives
$Y=\widetilde O(d+r^2+H)$ since $\Lambda$ is polylogarithmic.
The logarithmic parameter of Section~\ref{sec:grid} is
$O(\log(d+H))$. Use $n+1\Le2d$ and $\Phi(2d)\Le32\Phi(d)$
in \eqref{eq:conditional} and average over the preparation.
The expected preparation cost $\widetilde O(d(d+H))$ is absorbed
by the second term. This gives the theorem, with $r$ fixed if the
good prime was prescribed.
\end{proof}

\subsection{Matrix products and coefficient length}
Both algorithms allow either product in \eqref{eq:matrix-cost}.
Changing the product changes only $r\mathcal M(r)$ in the extraction
cost. Using the fast product in Algorithm~\ref{alg:single} gives
\begin{equation*}
  \widetilde O\bigl(\mathbb E_p\bigl[r^{13/4}\Psi(r)\bigr]+d^2(d+H)\bigr).
\end{equation*}
In particular, with fast products both algorithms have degree term
$d^{13/4+o(1)}$, hence $O_\epsilon(d^{13/4+\epsilon})$ for every
fixed $\epsilon>0$. With ordinary multiplication in
\eqref{eq:extract-cost}, Algorithm~\ref{alg:double} gives
\begin{equation*}
  \widetilde O\bigl(\mathbb E_p\bigl[r^4+d\Phi(d)(d+r^2+H)\bigr]\bigr)
  \subseteq\widetilde O\bigl(d^4+d\Phi(d)H\bigr).
\end{equation*}
The inclusion uses $r\Le d$ as in Corollary~\ref{cor:degree-height}.

For fixed $d,H$, a complete factorization has worst-case output
length $\Omega(dH)$ bits. Indeed, fix the leading coefficient at
$2^{H-1}$. For $H\Ge 2$ let each remaining coefficient range
independently from $0$ to $2^{H-1}-1$. For $H=1$ use $0$ and $1$.
The resulting polynomials have the prescribed degree and coefficient
length. Each complete output determines the input by multiplication,
including the signed content. Choose a shortest valid output string
for each input. Since there are fewer than $2^j$ binary strings of
length below $j$, some input requires at least $d\max(1,H-1)$ bits.
This also applies to algorithms with random choices and no erroneous
outputs.

At fixed degree Corollary~\ref{cor:degree-height} gives
$\widetilde O_d(H)$ expected bit operations for both algorithms.
For varying degree the full cost of Algorithm~\ref{alg:double} is
$\widetilde O(d\Phi(d)H)$ whenever
\begin{equation*}
  H\Ge d^{9/4}\Psi(d)/\Phi(d).
\end{equation*}
Indeed, then $d^{13/4}\Psi(d)\Le d\Phi(d)H$.
For ordinary products the corresponding condition is $H\Ge d^3/\Phi(d)$.
In these ranges the upper bounds are within a factor $d^{o(1)}$ of
the worst-case output lower bound, up to logarithms.

Using fast products throughout, choose Algorithm~\ref{alg:single}
for $d\Le 2^{25}$ and Algorithm~\ref{alg:double} above that threshold.
Since $\Phi(d)\Le d$ exactly when $\sqrt{\log d}\Ge5$ for $d\Ge2$,
this choice gives the expected bound
\begin{equation*}
  \widetilde O\bigl(d^{13/4}\Psi(d)+d\min\{d,\Phi(d)\}H\bigr).
\end{equation*}
The threshold compares the two upper bounds.

For $H=O(d^\tau)$ with fixed $\tau\Ge0$, Corollary~\ref{cor:degree-height}
gives the respective bounds
\begin{equation*}
  d^{\max\{4,2+\tau\}+o(1)},\qquad d^{\max\{13/4,1+\tau\}+o(1)}.
\end{equation*}
Here the two contributions have equal degree exponents at $\tau=2$
and $\tau=9/4$, respectively.

\FloatBarrier

\Needspace{38\baselineskip}
\section{An experimental comparison with FLINT}\label{sec:prism}

\subsection{The Prism implementation}

Prism is a C++20 library built on FLINT 3.6.0 \citep{FLINT}.
Its front end adapts FLINT's factorization and Zassenhaus routines.
Algorithm~\ref{alg:single} suggests a test for recombination.
Applying the same linear functional to the logarithmic derivatives
of the local factors gives an additive constraint on each true block.
Prism can use this test at a common lifting precision. Its choice
of constraints and precision depends on the input, and a call can
finish before any projection.

\begin{enumerate}
  \item \emph{Preprocessing.}
    Prism handles content and multiplicities separately. It calls
    FLINT's factorization routine on inputs of degree at most three
    and on some low-degree components. It tests
    for special structure, such as a power substitution exposed
    by a shift. When a substitution lowers the degree, Prism
    factors the smaller polynomial and checks for further
    splitting after undoing the substitution.

  \item \emph{Choice of prime.}
    An irreducible reduction of unchanged degree certifies
    irreducibility of a primitive component. When a reduction
    has many factors, Prism may change the prime or intersect
    the sets of possible factor degrees from several reductions
    \citep[Section~3.3]{ASZ}. For large monic inputs Prism
    can order candidate primes by the cost of computing $X^p$
    modulo the input over $\mathbb F_p$. As it removes factors
    of a given degree, it continues with the reduced modulus.

  \item \emph{Lifting.}
    Prism tries to recover small factors at low precision, as in
    the early detection method of \citet{Wang1983}.
    When the modulus fits in one word and there are many local
    factors, Prism can group them by total degree. It first lifts
    the group products, then refines each group at the same
    precision. After an exact division, it can try a different
    prime for the quotient to reduce the number of local factors.
    Reusing a lift requires the same component, prime and indexing.

  \item \emph{Recombination.}
    Prism can test constraints from traces, power sums or
    symmetries before drawing dense random weights. It can use
    several such constraints at the same precision. A search
    over two halves of the index set or a lattice reduction
    gives a proposed grouping of the local factors. Floating-point
    computations can guide row operations. Prism checks the resulting
    lattice and the bounds for discarding rows in integer arithmetic.

  \item \emph{Verification.}
    The grouping test must separate indices in distinct true blocks.
    For the test by equality of columns,
    it suffices that the retained rows span the indicators of
    all but at most one true block. One of any two blocks then
    has an indicator in the span that distinguishes them.
    In particular, it suffices to cover blocks containing at
    most half the local factors. Prism checks each reconstructed
    factor against its prescribed local factors modulo $p$ and
    checks the product against the input component, using a product
    tree for large collections. A divisibility test alone leaves
    the factors to be split further.
\end{enumerate}

A failed trial may lead to a new projection or higher lifting
precision. The measured library uses its own reduction routines
and FLINT's LLL routines. It uses neither the recursive reduction of
Appendix~\ref{sec:recursive} nor the second projection at unequal
precisions in Algorithm~\ref{alg:double}. Theorems~\ref{thm:single}
and~\ref{thm:double} bound the costs of the two algorithms as stated.
The timings below cover complete library calls.

\subsection{Single calls to the two libraries}

We compared \texttt{prism::factor} with
\texttt{fmpz\_poly\_factor} in FLINT 3.6.0. Both used the same static build of FLINT with
GMP 6.3.0 and MPFR 4.2.2. We compiled the code with GCC 16.2.1 at
optimization level 3 with native instruction selection.
Each call used one thread on an AMD Ryzen 9 9950X3D. Distinct inputs
could run concurrently on the 16 physical cores.

For components that reach modular factorization, FLINT takes a
reduction with the fewest factors among the first three squarefree
reductions of full degree with nonzero constant term.
When recombination is needed, the
\href{https://github.com/flintlib/flint/blob/v3.6.0/src/fmpz_poly_factor/factor.c#L102-L107}{version 3.6.0 cutoff}
selects a pruned Zassenhaus search for at most eight local factors.
For larger counts FLINT uses a variant of van Hoeij's method that
adds coefficients of logarithmic derivatives one column at a time
\citep[Section~3]{HHN}.

We used 89 parameter settings for synthetic inputs.
They include dense and sparse inputs, products with prescribed factors,
polynomials with repeated factors, shifted Swinnerton-Dyer polynomials
and inputs constructed to split into distinct irreducible quadratics
modulo each of three small primes.
For each setting we generated 2,016 inputs. The degrees range
from 4 to 2,048. The within-setting medians of $H$ range from
1 to 16,384. We also used these settings and seeds during development.

On each input we made one call to FLINT and two to Prism in
sequence on the same physical core.
The two Prism calls shared a seed derived from the input seed.
One used the default configuration. The other used FLINT's
three-prime selection and disabled several early tests. It can
also change when Prism tries to recover small factors and which
projection it tries first. The timings compare complete configurations.
Each of the six orders occurred 21 times per
setting on each core. We used a separate warm-up input on each
core for each setting.
There was no preliminary screening, reference factorization or time
limit. We timed the initialization of the output and the complete
factorization. After all three calls we compared the signed contents,
primitive factors and multiplicities and checked the products.
All 538,272 calls passed these checks.

For each method and setting we report the median wall time and the
mean times of its slowest $5\%$ and $1\%$ of calls. The two means
use 101 and 21 observations, respectively. Each method ranks its
own calls. We divide each FLINT statistic by the corresponding
Prism statistic, then take the median of these ratios over settings.
Each setting receives equal weight.

\begin{table}[htbp]
  \centering\small
  \setlength{\tabcolsep}{6pt}
  \begin{tabular}{@{}llrrrr@{}}
    \toprule
    Inputs & Prism configuration & Settings & Median & Slowest $5\%$ & Slowest $1\%$ \\
    \midrule
    All & Default & 89 & 12.88 & 11.83 & 11.94 \\
    All & Three primes & 89 & 3.87 & 3.91 & 4.17 \\
    \midrule
    Restricted & Default & 71 & 11.45 & 9.49 & 9.87 \\
    Restricted & Three primes & 71 & 3.83 & 3.40 & 3.29 \\
    \bottomrule
  \end{tabular}
  \caption{Medians of the ratios of FLINT time to Prism time across
    settings, with 2,016 inputs per setting. Each method averages
    its own slowest 101 and 21 calls for the two tails.
    The restricted set omits
    radical sums, their products and prescribed modular factorizations.}
  \label{tab:prism-ratios}
\end{table}

In all 89 settings each of the three ratios exceeded one for
both configurations. For default Prism the median ratios were
$12.88$, $11.83$ and $11.94$, respectively. Across the 179,424
inputs the arithmetic mean times were $65.89$ ms for FLINT,
$2.71$ ms for default Prism and $12.23$ ms for three-prime Prism.
Long calls have a greater effect on these means than on the
medians of the ratios.

Table~\ref{tab:prism-ratios} also reports a restriction chosen
after inspecting the data. We excluded seven settings involving
radical sums or their products and eleven with prescribed
quadratic factors modulo three small primes.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/prism-times.pdf}
  \caption{Wall times of default Prism and FLINT, in milliseconds.
    Each panel has one point per setting, with some overlap.
    Circles mark the 71 settings
    in the restricted set, triangles mark prescribed modular
    factorizations and squares mark radical sums and their products.
    The solid, dashed and dotted lines give ratios of FLINT time to
    Prism time of $1$, $10$ and $100$, respectively.}
  \label{fig:prism-times}
\end{figure}

All 89 points in each panel of Figure~\ref{fig:prism-times} lie
above the equal-time line. The median time of default Prism was at
most half that of FLINT in 86 settings. For the mean of the slowest
$1\%$ of calls this held in 85 settings. Among the 71 settings in
the restricted set, the ratio reached ten in 39 settings for the
median and in 35 for the mean of the slowest $1\%$.

We drew 2,000 paired bootstrap samples within each setting.
Each draw sampled the 2,016 inputs with replacement, keeping the
three times for an input together and recomputing both tails.
For each ratio we took the empirical quantile at $0.05/3$.
This gives a Bonferroni adjustment for the three statistics within
a setting at a nominal one-sided level of $95\%$. All three lower
estimates exceeded one in 88 settings for default Prism and in
87 for three-prime Prism. On dense quartics the slowest $1\%$
ratio for default Prism was $1.38$ with a lower estimate of $0.69$.
We made no adjustment across settings or configurations.
The resampling does not model dependence between successive calls
on one core.

\begin{table}[htbp]
  \centering\small
  \setlength{\tabcolsep}{5.5pt}
  \begin{tabular}{@{}lrrrrrrrr@{}}
    \toprule
      & & & \multicolumn{2}{c}{Median} & \multicolumn{2}{c}{Slowest $5\%$}
          & \multicolumn{2}{c}{Slowest $1\%$} \\
    \cmidrule(lr){4-5}\cmidrule(lr){6-7}\cmidrule(l){8-9}
    Input & $d$ & $H$ & FLINT & Prism & FLINT & Prism & FLINT & Prism \\
    \midrule
    Dense & 44 & 4097 & 3.28 & \textbf{0.040} & 5.62 & \textbf{0.082} & 6.76 & \textbf{0.094} \\
    16-fold product & 48 & 16381 & 20.85 & \textbf{4.12} & 27.94 & \textbf{5.05} & 30.17 & \textbf{5.38} \\
    Modular condition & 96 & 36 & 14.24 & \textbf{0.533} & 20.68 & \textbf{0.953} & 26.38 & \textbf{1.54} \\
    Repeated factors & 96 & 5133 & 4.53 & \textbf{4.13} & 5.79 & \textbf{5.32} & 6.07 & \textbf{5.48} \\
    Two factors & 256 & 53 & 7.90 & \textbf{0.690} & 13.64 & \textbf{1.22} & 15.47 & \textbf{1.57} \\
    Quadratic factors & 256 & 1993 & 470.11 & \textbf{4.94} & 771.02 & \textbf{6.27} & 1098.74 & \textbf{7.49} \\
    Radical sum & 256 & 1130 & 798.66 & \textbf{0.754} & 979.01 & \textbf{0.946} & 1091.82 & \textbf{1.10} \\
    16-fold product & 1024 & 289 & 215.14 & \textbf{19.07} & 251.15 & \textbf{44.99} & 268.35 & \textbf{70.16} \\
    32-fold product & 1024 & 560 & 527.66 & \textbf{24.33} & 738.57 & \textbf{31.62} & 890.78 & \textbf{35.68} \\
    Dense & 2048 & 33 & 366.93 & \textbf{11.76} & 622.68 & \textbf{35.32} & 705.78 & \textbf{39.58} \\
    \bottomrule
  \end{tabular}
  \caption{Wall times of FLINT and default Prism in milliseconds
    for selected settings. Bold type marks the smaller time in each
    pair. The two tail columns for each method give the means of
    its slowest 101 and 21 calls. The column for $H$ gives the
    median coefficient length.
    Each product of quadratics has factors with
    negative discriminant. In the modular example the polynomial
    splits into 48 distinct irreducible quadratics modulo
    each of 11, 13 and 17.}
  \label{tab:prism-times}
\end{table}

The times in Table~\ref{tab:prism-times} include calls that terminate
before projection. In 14 settings default Prism recorded no
projection trials. On products of 128 quadratics neither configuration
recorded a trial. The counter includes trials with traces, power
sums or dense random weights. It omits the trace tests in the
preliminary search for small factors. Thus the counts alone do
not isolate the effect of a dense random projection.

On the 32-fold products of degree 1,024, all 4,032 calls to the
two Prism configurations recorded projection trials and no lattice
reductions. The median times were $24.33$ ms for default Prism
and $74.54$ ms for three-prime Prism.

On shifted Swinnerton-Dyer polynomials of degree 256, default
Prism tested for sums of square roots. It called FLINT to factor
an auxiliary polynomial of degree eight, checked independence of the
square classes and reconstructed the polynomial from its conjugates.
The median of $0.754$ ms includes the auxiliary factorization.
With the three-prime option each of the 2,016 calls recorded one
trial and two lattice reductions. The median was $29.21$ ms.

\subsection{Individual inputs}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/prism.pdf}
  \caption{Default Prism and FLINT on the 179,424 generated inputs.
    Panel (a) counts settings for which the ratio of FLINT time
    to Prism time is at least $s$ for the indicated statistic.
    The tail means use each method's slowest 101 and 21 calls
    per setting.
    In panel (b) each point represents an input on which Prism took
    longer. The abscissa gives the difference in microseconds and
    the ordinate gives the difference as a percentage of the FLINT
    time. Both axes in panel (b) are logarithmic. The dashed lines
    mark one millisecond and $100\%$.}
  \label{fig:prism}
\end{figure}

Figure~\ref{fig:prism}(a) shows the distribution of the three
ratios over the 89 settings. For example, the ratio reached ten
in 54 settings for the median and in 50 settings for each tail
mean. Figure~\ref{fig:prism}(b) gives the individual differences
when the default call to Prism took longer.

Default Prism took longer than FLINT on 220 of the 179,424
inputs, including 127 in the repeated-factor setting of
Table~\ref{tab:prism-times}. The median excess was $183.0$
microseconds. Five differences reached one millisecond.
The largest was $6.53$ ms on a product of degree 1,024, where
Prism took $98.27$ ms and FLINT took $91.74$ ms.
Only on $X^{96}-1026578531$ did Prism take at least twice as
long and at least one millisecond more. The times were $2.594$
ms for Prism and $1.192$ ms for FLINT.

The largest ratio of Prism time to FLINT time was $26.02$ on
a quartic. The wall times were $97.57$ and $3.75$ microseconds,
respectively. The thread CPU clock advanced by only $3.27$
microseconds during the Prism call. We retained this observation
in all wall-time statistics.

The supplementary archive gives the parameters, seeds, individual
timings, input generators and statistical procedures.
We checked products during the experiment and kept no factor lists.
The timings concern these inputs and implementations on one
machine. With one call per method and input, we cannot separate
variation due to random choices from fluctuations in execution
time. The sample tails give no worst-case bounds or ordering of
the libraries on other input distributions.
\FloatBarrier

\FloatBarrier
\subsection*{Code and data availability}
\addcontentsline{toc}{subsection}{Code and data availability}
The repository at \url{https://github.com/xuda-ye-math/Polynomial-Integer-Factor}
contains the modular proofs, Prism source code, the test polynomial
generators and a
\href{https://github.com/xuda-ye-math/Polynomial-Integer-Factor/blob/main/Codes/Benchmarks/REPRODUCING.md#english}{guide to reproducing the tables and figures}.
The \href{https://github.com/xuda-ye-math/Polynomial-Integer-Factor/blob/main/Codes/releases/Prism-data.zip}{supplementary data archive}
contains individual timings for both Prism configurations and FLINT.
For Figure~\ref{fig:prism}(b) the
\href{https://github.com/xuda-ye-math/Polynomial-Integer-Factor/blob/main/Report/data/losses.csv}{report data}
list the 220 inputs on which default Prism took longer than FLINT.

\subsection*{Declaration of AI use}
\addcontentsline{toc}{subsection}{Declaration of AI use}
We used GPT-6.3~Astra to develop the algorithms, draft and
review proofs, implement Prism, run and analyze experiments,
and write the manuscript. We take full responsibility for the paper.

\clearpage
\appendix
\section{Two comparisons with classical reduction}\label{sec:comparison}
\subsection{The cost of basis reduction}
We use the integer basis guaranteed by \citet[Theorem~24]{Storjohann}
and the three separate cost bounds in its proof. For a basis
$b_1,\ldots,b_m$ write $b_i^*$ for its unnormalized Gram--Schmidt
vectors. Size reduction bounds the absolute values of the
Gram--Schmidt coefficients below the diagonal by $1/2$.
Semi-reduction gives the inequalities in (3) of the report,
\begin{equation}\label{eq:semi-reduced}
  \|b_j^*\|_2^2\Le 2^{m+i-j}\|b_i^*\|_2^2
  \qquad(1\Le j<i\Le m).
\end{equation}
The length parameter in (13) of the report depends on the Gram
determinants of the initial segments of the input basis. Here
and in the degree test, $L$ bounds their binary logarithms.

\begin{proposition}\label{prop:reduction}
Let the input rows form a basis of a full rank lattice in $\mathbb Z^m$.
Suppose $L\Ge m$ and both the squared row norms and the Gram
determinants of the first $j$ rows, for all $1\Le j\Le m$, are at most
$2^L$. A deterministic algorithm computes a semi-reduced, size-reduced
basis with bit complexity
\begin{equation}\label{eq:reduction}
  \widetilde O\bigl(\Psi(m)(m^{9/4}L+m^{15/11}L^2)\bigr).
\end{equation}
For every $t>0$, all lattice vectors of norm at most
$t$ lie in the integer span of the output rows of norm at most
$2^{3m/2}t$.
\end{proposition}

\begin{proof}
Round $L$ up to an integer and take the bound in (13) of the
report to be $2^L$. We estimate its three steps separately.
Section~2 of the report charges integer multiplication, division,
gcd and Chinese remaindering by a common power of the operand length.
We use the quasilinear bounds of Section~\ref{sec:local} for these
operations.

For a matrix product modulo an $\ell$-bit integer, multiply integer
representatives and reduce the output. Entries of the integer product
have $O(\ell+\log m)$ bits. This gives the required cost also over
prime fields. Rectangular products use square blocks. The reductions
of determinant and inversion to matrix products over a field used in
the report preserve these bounds up to logarithms.
Use Proposition~\ref{prop:integer-product} for every product.
Since all sides are $O(m)$, \eqref{eq:matrix-growth} allows a
common factor $O(\Psi(m))$ in the sum of their costs.

The first step forms the Gram matrix and the triangular array for
fraction-free elimination. The entry in position $(i,j)$, $i\Le j$,
is the minor with rows $1,\ldots,i$ and columns $1,\ldots,i-1,j$
of the Gram matrix. By the Schur complement formula it equals the
preceding Gram determinant times the inner product of rows $i,j$
after orthogonal projection off the first $i-1$ rows. Taking the empty
determinant to be one, we get an entry bound of $2^{2L}$.
Theorems~8 and~9 of \citet{Storjohann} give a cost of
$\widetilde O(m^{9/4}\Psi(m)L)$ for this step. In the modular
computation of Theorem~9 we reconstruct only the triangular array.
Indeed, Theorem~8 applies to arbitrary matrices over each prime field,
and the required minors commute with reduction. The elimination
multiplier in that computation need only be formed modulo the primes.

Consider the singular case of Theorem~8 in a recursive
call of order $2h$. If the leading block of order $h$ is singular,
find the largest $k$ for which the first $h$ columns have rank below
$h$ on the first $h+k$ rows. Binary search includes both endpoints
$0$ and $h$. By Lemma~6 of the report, rows $h+1,\ldots,h+k$ of
the elimination multiplier vanish. If $k=h$ this finishes the lower
half. Otherwise the row transformation in the report makes the
leading block invertible. With the transformed blocks in the order
$\bigl(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\bigr)$, we use
the Schur complement $D-CA^{-1}B$ as in (8) of the report.

Write $\Delta_i$ for the current Gram determinant of the first $i$
rows, with $\Delta_0=1$. For the current rows $b_i$ and their
unnormalized Gram--Schmidt vectors $b_i^*$ the triangular array is
\begin{equation*}
  t_{ij}=\Delta_{i-1}\langle b_i^*,b_j\rangle,\qquad
  t_{ii}=\Delta_i.
\end{equation*}
We specify the rounding in Theorem~15 of the report.
For the whole basis take $M=2^L$. Keep the rows modulo $M$
and the entries to the right of each pivot modulo
$\Delta_{i-1}\Delta_i M$. Indeed, $\Delta_{i-1}b_i^*$ is an integer
combination of the first $i$ rows by Cramer's rule. Adding $M$ times
this vector to $b_j$ for $j>i$ changes only $t_{ij}$ in the array,
by $\Delta_{i-1}\Delta_i M$. Each centered array thus represents
an integer basis congruent to the stored rows modulo $M$.
For a block projected off the preceding rows, project the same
integer combination and retain the original prefix determinants.

Compute a unit upper triangular matrix $V$ from the last row upwards.
For $i<j$ use
\begin{equation*}
  a_{ij}=\biggl[t_{ij}+\sum_{i<k<j}t_{ik}V_{kj}\biggr]_{\Delta_{i-1}\Delta_i M},
  \qquad V_{ij}=-\biggl\lfloor\frac{a_{ij}}{\Delta_i}+\frac12\biggr\rfloor.
\end{equation*}
In the one-row case we thus divide by the pivot $\Delta_i$ after
centering. Applying $V^{\mathsf t}$ to the basis and centering the
array gives entries $a_{ij}+\Delta_i V_{ij}$ of absolute value at
most $\Delta_i/2$ for $i<j$. All entries of $V$ have $O(L)$ bits
when $\log M=O(L)$.
On an interval of $k$ rows, solve the lower half first, add its
contributions to the sums for the upper half and solve the upper
half. The update uses $O(m/k)$ products of order at most $k$,
followed by reduction in each row. Summing over the intervals gives
$\widetilde O(m^{9/4}\Psi(m)L)$ bit operations.

For bounded dimensions ordinary reduction by
\citet[Proposition~1.26]{LLL} suffices. For larger $m$ take
$b=\lceil m^{4/11}\rceil$ as the maximum difference of
the endpoints of a block and put
\begin{equation*}
  c=\biggl\lfloor\frac{m}{4+12(m-b-2)/((b+1)(b+2))}\biggr\rfloor.
\end{equation*}
Then $1\Le b\Le m-2$, $c\asymp b^2$ and $\tau=c/m$ satisfies
(31) of \citet{Storjohann}.

Scan the right endpoints $u=2,\ldots,m$, including the last row.
At $u$ test $1\Le j\Le\min(b,u-1)$ in order. Twice the sum in
(30) of the report has coefficients $-j$ at both endpoint
logarithms and $2$ at each interior logarithm. The constant term
is $-j(j+1)(j+2)/6$. Thus the test in (30) is the integer comparison
\begin{equation*}
  \prod_{i=u-j}^{u-1}\Delta_i^2
  >2^{2cj+j(j+1)(j+2)/6}(\Delta_{u-j-1}\Delta_u)^j.
\end{equation*}
At the first success reduce rows $u-j,\ldots,u$ and resume at
$\max(2,u-j)$. Earlier tests remain valid since the preceding
rows are unchanged. If all tests fail, advance one row. At the
end Lemma~21 of the report gives semi-reduction.

Each elementary swap decreases one prefix determinant and leaves
the others unchanged. Size reduction preserves them all. Since
$j^2\Le b^2=O(m)$ and $m\Le L$, the comparison costs
$\widetilde O(jL)$ bit operations by product trees. A visit to one
endpoint costs $\widetilde O(b^2L)$ in comparisons. The potential
$\sum_{i<m}\log\Delta_i$ starts at most $mL$ and decreases by more
than $cj$ at each successful test by Lemma~20 of the report.
The total distance moved backwards is therefore $O(mL/c)$.
Including unsuccessful visits, the scan costs
$\widetilde O((m+mL/c)b^2L)=\widetilde O(mL^2)$ bit operations.

In Theorem~18 of the report use the same rounding on the block of
$j+1$ rows, first modulo $M$ and then with the modulus for recording
the block transformation. By Lemma~19 of the report the latter
modulus can be taken to be $2(j+1)^2(3/2)^j2^L+1$. Its bit length
is $O(L)$. Apply the recovered integer transformation to the block
as it stood after the first size reduction.
Write $\mu_{ik}=t_{ki}/\Delta_k$ for $k<i$ in the block.
The swap test of Section~4 of the report first reduces the adjacent
coefficient and exchanges the two rows if
\begin{equation*}
  \|b_i^*+\mu_{i,i-1}b_{i-1}^*\|_2^2
  <\tfrac34\|b_{i-1}^*\|_2^2.
\end{equation*}
Each swap thus multiplies $\Delta_{i-1}$ by a factor below $3/4$.
At termination the reverse weak inequality holds for each adjacent
pair and $|\mu_{ik}|\Le 1/2$ throughout the block.
The bound on the modulus also follows by comparing the two
size-reduced projected bases before and after the block reduction.
Their orthogonal lengths lie in $[2^{-L/2},2^{L/2}]$ by the
determinant bounds. Each final row has norm at most
$\sqrt{j+1}\,2^{L/2}$. Its coefficients in the first orthogonal
basis are therefore at most $\sqrt{j+1}\,2^L$ in absolute value.
The inverse of the initial unit triangular coefficient matrix
has entries bounded by $(3/2)^j$ by substitution. Thus every entry
of the integer change $U$ has magnitude less than half the stated
modulus.

For the update (29) of the report let $B$ be the rows of the
first projected basis. On the block let $C$ have rows
$\Delta_{i-1} b_i^*$ and set $D=CC^{\mathsf T}$ and
$T=CB^{\mathsf T}$. Then $D$ has diagonal entries
$\Delta_{i-1}\Delta_i$ and $B=T^{\mathsf T}D^{-1}C$.
Use primes for the corresponding matrices after $B'=UB$. We get
\begin{equation*}
  C'=D'({T'}^{-1})^{\mathsf T}UT^{\mathsf T}D^{-1}C.
\end{equation*}
The block to the right of $T$ changes by this same left multiplier.
Dividing each row of $T'$ by its pivot gives a unit triangular
matrix with off-diagonal entries of magnitude at most $1/2$.
Its inverse satisfies the same $(3/2)^j$ bound. The integer entries
of the updated block therefore have $O(L)$ bits before reduction.
Each diagonal entry to be inverted is a prefix determinant or
a product of two consecutive ones. The product of all these entries
in the diagonal and triangular matrices has at most $3(j+1)L+1$
bits. A sieve and a remainder tree
therefore find primes avoiding this product in
$\widetilde O(jL)$ bit operations. We use $O(L)$ such primes
of $O(\log L)$ bits for the modular products, taking their
product larger than twice the entry bound for reconstruction.

Rounding the threshold down changes the charge per unit decrease of
the potential by at most a constant factor. Dividing the overhead
for a block of $j+1$ rows by $cj$ as in
\citet[Lemma~22, (32)--(34)]{Storjohann} gives a cost per unit decrease of
\begin{equation*}
  \widetilde O\bigl((b^{1/4}+1)(1+m/b^2)L\Psi(m)\bigr)
  =\widetilde O(bL\Psi(m)),
\end{equation*}
since $m\Le b^{11/4}$. The total decrease
is at most $mL$, so the block overhead is
$\widetilde O(mbL^2\Psi(m))$ in all.
The elementary reductions also cost at most
$\widetilde O(mbL^2\Psi(m))$ in total by Theorem~18 and the count
in Lemma~22 of the report. We have retained both factors of $L$,
one from the potential and one from the work per unit decrease,
as in step~2 of the proof of Theorem~24.
After the final size reduction each squared row norm is at most
$m2^L$, since the squared orthogonal lengths are ratios of consecutive
prefix determinants. For $m\Ge 5$ we have $M>2\sqrt{m2^L}$, so centering
recovers the basis by Lemma~13 of the report. The three costs
sum to \eqref{eq:reduction} since $mb=O(m^{15/11})$.

For a nonzero lattice vector $v$ of norm at most $t$, let $i$ be the
last index with nonzero coefficient in the output basis. Its projection
orthogonal to the first $i-1$ rows is a nonzero integer multiple
of $b_i^*$. Hence $\|b_i^*\|_2\Le t$. For every $j\Le i$,
size reduction and \eqref{eq:semi-reduced} give
\let\ProofEndMark\relax
\begin{equation*}
  \tag*{$\square$}
  \|b_j\|_2^2\Le\sum_{k=1}^j\|b_k^*\|_2^2
  \Le m\,2^{2m}t^2\Le 2^{3m}t^2.
\end{equation*}
\end{proof}

\subsection{A deterministic degree test}
We combine the polynomial lattice of \citet[(2.6) and
Proposition~2.13]{LLL} with the reduction cost in
Proposition~\ref{prop:reduction}. Ordering the basis by degree
controls all its initial Gram determinants.

\begin{proposition}\label{prop:deterministic}
A deterministic algorithm factors $F$ with bit complexity
\begin{equation*}
  \widetilde O\bigl(d^{37/11}\Psi(d)(d+H)^2\bigr).
\end{equation*}
\end{proposition}

\begin{proof}
Use the entire table of Lemma~\ref{lem:primes} in place of the
sample in Proposition~\ref{prop:prepare}. More than seven eighths
of the primes avoid \eqref{eq:exceptional}. Hence the minimum gcd
degree is $\deg G$ and the product of the primes attaining it
exceeds $2^{12(d+H)}$. The same reconstruction and division tests
give $G,f$ and a good prime $p$. The table has total bit length
$\widetilde O(d(d+H))$. Simultaneous reductions, modular gcds and
reconstruction cost $\widetilde O(d^2(d+H))$ bit operations.

For the modular factorization we use the deterministic algorithm of
\citet{Berlekamp}. Compute a basis of the
Frobenius fixed space in $\mathbb F_p[X]/(f)$. Successive powers
of $X^p$ modulo $f$ give the columns of the Frobenius matrix.
Computing the matrix and solving the linear system cost
$\widetilde O(d^3)$ bit operations. For each basis element $u$, split
each current piece $a$ into the nonconstant monic gcds of $a$ with
$u-\lambda$ as $\lambda$ runs over $\mathbb F_p$. These gcds
partition the irreducible factors of $a$ according to the value
of $u$ on each component. For each pair of distinct components,
some basis element separates them since the fixed space contains
all tuples of scalars.
There are at most $d^2p$ gcds of degree at most $d$. Since
$p=\widetilde O(d(d+H))$, the entire preparation, including the
multiplicities, costs $\widetilde O(d^4(d+H))$ bit operations.

Choose an index $i$ whose block has yet to be found. Let $g$ be
the corresponding irreducible factor and $k=\deg g$. Take the least
power $P$ of $p$ with
\begin{equation}\label{eq:degree-precision}
  P^{m_i}>2^{16d(d+H)}.
\end{equation}
Represent $F_i(P)$ by the monic integer polynomial $h$ with lower
coefficients in $[0,P)$. To test a degree $m$ between $m_i$ and $n$,
use the coefficient rows in increasing degree order of
\begin{equation*}
  P,PX,\ldots,PX^{m_i-1},\qquad h,Xh,\ldots,X^{m-m_i}h.
\end{equation*}
By monic division their integer span consists of all integer
polynomials of degree at most $m$ divisible by $h$ modulo $P$.

The first $j$ rows vanish beyond column $j$ and are triangular in
the first $j$ columns. Their Gram determinant is $P^{2\min(j,m_i)}$.
The squared row norms are at most $(m+1)P^2$. By minimality,
\begin{equation*}
  m_i\log P\Le 16d(d+H)+m_i\log p=O(d(d+H)).
\end{equation*}
Thus we may take $L=O(d(d+H))$ in \eqref{eq:reduction}.

Let $b_1$ be the first row of the basis computed in the proof of
Proposition~\ref{prop:reduction}. We claim that
\begin{equation*}
  k\Le m\quad\Longleftrightarrow\quad \|b_1\|_2\Le 2^{8(d+H)}.
\end{equation*}
If $k\Le m$, then $g$ belongs to the lattice by \eqref{eq:block}.
The projection argument of Proposition~\ref{prop:reduction}
gives $\|b_1\|_2\Le 2^{3(m+1)/2}\|g\|_2$. This suffices by \eqref{eq:one-norm},
since $\|g\|_2\Le 2^{2d+H}$.
Conversely, suppose the norm test succeeds. By Lemma~\ref{lem:resultant},
$P^{m_i}$ divides $\operatorname{Res}(g,b_1)$. Hadamard's inequality
and \eqref{eq:degree-precision} give
\begin{equation*}
  |\operatorname{Res}(g,b_1)|
  \Le\|g\|_2^m\|b_1\|_2^k
  \Le 2^{d(2d+H+8(d+H))}<P^{m_i}.
\end{equation*}
Thus $g$ divides the nonzero polynomial $b_1$.
At the least successful degree, $\operatorname{pp}(b_1)=g$.

Start at $m_i$ and double $m$, stopping at $n$ if necessary.
After the first success use binary search for the least successful
degree, with $m_i-1$ as an initial lower endpoint. All
$O(\log(2d))$ tests have dimension at most $2k+1$.
Remove the indices of the local factors dividing $g$ modulo $p$,
record its multiplicity and repeat until no index remains.

Use Lemma~\ref{lem:lift} once at the least power $p^e$ exceeding
$2^{16d(d+H)}$. Truncate the lifts to $P=p^{1+\lfloor(e-1)/m_i\rfloor}$
for \eqref{eq:degree-precision}. Taking the largest input row norm
for $t$ in Proposition~\ref{prop:reduction} bounds all output entries
by $O(d(d+H))$ bits, even on a failed test. Since the degrees $k$
sum to $n$, their squares sum to at most $n^2$. Computing the lifts,
writing the bases, testing norms, taking primitive parts and identifying
the blocks thus cost $\widetilde O(d^3(d+H))$ bit operations in all.
By \eqref{eq:reduction} the reductions
over the distinct $g$ cost at most
\begin{equation*}
  \widetilde O\biggl(\Psi(d)\sum_g
   \bigl(k^{9/4}d(d+H)+k^{15/11}d^2(d+H)^2\bigr)\biggr),
   \qquad k=\deg g.
\end{equation*}
Both powers of $k$ exceed one. Their sums are bounded by the
corresponding powers of $d$. The second term gives
$d^{37/11}\Psi(d)(d+H)^2$. This absorbs both the first term and
the preparation cost since $13/4\Le4$, $37/11>3$ and $d+H\Ge d$.
\end{proof}

For $H=O(d)$ this gives $\widetilde O(d^{59/11}\Psi(d))$.

\subsection{Classical LLL on the digit basis}
The height term of Theorem~\ref{thm:double} also holds with the
original reduction of \citet{LLL}. The input for this comparison
is the same basis \eqref{eq:basis} used by both projections.

\begin{proposition}\label{prop:classical}
With classical LLL in place of the recursive row reduction,
Algorithm~\ref{alg:double} is Las Vegas with expected bit complexity
\begin{equation*}
  \widetilde O\bigl(d^7+d\,2^{5\sqrt{\log d}}H\bigr).
\end{equation*}
\end{proposition}

\begin{proof}
Assume $r\Ge2$. Apply classical LLL with parameter $3/4$ to
\eqref{eq:basis}, of order $m\Le3r$. For the reduced rows $b_i$
the squared orthogonal lengths satisfy
$\|b_{i-1}^*\|_2^2\Le2\|b_i^*\|_2^2$.
If a nonzero lattice vector of norm at most $3r^2$ has last nonzero
coefficient at $j$, then $\|b_j^*\|_2\Le3r^2$ by projection.
Size reduction gives, for $i\Le j$,
\begin{equation*}
  \|b_i\|_2\Le\sqrt{m\,2^m}\,3r^2\Le R.
\end{equation*}
Thus the retained rows still contain all the required vectors in
their integer span. Lemma~\ref{lem:digits} and the proof of
Proposition~\ref{prop:rows} give the same row count and distance
bounds. The binary intersections and all probability estimates
remain valid.

By \eqref{eq:round-input} the squared input row norms are bounded
by $B_0=m B^2 2^{26L}$ with $L=\Lambda r$, so $\log B_0=O(\Lambda r)$.
By \citet[Proposition~1.26]{LLL}, reduction uses $O(m^4\log B_0)$
arithmetic operations on $O(m\log B_0)$-bit integers.
This costs $\widetilde O(r^7)$ bit operations, including the norm
tests. In \eqref{eq:extract-cost} replace $r\mathcal M(r)$ by
$r^7$. Use $r\Le d$ as in Corollary~\ref{cor:degree-height}.
\end{proof}

\Needspace{14\baselineskip}
\section{An explicit bound for matrix multiplication}\label{sec:matrix}
The block identity in \citet[Section~4.3]{Pass} depends on the
chosen exponent above $9/4$. \citet[Theorem~1.2]{Shpilka}
gives an explicit algorithm of exponent below $9/4+\epsilon$
with base matrix size at most $2^{(1/\epsilon)^{O(1)}}$.
For a related construction counting preprocessing steps and field
operations in characteristic zero, see \citet[Section~5]{GBN}.
We give one algorithm for all sizes and count bit operations on
integers, including the construction of the linear maps. We retain
$\Psi$ from \eqref{eq:overhead}. The other parameters of this
appendix are local.

\begin{proposition}\label{prop:integer-product}
One deterministic algorithm multiplies two $m$ by $m$ matrices of
$\ell$-bit integers, for all $m,\ell\Ge 1$, with bit complexity
\begin{equation*}
  \widetilde O\bigl(m^{9/4}\Psi(m)\ell\bigr).
\end{equation*}
\end{proposition}

\subsection{Polynomial packings}
We use the products of \citet[Section~2]{Pass}. A shape
$P=(I,J,K)$ specifies three finite sets of exponent vectors.
The product $P[x,y,z]$ multiplies two Laurent polynomials supported
on $I,J$ with matrix coefficients of sizes $x$ by $y$ and $y$ by $z$.
It returns the coefficients indexed by $K$. We omit the dimensions
for scalar coefficients. In a tensor product the variables are
disjoint, the index sets are Cartesian products and the corresponding
matrix dimensions multiply.

Number the two inputs and the output in that order. Exponents
$i,j,k$ contribute when $i+j-k=0$. Thus a permutation of the three
roles permutes $(I,J,-K)$ and then negates the new third set.
The dimensions $x,y,z$ index the pairs of roles $(1,3),(1,2),(2,3)$,
respectively, and follow these pairs. Write $P^{(ij)}$ for the
exchange of roles $i,j$. Let $\mathcal F_{a,L}$ be the univariate
full product with exponent intervals starting at zero of lengths
$a,L,a+L-1$. Its middle product is
$\mathcal M_{a,L}=\mathcal F_{a,L}^{(23)}$. It has the same left
support. After shifting the right input to start at zero it returns
the coefficients of degrees $a-1,\ldots,a+L-2$.

A packing computes a list of target products using a list of source
products. Two linear maps encode the left and right inputs separately
and a third decodes the source outputs. The maps have entries in
$\mathbb Q[\zeta,\zeta^{-1}]$. For arbitrary input coefficients
every decoded entry must be a polynomial in $\zeta$ with constant
term the requested output. In a packing with a common left input
all products on both sides use this input unchanged.

The rules of \citet[Lemmas~2.7--2.9]{Pass} follow by considering
the coefficient of each pair of input entries in each output.
Tensoring two independent packings or two packings with a common
left input multiplies these polynomials. In the latter case the
left input of the tensor product is again shared.
For independent products,
exchanging roles permutes the three indices of the bilinear tensor,
transposing a linear map whenever an input and the output exchange
roles. With a common left input we may still exchange roles $2,3$
by fixing that input and transposing the remaining linear map.
We can discard a target by setting its private inputs to zero.

Suppose the absolute Laurent exponents in the three maps of a packing
are at most $A$. To supply its sources by a second packing with bound
$B$, substitute $\zeta^{3A+1}$ for the parameter of the second.
Each error is bilinear in the encoded inputs. The two encoders and
the decoder of the first packing together lose at most $3A$ powers,
so the error has zero constant term and no pole. Each composite map
uses just one map from each packing, giving the new bound
\begin{equation}\label{eq:packing-degree}
  A+(3A+1)B.
\end{equation}

\subsection{Grouping and interpolation}
Fix an integer $c\Ge 2$ and put
\begin{equation}\label{eq:positions}
  b=\lceil\log c\rceil,\qquad s=c^2 b,\qquad
  t=\biggl\lfloor\frac{s+1}{c+2}\biggr\rfloor.
\end{equation}
We group products having their middle products in the same positions.
The groups will be indexed by a grid of side $w$. Set
\begin{equation}\label{eq:group-sizes}
  w=\biggl\lfloor\binom{s}{t}^{2/b}\biggr\rfloor,\qquad
  g=w^b,\qquad W=g(c+1)^{2(s-t)},\qquad u=c^{2s}.
\end{equation}
For positive integers $a,L$ use the shape
\begin{equation}\label{eq:paired}
  T_{a,L}=(\mathcal F_{a,L}\otimes\mathcal M_{a,L})^{\otimes s}.
\end{equation}

\begin{lemma}\label{lem:grouping}
Let $L'>L$ satisfy $c(L'-L)\Ge a+2L-1$.
With a common left input one can pack $g$ products of shape
$T_{a,L}[1,1,W/g]$, each up to an individual permutation of its
variables, into one $T_{a,L'}[1,1,u]$. The absolute Laurent
exponents are at most $2s$ and
\begin{equation}\label{eq:group-bound}
  \frac{(c+2)^{2s}}{2^b(s+1)^2}\Le W\Le(c+2)^{2s}.
\end{equation}
\end{lemma}

\begin{proof}
By \citet[Theorem~3.1]{Pass} one can pack $c+1$ full products and
one middle product of lengths $a,L$ into $c$ full products of
lengths $a,L'$ with the same left input. We recall the maps to
bound their coefficients. Put $\delta=L'-L$ and $n=a+L-1$.
Write $A$ for the left input, $B_0,\ldots,B_c$ for the full right
inputs and $C$ for the shifted middle input of length $n$.
Split $C=\sum_{j=0}^{c-1}X^{j\delta}C_j$ into blocks of length
$\delta$, padding with zeros. The source products are
\begin{equation*}
  U_j=A(B_j-X^\delta B_{j+1}+\zeta X^L C_j),
  \qquad 0\Le j<c.
\end{equation*}
Their shifted sum is
\begin{equation*}
  \sum_{j=0}^{c-1}X^{j\delta}U_j
  =AB_0+\zeta X^L AC-X^{c\delta}AB_c.
\end{equation*}
Since $c\delta\Ge n+L$, the $L$ coefficients starting at degree $n$
give the middle product after division by $\zeta$. The first $n$
coefficients give $AB_0$ modulo $\zeta$. From the current length-$n$
answer for $AB_j$ subtract $U_j$ and take the $n$ coefficients
starting at degree $\delta$ to obtain $AB_{j+1}$ modulo $\zeta$.
Each map thus has absolute Laurent exponents at most one.

Tensor $s$ copies of this packing with $s$ copies of its transpose
in roles $2,3$. After a common reordering, the $u$ scalar sources
have shape $T_{a,L'}$ and concatenate as columns. Keep target words
with exactly $t$ middle products in the first half and $t$ full
products in the second. Each word has $s$ factors of either kind,
so its shape agrees with \eqref{eq:paired} up to a permutation.
There are $\binom{s}{t}^2$ choices of the two position sets.
For each choice the $(c+1)^{2(s-t)}$ words have identical supports.
Their right inputs and outputs concatenate as columns. Take the
first $g$ choices in lexicographic order. We keep the original
variable order within each group while the left input is shared.

Consecutive ratios show that $t$ maximizes
$\binom{s}{j}(c+1)^{s-j}$. The maximum lies between $(c+2)^s/(s+1)$
and $(c+2)^s$ by the binomial theorem. Squaring and using
$2^{-b}\binom{s}{t}^2\Le g\Le\binom{s}{t}^2$ proves~\eqref{eq:group-bound}.
\end{proof}

We now interpolate in $b$ variables to separate the left inputs.
The degree in each variable depends only on the grid side $w$.

\begin{lemma}\label{lem:grid-packing}
Under the hypotheses of Lemma~\ref{lem:grouping} one can pack $g$
independent $T_{a,L}[1,1,W]$ products into at most $2^b g$ products
$T_{a,L'}[1,1,u]$. With $N=b(w-1)$, the absolute Laurent exponents
in each map are at most $2s(N+1)+2N$.
\end{lemma}

\begin{proof}
We adapt the shared-input interpolation of \citet[Proposition~2.1]{Lu}
and \citet[Lemma~3.4]{Pass} to the product grid $\{0,\ldots,w-1\}^b$.
Index the groups by grid points $i$.
Let $P_i$ denote the product of width $W/g$ in the original variable
order of group $i$. Give the corresponding target of width $W$ its
own left input $A_i$ and split its right input into blocks $B_{ij}$
of width $W/g$, indexed by grid points $j$.
For the univariate Lagrange basis $\lambda_0,\ldots,\lambda_{w-1}$ on
$0,\ldots,w-1$ form the interpolants in $Y=(Y_1,\ldots,Y_b)$
\begin{equation}\label{eq:moving-grid}
  A(Y)=\sum_i A_i\prod_{\nu=1}^b\lambda_{i_\nu}(Y_\nu),\qquad
  B_i(Y)=\sum_j B_{ij}\prod_{\nu=1}^b
    \lambda_{j_\nu}\biggl(\frac{Y_\nu-i_\nu}{\zeta}\biggr).
\end{equation}
All left supports coincide, and the right supports are preserved
separately for each $i$. We have $A(i)=A_i$ and
$B_i(i+\zeta j)=B_{ij}$. The lowest possible power of $\zeta$
in $B_i$ is $-N$.

At each point of $\{0,\ldots,2w-2\}^b$ apply
Lemma~\ref{lem:grouping} with parameter $\zeta^{N+1}$.
Each error is linear in the right inputs, so after
substitution it is divisible by $\zeta$ in $\mathbb Q[\zeta]$.
Interpolate in $Y$. Each desired product has degree
at most $2w-2$ in each variable. Hence the interpolant for group $i$
is
\begin{equation*}
  P_i\bigl(A(Y),B_i(Y)\bigr)+\zeta R_i(Y,\zeta),
\end{equation*}
with $R_i$ polynomial. The first term may have a pole before
evaluation. At $Y=i+\zeta j$ it becomes
$P_i(A(i+\zeta j),B_{ij})$, a polynomial with constant term
$P_i(A_i,B_{ij})$. Concatenate the blocks. The left inputs are
now independent, so each variable order can be restored separately.

There are $(2w-1)^b\Le 2^b g$ points. The parameter substitution
gives a bound $2s(N+1)$ on the absolute exponents. The right
encoder in \eqref{eq:moving-grid} adds at most $N$ and the final
evaluation adds at most $2N$ to the decoder bound.
\end{proof}

\subsection{A finite matrix product}
To enlarge all three matrix dimensions, use the shape of
\citet[Lemma~4.1]{Pass},
\begin{equation}\label{eq:all-roles}
  Q_{a,L}=T_{a,L}\otimes T_{a,L}^{(12)}\otimes T_{a,L}^{(13)}.
\end{equation}
By \eqref{eq:paired}, each of the six permutations of
$\mathcal F_{a,L}$ occurs $s$ times. Exchanging $a,L$ exchanges
the two input roles of the full product. Thus $Q_{a,L}$ and
$Q_{L,a}$ agree up to reordering the variables.

Define the successive lengths and the change of matrix size by
\begin{equation}\label{eq:lengths}
  L_0=1,\qquad
  L_{j+1}=L_j+\biggl\lceil\frac{3L_j-1}{c-1}\biggr\rceil,\qquad
  \gamma=\lfloor W/u\rfloor^2.
\end{equation}
Assume $\gamma>1$. We use $s$ rounds and put
\begin{equation}\label{eq:finite-size}
  v=W^2\gamma^s,\qquad
  E=\max\bigl\{v^2,2^{6bs}g^3W^6(2L_s-1)^{6s}\bigr\}.
\end{equation}

\begin{lemma}\label{lem:finite-product}
A matrix product of side $v$ can be packed into $E$ scalar products.
The decoded polynomial has degree less than $D$, where
\begin{equation}\label{eq:finite-degree}
  R=12s\bigl(b(w-1)+1\bigr),\qquad D=(3R+1)^{2s}.
\end{equation}
\end{lemma}

\begin{proof}
Take $L=L_j$ and $L'=L_{j+1}$. By \eqref{eq:lengths},
$c(L'-L)\Ge a+2L-1$ for both $a=L$ and $a=L'$.
Tensor the packing of Lemma~\ref{lem:grid-packing} with its two
exchanges in \eqref{eq:all-roles} and with ordinary matrix
multiplication of side $y$. The three copies put the column
dimension in each of the three positions once. With zero padding,
one batch of $g^3$ products of shape $Q_{a,L}$ at side $Wy$ uses
$2^{3b}$ batches of $g^3$ products of shape $Q_{a,L'}$ at side $uy$.
The bound on the absolute Laurent exponents is
$3(2s(N+1)+2N)\Le R$ with $N=b(w-1)$.

Following \citet[Lemma~4.2]{Pass}, apply this step twice per round.
For $0\Le j<s$ put $x=\gamma^{s-j-1}$. Start with $a=L$
and $y=W\gamma x$. The resulting products have shape $Q_{L,L'}$
and side $uW\gamma x$. Reorder their variables to obtain $Q_{L',L}$.
In each new batch take $a=L'$ and $y=u\gamma x$. The sources
now have shape $Q_{L',L'}$ and side $u^2\gamma x\Le W^2x$.
Pad them to side $W^2x$. Thus the side decreases from $W^2\gamma x$
to $W^2x$ and the number of batches increases by $2^{6b}$.

The initial shape $Q_{1,1}$ gives ordinary matrix multiplication.
Keep one target and set all other inputs to zero. After $s$ rounds
there are $2^{6bs}g^3$ products of side $W^2$. Each uses $W^6$
scalar polynomial products, one per triple of matrix indices.
A full product of lengths $L_s,L_s$ uses $2L_s-1$ scalar
multiplications by interpolation at $1,\ldots,2L_s-1$.
Permuting roles preserves this count. Tensoring over the $6s$
variables gives \eqref{eq:finite-size}, with unused scalar products
added if necessary.

Start with exponent bound $A=0$. By \eqref{eq:packing-degree},
each of the $2s$ steps replaces $A$ by $A+(3A+1)R$. Thus $3A+1$ is
multiplied by $3R+1$ at each step. The final interpolation uses
rational constants. The two encoders and the decoder give total
degree at most $3A=D-1$ after cancellation of negative powers.
\end{proof}

\begin{lemma}\label{lem:finite-growth}
For all sufficiently large $c$ we have $\gamma>1$ and
\begin{equation}\label{eq:finite-growth}
  \log v\sim\frac{8}{\ln 2}c^3b^2,\qquad D\Le v,\qquad
  \log E\Le\biggl(\frac94+\frac{9}{2c}\biggr)\log v.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:positions} and \eqref{eq:group-bound},
$\log W=(2+o(1))c^2 b^2$ and $W/u$ tends to infinity.
Rounding $W/u$ down loses at most one bit once this ratio exceeds
one. Hence
\begin{equation}\label{eq:round-loss}
  \log\gamma=4s\log(1+2/c)-e,\qquad
  0\Le e\Le 2b+4\log(s+1)+2=(10+o(1))b.
\end{equation}
Substitution in $\log v=2\log W+s\log\gamma$ gives the stated
equivalent. By \eqref{eq:group-sizes},
\begin{equation*}
  \log g\Le 2t\log s=O(cb^2),\qquad
  \log w\Le 2t(\log s)/b\Le(4+o(1))cb.
\end{equation*}
It follows from \eqref{eq:finite-degree} that
$\log D\Le(8+o(1))c^3b^2<\log v$ for large $c$.

For the second term in the maximum in \eqref{eq:finite-size},
write $\rho=1+3/(c-1)$. Summing the recurrence
$L_{j+1}\Le\rho L_j+1$ gives $L_s\Le c\rho^s$.
By \eqref{eq:round-loss}, the logarithm of this term minus
$\tfrac94\log v$ is at most
\begin{equation*}
  6bs+3\log g+\tfrac32\log W+6s\log(2c)+\tfrac94se
  +s^2\bigl(6\log\rho-9\log(1+2/c)\bigr).
\end{equation*}
Since $\rho=(1+2/c)/(1-1/c)$, the expression in parentheses is
$9/(c^2\ln 2)+O(c^{-3})$. Dividing the bound by $c^2b^2$ gives
an upper limit of at most
\begin{equation*}
  6+3+6+\frac{45}{2}+\frac9{\ln 2}
  =\frac{75}{2}+\frac9{\ln 2}<\frac92\cdot\frac8{\ln 2}.
\end{equation*}
The last expression is the limit of $9\log v/(2c^3b^2)$.
For the strict inequality, bound the tail after the first term
by a geometric series to obtain
\begin{equation*}
  \frac23<\ln 2=2\sum_{j\Ge 0}\frac{3^{-2j-1}}{2j+1}<\frac{25}{36}.
\end{equation*}
This proves the last assertion, since the alternative
$v^2$ satisfies it as well.
\end{proof}

\subsection{One interpolation for a tensor power}
We use the interpolation of \citet{Bini} in the form given by
\citet[Lemma~2.4 and Appendix~A.3]{Pass}. A single parameter for all
copies of the product in Lemma~\ref{lem:finite-product} lets us
recover the constant term after taking the tensor power.

\begin{lemma}\label{lem:tensor-cost}
For all sufficiently large $c$ and every integer $1\Le h\Le v$,
multiplication of two matrices of side $v^h$ with $\ell$-bit
integer entries has bit complexity
\begin{equation*}
  v^{O(1)}+\widetilde O\bigl(E^h v^{24}\ell\bigr).
\end{equation*}
The first term covers generation of the maps and is independent of $\ell$.
\end{lemma}

\begin{proof}
The $h$-fold tensor power gives matrix multiplication at side $v^h$
after reordering the indices. The decoded entries have degree at
most $h(D-1)$ since the bilinear coefficients multiply. Put
\begin{equation}\label{eq:interpolation-count}
  M=h(D-1)+1\Le v^2.
\end{equation}
For a polynomial $U$ of degree below $M$, Lagrange interpolation
gives
\begin{equation*}
  U(0)=\sum_{j=1}^M(-1)^{j-1}\binom Mj U(j).
\end{equation*}
The binomial weights take $v^{O(1)}$ bit operations to generate
by \eqref{eq:interpolation-count}. At each nonzero point we need
only generate the three maps for side $v$. We apply their tensor
powers to the data.

To count the work of generation, use
\begin{equation*}
  \max\bigl\{(c+2)^{2s},2^{6bs},(2L_s-1)^{6s}\bigr\}=v^{O(1)},
\end{equation*}
which follows from \eqref{eq:group-bound}, \eqref{eq:finite-size} and
\eqref{eq:finite-growth}. These quantities bound the numbers of
words and batches and the size of each coefficient support up to
fixed powers. The intermediate matrix sides are polynomial in $v$
as well, since $u\Le W$ and $W^2\gamma^s=v$.
Enumerate the words, group their positions, and form the shifts
and signed sums in Lemma~\ref{lem:grouping}. Generate the
interpolation maps by multiplying the linear factors of each
Lagrange polynomial. Ordinary matrix operations, tensor products
and permutations then construct the maps in $v^{O(1)}$ rational
operations.

We bound the lengths of these rationals. Fix a point $\zeta=j$.
In the successive compositions the parameter is replaced by
$j^a$ with $a\Le D$, by \eqref{eq:packing-degree} and
\eqref{eq:finite-degree}. The extra substitution in
Lemma~\ref{lem:grid-packing} gives exponents at most
$D(b(w-1)+1)\Le v^2$ for large $c$.
In \eqref{eq:moving-grid} and the subsequent evaluation, individual
Lagrange factors have the form
\begin{equation*}
  \frac{x-i-j^a y}{j^a(y'-y)}
  \qquad\text{or}\qquad
  \frac{i+j^a y-x}{x'-x},
\end{equation*}
where $i,y,y'$ are grid coordinates, $x,x'$ are coordinates on
the larger grid and the denominators are nonzero. Ordinary
interpolation uses node differences of magnitude at most
$2w+2L_s$. Thus each elementary factor, including signs and
parameter powers, has magnitude at most $2^{v^3}$ and denominator
dividing
\begin{equation}\label{eq:denominator}
  \delta_j=j^{v^2}(2w+2L_s)!.
\end{equation}

Consider a product term in the expansion of a map entry.
Each of the $2s$ steps uses three tensor copies. In each copy the
$2s$ full or middle products require $O(sc)$ successive shifts
and additions along a term, and interpolation uses $O(bw)$ factors.
The last interpolation over the $6s$ variables uses $O(sL_s)$
factors, counting powers of nodes as repeated products. Thus the
number of factors and sums along a term is at most
\begin{equation*}
  O\bigl(s(sc+bw+1)+sL_s\bigr)=v^{o(1)}\Le v^2,
\end{equation*}
by the estimates for $w,L_s$ in Lemma~\ref{lem:finite-growth}.
Each sum has $v^{O(1)}$ choices, so at most $v^{O(v^2)}$ terms
occur. These bounds apply to intermediate entries too. We use
the expansion only for the estimates and reduce fractions at
each operation.

Let $\Delta$ be the least common multiple of the reduced
denominators of the three maps at all $M$ points. By
\eqref{eq:denominator},
\begin{equation*}
  \Delta\mid\prod_{j=1}^M\delta_j^{v^2},\qquad
  \log\Delta=O(v^6\log v),
\end{equation*}
since $\log\delta_j=O(v^2\log v)$. Each product term has magnitude
at most $2^{v^5}$. The bound on the number of terms now gives
at most $v^8$ bits per entry after multiplying each map by $\Delta$,
for sufficiently large $c$. The intermediate reduced fractions
likewise have polynomial bit length. This proves the construction
bound, including common denominator computation.

At each point apply the integer maps one tensor coordinate at a
time. Since $v^2\Le E\Le v^3$, the intermediate arrays have length
at most $E^h$. Each linear step sums at most $v^3$ products per
entry. After the two encodings, pointwise multiplication
and decoding, the common scale is $\Delta^{3h}$. Divide by it
exactly after summing over the interpolation points with the
indicated binomial weights.

Each linear step adds at most $v^8+O(\log v)$ bits and pointwise
multiplication at most doubles the length. There are $h$ steps
per map and the weights have $O(M)$ bits. All integers therefore
have $O(\ell+v^{10})$ bits. Sorting by indices uses keys of
$O(h\log v)$ bits. By \eqref{eq:interpolation-count} and the
arithmetic of Section~\ref{sec:local}, the total cost after
generation is
\let\ProofEndMark\relax
\begin{equation*}
  \tag*{$\square$}
  \widetilde O\bigl(Mh v^3 E^h(\ell+v^{10})\bigr)
  \subseteq\widetilde O\bigl(E^h v^{24}\ell\bigr).
\end{equation*}
\end{proof}

\subsection{Choice of the block size}
\begin{proof}[Proof of Proposition~\ref{prop:integer-product}]
For the given side $m$ choose
\begin{equation}\label{eq:block-choice}
  X=\lceil\log(m+2)\rceil,\qquad Y=\lceil\log(X+2)\rceil,\qquad
  c=\max\biggl\{2,\biggl\lfloor\frac12(X/Y^2)^{1/4}\biggr\rfloor\biggr\}.
\end{equation}
Compute \eqref{eq:positions}, \eqref{eq:group-sizes} and
\eqref{eq:lengths}. If $\gamma\Le 1$, multiply the matrices
directly. Otherwise compute $v,E,D$ and choose the least positive
$h$ with $v^h\Ge m$. Use direct multiplication also if $h>v$,
$D>v$ or $E>v^3$. In every other case pad to side $v^h$ and use
the maps in Lemma~\ref{lem:tensor-cost}. The packing identities
hold for every $c\Ge 2$ with $\gamma>1$. Only the cost estimates
require large $c$.

All parameter choices use integer comparisons. For
\eqref{eq:block-choice} find the largest integer $j\Ge 0$ with
$16j^4Y^2\Le X$ and take $c=\max(2,j)$. Computing $\binom{s}{t}$
and finding the largest $w$ with $w^b\Le\binom{s}{t}^2$ take
polynomial time in $X$. Indeed $s$ is polynomial in $X$,
$\log L_s=O(s+\log c)$ and the bit lengths in \eqref{eq:finite-size}
and \eqref{eq:finite-degree} are polynomial in $X$. Repeated
squaring and binary search give the same cost for choosing $h$.

Put $Z=X^{3/4}\sqrt Y$. As $m$ tends to infinity, $b\sim Y/4$
and $c\sim X/(2Z)$. Lemma~\ref{lem:finite-growth} gives
\begin{equation*}
  \log v\sim\frac{8}{\ln 2}c^3b^2\sim\frac{Z}{16\ln 2}.
\end{equation*}
Hence $h\Le X\Le v$ eventually, and direct multiplication is
confined to bounded $m$. The generation cost is $v^{O(1)}=m^{o(1)}$.
Since $v^h\Le mv$, by \eqref{eq:finite-growth} we have
\begin{equation*}
  \log(E^h v^{24})-\tfrac94\log m
  \Le\frac{9}{2c}\log m+
    \biggl(24+\frac94+\frac{9}{2c}\biggr)\log v
  \Le\biggl(9+\frac{24+9/4}{16\ln 2}+o(1)\biggr)Z.
\end{equation*}
Here $9$ comes from the excess $9/(2c)$ in the exponent of the
finite product. The term $24$ accounts for interpolation and the
integer lengths in Lemma~\ref{lem:tensor-cost}. Padding the side
from $m$ to $v^h$ contributes $9/4$ in the numerator.
Since $\ln 2>2/3$, the limiting coefficient is less than $12$.
Now $Z\sim(\log m)^{3/4}\sqrt{\log\log(4m)}$, so
\eqref{eq:overhead} gives the bound of the proposition.
\end{proof}

\Needspace{14\baselineskip}
\section{Recursive reduction of the digit basis}\label{sec:recursive}
We prove Proposition~\ref{prop:retention}. For the orthogonal rows
$b_i^*$ of the current basis put $x_i=\log\|b_i^*\|_2^2$.
If no earlier $x_i$ exceeds a later $x_j$ by much, a bound on one
orthogonal length controls all preceding row lengths after size
reduction. We first bound these differences for a list of real
numbers under operations on adjacent pairs. We then implement
the operations on projected rows and sum the working precisions
of the recursive calls.

\subsection{Alternating pairs of groups}
For a real list $y$ define its drop by
\begin{equation}\label{eq:drop}
  \Delta(y)=\max_{i\Le j}(y_i-y_j).
\end{equation}
The range is the maximum minus the minimum. Both are zero on the
empty list. We allow the following operation on adjacent entries,
with a parameter $0\Le\lambda\Le1$ that may depend on the pair,
\begin{equation}\label{eq:pair-motion}
  (a,b)\longmapsto(1-\lambda)(a,b)
          +\lambda\bigl(\min(a,b),\max(a,b)\bigr).
\end{equation}
For fixed $\lambda$ this map is nonexpansive in the maximum norm.
It preserves the sum and cannot increase any prefix sum. Operations
within an interval keep its entries in their original range.

We use the sizes $M,\ldots,2$ from \eqref{eq:sizes}. A call has
$u$ consecutive positions, of which an interval is active. Calls
with fewer than two active positions do nothing. For $u=2$ use
one operation \eqref{eq:pair-motion} leaving drop at most one.
For $u>2$ put
\begin{equation}\label{eq:groups}
  h=v/2,\qquad q=u/h=2^{1+\sigma},\qquad
  \delta_2=1,\qquad \delta_u=16q\delta_v.
\end{equation}
The $q$ groups of $h$ positions each stay fixed throughout the call.
A child receives two consecutive groups with their original indices,
even if only part of the pair is active. For the proof, pad a
nonempty list on the left with its initial minimum and on the right
with its initial maximum. These entries never change. They leave
\eqref{eq:drop} unchanged.

At the start of each phase assume we have estimates
$|\widehat y_i-y_i|\Le2$ on the active positions. In even phases
pair groups $(1,2),(3,4),\ldots$ and in odd phases pair
$(2,3),(4,5),\ldots$. An unpaired group waits. In phase zero each
child acts on the entire active part of its pair.
There follow $16\ell$ rounds of $64q^2+q+2$ phases each, continuing
the alternation across rounds.

In every phase after phase zero skip a pair if either half has no
active entries. Otherwise let $\widehat A$ be the largest estimate
on the active left half and $\widehat B$ the smallest on the active
right half. Skip the pair if $\widehat A<\widehat B-4$. In all
other cases restrict the child to the interval from the first
left estimate at least $\widehat B-8$ to the last right estimate
at most $\widehat A+8$. Both endpoints exist by the test.
Finish all the disjoint children before the next phase.

\begin{lemma}\label{lem:call-count}
We have $\delta_u\Le u\Lambda$. Let $N_j$ count depth-$j$ calls
with at least two active positions. Then
\begin{equation}\label{eq:call-count}
  N_j\Le(2^{13}\ell)^j(M/u)^3.
\end{equation}
The total number of calls, phases and operations on two positions
is less than $M^{30}$.
\end{lemma}

\begin{proof}
By \eqref{eq:groups}, $\delta_u/u=32\delta_v/v$ and $\delta_2/2=1/2$.
The first claim follows from $\Lambda=32^k$. Each nonterminal call
has fewer than $2^{11}\ell q^2$ phases and at most $q/2$ children
per phase. Using $q=2u/v$ and multiplying over the levels gives
\eqref{eq:call-count}, even if we include trivial calls.

From \eqref{eq:sizes} we have $k\Le\ell-1$ and $k\Le1+\ell/\ell_0$,
so $\ell^k\Le\ell\,2^\ell$. Summing the count over at most $\ell$
levels gives at most $M^{19}$ calls. Each contributes fewer than
$2^{11}\ell M^2+2$ events of its own. Since $M\Ge8$ this suffices.
\end{proof}

\begin{lemma}\label{lem:trim}
Assume every child ends with drop at most $\delta=\delta_v$.
After phase zero and every subsequent phase, each group has
internal drop at most $\delta$. Each pair scheduled in the phase
has joint drop at most $\delta$, including a skipped pair.
For a child after phase zero, let $A$ be the actual left maximum
and $B$ the actual right minimum on the active entries at phase
entry. The range sent to this child is at most
\begin{equation}\label{eq:trim-range}
  (A-B)_++2\delta+24,\qquad x_+=\max(x,0).
\end{equation}
\end{lemma}

\begin{proof}
Phase zero gives both drop bounds by the child guarantee and the
fixed padding. Suppose the internal bounds hold before a later
phase. Waiting groups keep them. An empty half contributes only
padding to the comparison. The numerical skip implies $A<B$.

For a pair sent to a child, any excluded active entry on the left
is below $B$. If this entry is $a$, all subsequent entries on the
left are at least $a-\delta$ by internal order. All active entries
on the right are at least $B$. The child preserves the lower bound
$a-\delta$. Similarly, an excluded active entry $b$ on the right
exceeds $A$ and all earlier entries remain at most $b+\delta$.
These inequalities and the child's drop bound give the joint
bound for the pair, hence the internal bound for each group.

The first included value is at least $B-12$ and the last at most
$A+12$, allowing for both errors of size two. Internal order on
each half puts the whole interval in $[B-12-\delta,A+12+\delta]$,
proving \eqref{eq:trim-range}.
\end{proof}

\subsection{Prefix sums and the drop after several phases}
Fix a call and a phase $s\Ge1$. At the boundary after group $i$
let $ht_i$ be the decrease of the padded prefix sum in that phase.
Only the pair across that boundary can contribute. Put
\begin{equation}\label{eq:transfer}
  t_0=t_q=0,\qquad \Sigma_s=\sum_{i=1}^{q-1}t_i.
\end{equation}
Each $t_i$ is nonnegative. We use $\Sigma_s$ to bound the drop
several phases later, so that the precisions needed in different
phases can be summed.

\begin{lemma}\label{lem:means}
Under the assumptions of Lemma~\ref{lem:trim}, for each phase
$s\Ge1$ there are numbers $Z_1\Le\cdots\Le Z_q$ such that from
the start of phase $s$ to the end of this call the mean in group
$i$ differs from $Z_i$ by at most $4(\Sigma_s+q\delta)$.
\end{lemma}

\begin{proof}
Write $G_i$ for group $i$ and $y$ for the list at entry to phase $s$.
Consider each boundary $i$ separately on this input.
For a scheduled pair use its actual update, including the identity
when skipped. For an unscheduled pair use the identity since this
pair was scheduled in the preceding phase. In either case the
output of this local operation has drop at most $\delta$ by
Lemma~\ref{lem:trim}. Let $c_i$ be its right minimum. Every left
output is at most $c_i+\delta$. Its left sum decreases by $ht_i$,
which is zero for an unscheduled pair.

We claim that the input entries satisfy
\begin{equation}\label{eq:boundary-loss}
  \sum_{j\in G_i}(y_j-c_i)_+\Le h(t_i+2\delta),\qquad
  \sum_{j\in G_{i+1}}(c_i-y_j)_+\Le h(t_i+\delta).
\end{equation}
Take the suffix of $G_i$ starting at its first value above $c_i$.
Its sum falls by at most $ht_i$, since the preceding prefix cannot
increase. On output the sum of the differences from $c_i$ on the
suffix is at most $h\delta$. Discarding negative input differences
costs at most another $h\delta$ by internal order.
On the right take the prefix through the last value below $c_i$.
Its sum increases by at most $ht_i$ by the prefix inequality on
the pair, and it ends with no deficit. Each input entry on this
prefix exceeds $c_i$ by at most $\delta$ if it exceeds it at all.
These arguments include empty suffixes and prefixes.

Let $m_i$ be the input mean of $G_i$. The separate local operations
at the two boundaries of an interior group give
\begin{equation*}
  c_{i-1}\Le m_i+t_{i-1},\qquad m_i\Le c_i+t_i+\delta.
\end{equation*}
Thus $c_{i-1}-c_i\Le t_{i-1}+t_i+\delta$. Taking running maxima of
the $c_i$ and summing this inequality yields
\begin{equation*}
  p_i=\max_{j\Le i}c_j,\qquad
  0\Le p_i-c_i\Le a_0=2\Sigma_s+q\delta\qquad(1\Le i<q).
\end{equation*}
Put $p_0=-\infty$ and $p_q=+\infty$. In each group take the running
maximum of its input entries and truncate to $[p_{i-1},p_i]$.
This defines a nondecreasing list $z$ on all $u$ positions.
Before truncation the running maximum differs from the input by
at most $\delta$. If the lower endpoint raises an entry, its
distance from the input is at most $a_0+(c_{i-1}-y_j)_+$.
If the upper endpoint lowers an entry below the input, the distance
is at most $(y_j-c_i)_+$. Hence \eqref{eq:boundary-loss} gives
\begin{equation}\label{eq:clipped}
  \sum_j\bigl(|y_j-z_j|-a_0-\delta\bigr)_+
     \Le 2h\Sigma_s+3(q-1)h\delta.
\end{equation}

Keep $z$ fixed. For a convex function $\varphi$, sorting two
adjacent entries cannot increase the sum of $\varphi(y_j-z_j)$
over the pair. In fact, for $a\Ge b$ and $c\Le d$, convexity gives
\begin{equation*}
  \varphi(a-c)-\varphi(b-c)\Ge\varphi(a-d)-\varphi(b-d),
\end{equation*}
since increments of length $a-b$ are nondecreasing. Convexity extends
the assertion to the interpolation in \eqref{eq:pair-motion}.
Taking $\varphi(x)=(|x|-a_0-\delta)_+$ shows that
\eqref{eq:clipped} persists. Let $Z_i$ be the mean of $z$ on $G_i$.
Even if this entire allowance occurs on $G_i$, the error of its mean is at most
\begin{equation*}
  a_0+\delta+2\Sigma_s+3(q-1)\delta\Le4(\Sigma_s+q\delta).
\end{equation*}
The $Z_i$ are ordered since $z$ is nondecreasing.
\end{proof}

\begin{lemma}\label{lem:delay}
Under the assumptions of Lemma~\ref{lem:trim}, once $q+2$ phases
have been completed counting phase $s\Ge1$ itself, the list at every
subsequent phase boundary of this call satisfies
\begin{equation}\label{eq:delay}
  \Delta(y)\Le 8\Sigma_s+10q\delta_v.
\end{equation}
\end{lemma}

\begin{proof}
Put $\delta=\delta_v$ and $b_*=4(\Sigma_s+q\delta)$, and take
$Z_i$ from Lemma~\ref{lem:means}. Write $A_i,B_i$ for the current
maximum and minimum in group $i$. After group $i$ has been the left
member of a pair, $A_i$ is at most the right mean plus $\delta$,
hence at most $Z_{i+1}+b_*+\delta$. As a right member its maximum
is bounded by the larger of the two old maxima.

Once the first group is paired it keeps its bound, since it only
waits or acts on the left. In the next phase group two acts on the
left. It keeps its bound in later phases since group one already
has its bound and $Z_2\Le Z_3$. Continue to the right and use the
reflected argument for minima. Allowing one initial wait at either
end, after at most $q$ phases we have the persistent bounds
\begin{equation}\label{eq:far-groups}
  A_i\Le Z_{i+1}+b_*+\delta\quad(i<q),\qquad
  B_i\Ge Z_{i-1}-b_*-\delta\quad(i>1).
\end{equation}
Thus groups separated by at least two positions have drop at most
$2b_*+2\delta$.

For adjacent groups just paired use Lemma~\ref{lem:trim}.
Otherwise they were paired one phase earlier. Denote by primes
the extrema just after that pairing. We have
\begin{equation*}
  A_i\Le\max(A_{i-1}',A_i'),\qquad
  B_{i+1}\Ge\min(B_{i+1}',B_{i+2}'),
\end{equation*}
omitting absent neighbors. The difference $A_i'-B_{i+1}'$
is at most $\delta$. All other comparisons span at least two
positions when \eqref{eq:far-groups} already holds. This gives
$2b_*+2\delta\Le8\Sigma_s+10q\delta$, including internal drops.
\end{proof}

\begin{lemma}\label{lem:order}
If the range at the start of the root call is at most $M^{10}$,
every call of size $u$ finishes with drop at most $\delta_u$.
\end{lemma}

\begin{proof}
The range bound passes to every child. We induct on $u$, starting
with the rule for $u=2$. The assertion also holds for fewer than
two active entries. In all other cases the induction hypothesis
gives the child guarantee in Lemmas~\ref{lem:trim} and~\ref{lem:delay}.

Let $D_0$ be the drop at the start of a round. At any position the
value stays between the initial suffix minimum and the initial
prefix maximum at that position throughout the round. In fact the
left output in \eqref{eq:pair-motion} can only decrease and is at
least the smaller input. The right output can only increase and is
at most the larger input. This preserves both bounds by induction
on the operations. Thus no position falls by more than $D_0$.
At each group boundary the total prefix decrease is at most $uD_0$.
By \eqref{eq:transfer} we obtain
\begin{equation*}
  \sum_{s\text{ in the round}}\Sigma_s\Le(q-1)uD_0/h\Le q^2D_0.
\end{equation*}
Some phase among the first $64q^2$ has $\Sigma_s\Le D_0/64$.
By the end of the round at least $q+2$ further phases have elapsed.
Hence \eqref{eq:delay} gives
\begin{equation*}
  \Delta(y)\Le D_0/8+10q\delta_v\Le\max\{D_0/2,16q\delta_v\}.
\end{equation*}
After $16\ell$ rounds the initial contribution is at most
$M^{10}2^{-16\ell}<1$. The other term is $\delta_u$ by
\eqref{eq:groups}.
\end{proof}

\subsection{Projected rows and dyadic arithmetic}
Represent a full rank row system in orthonormal coordinates by a
lower triangular matrix with positive diagonal. Its diagonal entries
are the lengths obtained by orthogonalizing each row against its
predecessors. We call such a matrix $A$ size-reduced if
$|A_{ij}|\Le A_{jj}/2$ for $i>j$. All matrix norms in this appendix
are Euclidean operator norms.

For systems $A,B$ with the same number of rows write
\begin{equation}\label{eq:metric}
  A\sim_\eta B
  \quad\Longleftrightarrow\quad
  2^{-\eta}BB^{\mathsf T}\preceq AA^{\mathsf T}\preceq
  2^\eta BB^{\mathsf T},
\end{equation}
where $\preceq$ is the positive semidefinite order. A dyadic model
stores an array and a scale $2^e$. We divide the array by $2^e$
when comparing it with the true rows.

\begin{lemma}\label{lem:metric}
Errors in \eqref{eq:metric} add under composition. A common
invertible row operation preserves the bound. So does restriction
to an interval of rows followed by orthogonal projection off all
preceding rows. Corresponding logarithms of squared orthogonal
lengths differ by at most $\eta$.
\end{lemma}

\begin{proof}
The inequalities bound the squared norm of every linear combination.
This gives the first two claims. Hold the coefficients on the
interval fixed, set later coefficients to zero and minimize both
quadratic forms over the preceding coefficients. The inequalities
pass to the minima. In triangular coordinates this projection
takes the diagonal subarray indexed by the interval. Taking one
row gives the last claim.
\end{proof}

\begin{lemma}\label{lem:triangular}
Let $A$ be lower triangular of order $w\Le b$ with positive diagonal,
dyadic entries of $O(b)$ bits and $\|A\|,\|A^{-1}\|\Le 2^{O(b)}$.
Exact size reduction, including its integer transformation, costs
$\widetilde O(\mathcal M(w)b)$ bit operations. The same bound
holds for triangular substitution with $O(w)$ right-hand sides
and quotients rounded to a fixed dyadic mesh, provided all
intermediate values have $O(b)$ bits.
\end{lemma}

\begin{proof}
Split the diagonal into two nearly equal parts. Size-reduce both
diagonal blocks recursively and apply their changes to the full
rows. In the lower left rectangle eliminate columns from right to
left by subtracting the nearest integral multiples of the upper
rows. Break ties toward the smaller integer. Solve first on the
right half of the rectangle, update the left half by a matrix
product and continue on the left. This implements the successive
scalar divisions exactly. For forward substitution reverse the order.

A diagonal subarray on an interval and its inverse occur in the
input and its inverse. A size-reduced array is a unit lower
triangular matrix times the original diagonal. The unit factor and
its inverse have norms at most $w2^w$, by triangular substitution.
Thus every reduced diagonal block and its inverse have norms
$2^{O(b)}$. Multiplication by the input block inverse gives the
same bound on its integer transformation.

In the rectangle, the multipliers already found are entries of the
completed solve. The multiplier matrix is the difference of the
initial and final rectangles times the reduced upper block inverse.
The preceding bounds apply to these three matrices, so the partial
residuals also have magnitude $2^{O(b)}$. All row operations
preserve a common denominator of $O(b)$ bits. Thus the entries,
including the multipliers, have $O(b)$ bits.

At block width $j$ the substitution uses $O((w/j)^2)$ products
of order $O(j)$ on splitting the right-hand sides into groups.
By \eqref{eq:matrix-growth} their cost is
$\widetilde O(\mathcal M(w)b)$. Summing over widths and then over
the diagonal recursion, including composition of the integer
transformations, adds only logarithmic factors.
\end{proof}

\begin{lemma}\label{lem:rebuild}
Let $w\Le b$, $b\Ge\ell$ and $T=4096b$. Suppose a dyadic Gram
matrix $K=XX^{\mathsf T}$ of order $w$ has entries of $O(b)$ bits
and eigenvalues in $[2^{-256b},2^{256b}]$. In
$\widetilde O(\mathcal M(w)b)$ bit operations one can compute
a lower triangular $C$ with positive diagonal on the mesh $2^{-T}$
such that $C\sim_{M^{-200}}X$.
\end{lemma}

\begin{proof}
Use Cholesky factorization. At order one round the positive
square root to the nearest mesh point. Otherwise split the
diagonal as in Lemma~\ref{lem:triangular} and factor $K_{11}$
recursively. Solve for $C_{21}$ in ascending column order and
use the resulting trailing block for the second recursion,
\begin{equation}\label{eq:cholesky}
  C_{21}C_{11}^{\mathsf T}\simeq K_{21},\qquad
  C_{22}C_{22}^{\mathsf T}\simeq K_{22}-C_{21}C_{21}^{\mathsf T}.
\end{equation}
Round each quotient once to the mesh. Sums and products are exact.
The denominator of each recursive input divides the least
common multiple of the original common denominator and $2^{2T}$.

Rounding the root of a pivot $s_0$ changes its square by at most
$2^{-T}(2\sqrt{s_0}+2^{-T})$. In column $j$ of the rectangular
solve the residual in each entry is at most $2^{-T}|(C_{11})_{jj}|$,
since subsequent unknowns do not occur in this column. Add each
residual to the corresponding block of the input, with its
transpose for an off-diagonal block. This accounts for the
errors even at deeper levels. Indeed, with the eliminated data
fixed, adding a matrix to the trailing block adds the same matrix
to its Schur complement. The next elimination uses the computed
entries of the factor.

While the accumulated perturbation has norm below $2^{-256b-1}$,
all principal blocks and Schur complements in use have spectrum in
$[2^{-256b-1},2^{256b+1}]$. For the lower bound on a Schur complement
minimize the quadratic form over preceding coordinates. For the
upper bound set them to zero. Thus the rounded pivot root stays
positive, and every new residual entry has magnitude below
$2^{132b-T}$. Counting both triangles, their absolute sum is at most
\begin{equation*}
  2w^2\,2^{132b-T}<2^{-256b-3}M^{-200}.
\end{equation*}
This proves the spectral bounds by induction. Relative to $K$ the
error in quadratic forms is below $M^{-200}/8$, which gives the
claim by \eqref{eq:metric}.

Each completed part of a solve satisfies the perturbed equation
on the corresponding leading columns. The spectral bounds control
the inverse of that triangular block, so its solutions and all
partial sums have magnitude $2^{O(b)}$. The denominator bound
then gives $O(b)$ bits per entry. Use Lemma~\ref{lem:triangular}
for the solves and quasilinear integer arithmetic for the scalar
roots and divisions. The products and the two diagonal recursions
at each split give the stated cost by \eqref{eq:matrix-growth}.
\end{proof}

\subsection{Integer changes of rows}
Start with $A_0$ as in Proposition~\ref{prop:retention} on the first
$m$ of the $M$ positions. The true rows are obtained by applying
the integer transformations in order to these input rows. A
unimodular operation on an interval preserves the orthogonal lengths
outside that interval, since the span removed from each later row
is unchanged. Size reduction preserves all orthogonal lengths.
By \eqref{eq:root-norm} and the reciprocal diagonals of $A_0^{-1}$
the initial range of $x_i=\log\|b_i^*\|_2^2$ is at most
\begin{equation}\label{eq:root-range}
  2048M\Lambda\Le M^{10},
\end{equation}
since $M\Ge8$ and $\Lambda=32^k\Le M^5$.

A call on $u$ positions receives the principal subarray on its
active interval $I$, with its parent's scale. For an array $A$
at scale $2^e$ the estimates and the budget at entry are
\begin{equation}\label{eq:working-bits}
  \widehat y_i=\lfloor\log(A_{ii}^2)\rfloor-2e,\qquad
  b=\max_{i\in I}\widehat y_i-\min_{i\in I}\widehat y_i+u+\ell+10,
  \qquad T=4096b.
\end{equation}
Compute the floors by integer bit lengths. Refresh the estimates
at each phase and keep $b,T$ fixed. The notation $\operatorname{Size}(A)$
denotes the unimodular change in Lemma~\ref{lem:triangular}, so
$\operatorname{Size}(A)A$ is size-reduced. All rounding uses a
nearest value with ties toward the smaller one.

\begin{lemma}\label{lem:planar}
For a nonsingular dyadic pair with $O(b)$ bits per entry, finding
a shortest first row and size-reducing the second costs
$\widetilde O(b)$ bit operations. This acts on the logarithms of
squared orthogonal lengths by \eqref{eq:pair-motion} and leaves
drop below $1/2$.
\end{lemma}

\begin{proof}
The squared orthogonal lengths and the projection coefficient
are rational with $O(b)$ bits. Apply Sch\"onhage's two-dimensional
algorithm as stated by \citet[p.~375]{NS}, using rows. It returns
a unimodular change. We use only its first row $(a,c)$, for which
$a_1=(a,c)A$ is a shortest nonzero vector. Since $A$ is nonsingular
with $O(b)$-bit dyadic entries, $\|A\|$ and $\|A^{-1}\|$ are
$2^{O(b)}$ by the $2\times 2$ determinant formula. Thus
\begin{equation*}
  \|(a,c)\|_2\Le\|a_1\|_2\|A^{-1}\|\Le\|A\|\,\|A^{-1}\|=2^{O(b)}.
\end{equation*}
The coefficients are coprime. Extended gcd gives $s,t$ of $O(b)$
bits with $at-cs=1$ in quasilinear time. Size reduction of $(s,t)A$
against $a_1$ uses one rational quotient of $O(b)$ bits.

The new first length is at most the old first length. It is at
least the smaller old orthogonal length. Indeed a combination with
nonzero second coefficient projects onto a nonzero integral multiple
of the second orthogonal vector, and the other combinations use the
first row alone. The product of the lengths is invariant. On taking
logarithms of squares we obtain the stated interpolation. The
second row is at least as long as the new first row and its parallel
component has at most half that first length. Its squared orthogonal
length is therefore at least $3/4$ of the first squared length.
Since $\log(4/3)<1/2$ this proves the drop bound.
\end{proof}

\begin{procedure}[!p]
\caption{ReduceRows($A_0,r$)}\label{proc:ReduceRows}
$m\gets$ the order of $A_0$, \quad $\ell\gets\lceil\log(3r)\rceil$, \quad $M\gets2^\ell$, \quad $\ell_0\gets\lceil\log(2\ell)\rceil$\;
$V\gets\operatorname{Size}(A_0)$, \quad $I\gets\{1,\ldots,m\}$\;
$W\gets$ \CallProc{ReduceInterval}($VA_0,0,I,M$) with $M,\ell,\ell_0$ fixed throughout\;
\KwRet $WV$\;
\end{procedure}

\begin{procedure}[!p]
\caption{ReduceInterval($A,e,I,u$)}\label{proc:ReduceInterval}
\If{$|I|<2$}{\KwRet the identity of order $|I|$\;}
$\widehat y_i\gets\lfloor\log(A_{ii}^2)\rfloor-2e$ on $I$, \quad
$b\gets\max\widehat y_i-\min\widehat y_i+u+\ell+10$, \quad $T\gets4096b$\;
$g\gets-\lfloor\log\min_{i\in I} A_{ii}\rfloor$, \quad $e\gets e+g$, \quad $A\gets 2^gA$ rounded to the mesh $2^{-T}$\;
$W\gets\operatorname{Size}(A)$, \quad $A\gets WA$\;
\If{$u=2$}{
  Use Sch\"onhage's planar algorithm to find $(a,c)$ with $a_1=(a,c)A$ shortest and nonzero\;
  Solve $at-cs=1$ by extended gcd, \quad $a_2\gets(s,t)A$\;
  $n\gets$ a nearest integer to $\langle a_2,a_1\rangle/\|a_1\|_2^2$\;
  Set the rows of $V$ to $(a,c)$ and $(s,t)-n(a,c)$\;
  \KwRet $VW$\;
}
$\sigma\gets\min\{\log u-1,\ell_0+\lceil\log(M/u)/64\rceil\}$,\quad $v\gets u/2^\sigma$, \quad $h\gets v/2$, \quad $q\gets u/h$\;
Partition the $u$ positions into consecutive groups $G_1,\ldots,G_q$ of size $h$\;
\For{$s=0,\ldots,16\ell(64q^2+q+2)$}{
  $U\gets$ the identity on $I$, \quad $\widehat y_i\gets\lfloor\log(A_{ii}^2)\rfloor-2e$ on $I$\;
  \For{$j=1+(s\bmod 2),\,3+(s\bmod 2),\ldots$ with $j<q$}{
    $I_1\gets I\cap G_j$, \quad $I_2\gets I\cap G_{j+1}$, \quad $J\gets I_1\cup I_2$\;
    \If{$s>0$}{
      \If{$I_1=\varnothing$ or $I_2=\varnothing$}{\KwContinue\;}
      $\widehat A\gets\max_{i\in I_1}\widehat y_i$, \quad $\widehat B\gets\min_{i\in I_2}\widehat y_i$\;
      \If{$\widehat A<\widehat B-4$}{\KwContinue\;}
      $a\gets\min\{i\in I_1:\widehat y_i\Ge\widehat B-8\}$, \quad $c\gets\max\{i\in I_2:\widehat y_i\Le\widehat A+8\}$\;
      $J\gets\{a,\ldots,c\}$\;
    }
    \If{$|J|\Ge2$}{
      Index $J$ from the first slot of $G_j$ to get $J'$ and relabel $A_{J,J}$ on $J'$ as $D$\;
      Insert \CallProc{ReduceInterval}($D,e,J',v$) in $U_{J,J}$ in the original order\;
    }
  }
  $X\gets UA$, \quad $K\gets XX^{\mathsf T}$ exactly\;
  Compute $C$ by \eqref{eq:cholesky} on $K$, rounding each root and quotient to the mesh $2^{-T}$\;
  $V\gets\operatorname{Size}(C)$, \quad $A\gets VC$, \quad $W\gets VUW$\;
}
\KwRet $W$\;
\end{procedure}

\FloatBarrier

\CallProc{ReduceRows} makes the initial size reduction exactly.
In \CallProc{ReduceInterval} the active interval keeps its position
within the $u$ slots. Each child uses the two groups as its $v$
slots and numbers them from left to right. For each phase we use
the same parent array for all decisions. Only the integer
transformations return from the children. The parent applies them
to its own array, reconstructs the triangular coordinates and
size-reduces again.

\begin{proposition}\label{prop:accuracy}
At every decision in the recursion the unscaled model
and the true projected rows satisfy \eqref{eq:metric} with
$\eta<M^{-160}$. There is a list $y$, initially equal to $x$,
which evolves by \eqref{eq:pair-motion} at the planar operations
and satisfies
\begin{equation}\label{eq:profile-error}
  \|x-y\|_\infty<M^{-120},\qquad |\widehat y_i-y_i|<2.
\end{equation}
In each planar call the final drop of the pair in $y$ is at most
one. After conversion to the mesh of a call, the arrays and integer
transformations stored by the recursion use $O(b)$ bits per entry. The initial reduction
of $A_0$ and final exact multiplication use $O(M\Lambda)$ bits
per entry.
\end{proposition}

\begin{proof}
Follow the execution up to a first possible failure of the bounds
below. Apply the integer operations also to the true rows. Within
each phase take the children in increasing order of position.
Earlier children operate on disjoint intervals and preserve the
span projected out for a later child. Thus each child inherits the
parent's error by Lemma~\ref{lem:metric}, even though it reads
the array at the start of the phase. Once the children finish,
the parent applies their combined operation $U$ to that same array.
Its error increases only by the error of a single reconstruction.
Size reduction acts exactly on both systems.

At each planar call apply \eqref{eq:pair-motion} to $y$ with the
parameter from Lemma~\ref{lem:planar} for the model. Removing
the scale translates both logarithms by the same amount. Before
and after the operation the model logarithms differ from $x$ by
at most the current metric error. By nonexpansiveness, the
discrepancy between $x$ and $y$ increases by at most twice that
error. The remaining updates preserve the true orthogonal lengths
or have already been counted in the children. In particular $y$
stays in its entry range in each call, for any choice of intervals.

At entry the diagonal subarray is size-reduced. After rescaling,
its smallest diagonal lies in $[1,2)$ and its squared diagonal
logarithms have range at most $b+1$ by \eqref{eq:working-bits}. Write
$A_{\rm in}$ for this array before rounding. The unit lower
triangular factor and its inverse have norms at most $u2^u$.
Consequently $\|A_{\rm in}\|,\|A_{\rm in}^{-1}\|\Le 2^{5b}$.
For the rounding perturbation $E$ we have
\begin{equation*}
  \|A_{\rm in}^{-1}E\|\Le u2^{5b-T}.
\end{equation*}
Since $A_{\rm in}+E=A_{\rm in}(I+A_{\rm in}^{-1}E)$,
the triangle inequality on row combinations gives a new error
below $M^{-200}$ in \eqref{eq:metric}.

At each later size-reduced stage of this call the scaled squared
diagonal logarithms lie in $[-10,b+10]$. Indeed they start in
$[0,b+3]$, the range of $y$ stays within its initial bounds, and
the metric and comparison errors at both ends total less than one.
The same triangular factorization bounds the norms of the current
array $A_{\rm out}$ and its inverse by $2^{20b}$. At a planar exit
we may use the exact triangular coordinates for this estimate,
without computing them.

For the accumulated transformation $W$, comparison with the true
rows at entry and at the current stage gives
$A_{\rm out}\sim_\eta W A_{\rm in}$ with $\eta<1$. Hence
\begin{equation*}
  \|W\|\Le 2^{\eta/2}\|A_{\rm out}\|\,\|A_{\rm in}^{-1}\|,\qquad
  \|W^{-1}\|\Le 2^{\eta/2}\|A_{\rm in}\|\,\|A_{\rm out}^{-1}\|.
\end{equation*}
Both norms are at most $2^{50b}$. This also bounds each completed
child transformation in terms of its own budget. At entry to any
call the range of the estimates differs from that of $y$ by at
most four. Since $y$ stays in range, a child budget is at most
$b+8\Le 2b$. Thus the block diagonal $U$ and its inverse have
norms at most $2^{100b}$. It follows that $X=UA$ and its inverse
have norms at most $2^{120b}$. The eigenvalues of $XX^{\mathsf T}$
are in $[2^{-240b},2^{240b}]$, so Lemma~\ref{lem:rebuild} applies
and contributes less than $M^{-200}$ in metric error before
the next size reduction.

The mesh and its square bound the dyadic denominators. The norm
bounds and Lemma~\ref{lem:triangular} give $O(b)$ bits per
local entry, including intermediate products. The scale
exponent has magnitude $O(M\Lambda)$ by \eqref{eq:root-norm}
and the range bound for $y$ at the root. It takes
$O(\ell)$ bits. For the initial exact size reduction apply
Lemma~\ref{lem:triangular} at bit length $O(M\Lambda)$.
The root budget is also $O(M\Lambda)$. Composing with the saved
initial transformation and multiplying by $A_0$ use this bit
length per entry.

Lemma~\ref{lem:call-count} counts fewer than $M^{30}$ events
independently of the drop bounds. Each entry rounding and each
phase reconstruction contributes at most $M^{-200}$. Thus the total
metric error is at most $M^{30}M^{-200}<M^{-160}$ and the total
discrepancy is at most $2M^{30}M^{-160}<M^{-120}$. The floor in
\eqref{eq:working-bits} adds less than one to the error. At a
planar exit Lemma~\ref{lem:planar} bounds the drop of the
comparison pair by $1/2+2(M^{-120}+M^{-160})<1$. This proves
\eqref{eq:profile-error} and excludes a first failure.
\end{proof}

\begin{corollary}\label{cor:local-cost}
Outside its children a call with budget $b$ costs
$\widetilde O(q^2\mathcal M(u)b)$ bit operations, with $q=1$
for $u=2$. Initialization costs
$\widetilde O(\mathcal M(M)M\Lambda)$ bit operations.
\end{corollary}

\begin{proof}
Charge reading and converting the child inputs to the parent.
The disjoint subarrays have at most $u^2$ entries per phase and
the child budgets are at most $2b$ by the proof of
Proposition~\ref{prop:accuracy}. Thus conversion costs
$\widetilde O(u^2b)$ bit operations. Exact products, size reduction
and reconstruction cost $\widetilde O(\mathcal M(u)b)$ per phase
by Lemmas~\ref{lem:triangular} and~\ref{lem:rebuild}. There are
$O(\ell q^2)$ phases. At a leaf use Lemma~\ref{lem:planar}.
Charge the first reading and conversion at the root to the initial
size reduction at bit length $O(M\Lambda)$.
\end{proof}

\Needspace{19\baselineskip}
\subsection{Summing the working precisions}
The group boundaries retain their original positions when a call
restricts the active interval. At a fixed depth, all calls have
the same number $u$ of positions. Write $B_j$ for the sum of the
bit budgets of the nontrivial calls at depth $j$.

\begin{lemma}\label{lem:cuts}
At a depth with parent size $u>2$ and child size $v$, the total
of \eqref{eq:transfer} over the parents at this depth satisfies
\begin{equation}\label{eq:cuts}
  \sum_{\text{parents}}\ \sum_{s\Ge1}\Sigma_s=O(\Lambda M^3/v^2).
\end{equation}
\end{lemma}

\begin{proof}
Use the list $y$ from Proposition~\ref{prop:accuracy}. Each group
boundary is a multiple of $h=v/2$ in the original positions.
A child starts at a group boundary, successive group lengths
divide their predecessors and trimming leaves the positions fixed.
This leaves at most $M/h$ boundaries.

At a boundary inside the active interval, the local prefix decrease
equals the decrease of the global prefix at the same position.
Entries outside the interval are unchanged and the padding is fixed.
All other local boundaries have zero transfer. By \eqref{eq:root-range}
and \eqref{eq:pair-motion} each global prefix can lose at most
$O(M^2\Lambda)$ over the entire computation. The calls at this
depth can be processed in disjoint time intervals. Dividing the
decreases by $h$ as in \eqref{eq:transfer} gives the assertion,
since $(M/h)M^2\Lambda/h=4\Lambda M^3/v^2$.
\end{proof}

\begin{lemma}\label{lem:budgets}
Let $Q_j$ be the largest $q$ through depth $j$. For an absolute constant $C$,
\begin{equation}\label{eq:depth-budget}
  B_j\Le\frac{\Lambda M^3}{u^2}(C\ell)^{j+2}Q_j.
\end{equation}
\end{lemma}

\begin{proof}
At the root $B_0=O(M\Lambda)$. Proposition~\ref{prop:accuracy}
and \eqref{eq:root-range} allow us to apply Lemma~\ref{lem:order}
to $y$. Thus every child has the drop required for the estimates
on trimming and delay.

The phases numbered $0$ through $q+2$ in one parent have $O(q^2)$
children in all. Each child budget is at most twice the parent
budget. For a later phase $z$ put $s=z-(q+2)$. At entry to phase
$z$ the preceding $q+2$ phases start at $s\Ge1$. Hence
\eqref{eq:delay} bounds the drop by $8\Sigma_s+10q\delta_v$.
The positive part of the left maximum minus the right minimum is
at most this drop. By \eqref{eq:trim-range}, \eqref{eq:working-bits}
and \eqref{eq:profile-error}, each child of phase $z$ therefore has
\begin{equation*}
  b\Le 8\Sigma_s+10q\delta_v+2\delta_v+v+\ell+38.
\end{equation*}
Here the estimates can add four to the range. Each earlier phase
$s$ is used for at most one $z$, with at most $q/2$ children.
Summing and applying \eqref{eq:cuts}, we find an absolute $C_0$
such that
\begin{equation*}
  B_{j+1}\Le C_0\bigl(q^2B_j+q\Lambda M^3/v^2
                  +(\ell+v+q\delta_v)N_{j+1}\bigr).
\end{equation*}
Set $F_j=B_ju^2/(\Lambda M^3)$. Since $v=2u/q$, the count
\eqref{eq:call-count} gives
\begin{equation*}
  F_{j+1}\Le 4C_0 F_j+C_0q+
    C_0(2^{13}\ell)^{j+1}\frac{\ell+v+q\delta_v}{\Lambda v}.
\end{equation*}
The fraction is at most $\ell+1+q$ by Lemma~\ref{lem:call-count}.
Since $F_0=O(1)$ and $q\Le Q_j\Le Q_{j+1}$, induction gives
\eqref{eq:depth-budget} for $C$ sufficiently large compared with
$C_0$ and $2^{13}$.
\end{proof}

\Needspace{24\baselineskip}
\begin{lemma}\label{lem:reduction-cost}
For either choice in \eqref{eq:matrix-cost}, computing the exact
transformed basis costs $\widetilde O(M\mathcal M(M))$ bit operations.
\end{lemma}

\begin{proof}
At depth $j$ put $\tau_j=\log(M/u)$. By Corollary~\ref{cor:local-cost}
the total cost at that depth is
$\widetilde O(Q_j^2\mathcal M(u)B_j)$. Use \eqref{eq:depth-budget}
and $\mathcal M(u)/\mathcal M(M)\Le(u/M)^{9/4}$ from
\eqref{eq:matrix-growth} to bound it by
\begin{equation}\label{eq:depth-cost}
  \widetilde O\bigl(\Lambda M\mathcal M(M)\,
          2^{-\tau_j/4}(C\ell)^{j+2}Q_j^3\bigr).
\end{equation}
In particular we use the factor $\Psi$ in the fast product only
at size $M$ in this estimate.

By \eqref{eq:sizes} and \eqref{eq:groups},
$Q_j\Le 2^{2+\ell_0+\tau_j/64}$. For $j\Ge1$ the first $j-1$
size changes are unshortened, even if the last goes straight
to size two. Iterating
$\tau_{i+1}\Ge(1+1/64)\tau_i+\ell_0$ over these changes gives
\begin{equation*}
  \tau_j\Ge64\ell_0\bigl((1+1/64)^{j-1}-1\bigr).
\end{equation*}
Since $\log(C\ell)=O(\ell_0)$, this implies
$(j+2)\log(C\ell)\Le\tau_j/8+O(\ell_0)$. Indeed the exponential
in $j$ dominates any fixed multiple of $j+2$ beyond an absolute
index, and the finitely many smaller indices fit the additive
term. Consequently
\begin{equation*}
  (C\ell)^{j+2}Q_j^3\Le\ell^{O(1)}2^{11\tau_j/64}.
\end{equation*}
The remaining factor in \eqref{eq:depth-cost} is
$2^{-5\tau_j/64}$, summable over the increasing integers $\tau_j$.
Since $\Lambda$ is polylogarithmic in $r$, this proves the bound
for the recursion. The initial size reduction, final composition
and multiplication by $A_0$ use entries of $O(M\Lambda)$ bits by
Proposition~\ref{prop:accuracy} and fit the same bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:retention}]
All row changes are unimodular. By Lemmas~\ref{lem:order}
and~\ref{lem:call-count} the final drop of $y$ is at most
$\delta_M\Le M\Lambda$. Thus \eqref{eq:profile-error} gives
$x_i-x_j\Le M\Lambda+1$ for $i\Le j$.

Write a nonzero lattice vector of norm at most $3r^2$ as an
integer combination of the final rows $b_i$. If its last nonzero
coefficient is at $j$, projection off the preceding rows gives
$\|b_j^*\|_2\Le3r^2$. The final model with the scale divided out
is size-reduced. Its metric error relative to the true rows is
$\eta<M^{-160}$ by Proposition~\ref{prop:accuracy}. Compare the
row norms with the model, use size reduction there, then compare
the orthogonal lengths by Lemma~\ref{lem:metric}. For $i\Le j$
we obtain
\begin{equation*}
  \|b_i\|_2^2\Le2^{2\eta}\sum_{a\Le i}\|b_a^*\|_2^2
    \Le2^{2\eta}m\,2^{M\Lambda+1}(3r^2)^2\Le R^2,
\end{equation*}
using $m\Le3r$, $M<6r$, $r\Ge2$ and \eqref{eq:scales}.
Thus every row used in the combination survives. The zero vector
belongs to the span in all cases.

The exact squared norm tests cost $\widetilde O(r^3)$ bit
operations at the root bit length. Lemma~\ref{lem:reduction-cost}
and $\mathcal M(M)=O(\mathcal M(r))$ by \eqref{eq:matrix-growth}
give the claimed total.
\end{proof}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}